\documentclass[11pt,oneside]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[paperwidth=7in,paperheight=10in,inner=.8in,outer=.8in,top=.8in,bottom=.85in]{geometry}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{booktabs,array,longtable}
\PassOptionsToPackage{hyphens}{url}
\usepackage[colorlinks=true,linkcolor=black,citecolor=blue,urlcolor=blue,bookmarksnumbered]{hyperref}
\expandafter\def\expandafter\UrlBreaks\expandafter{\UrlBreaks\do\-\do\/}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{question}[theorem]{Question}

\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\AAf}{\mathbb{A}}
\newcommand{\Fb}{\overline{\mathbb{F}}}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\Fq}{\mathbb{F}_q}
\newcommand{\Fqm}{\mathbb{F}_{q^m}}
\newcommand{\Fp}{\mathbb{F}_p}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cM}{\mathcal{M}}

\newcommand{\cE}{\mathcal{E}}

\newcommand{\cL}{\mathcal{L}}
\newcommand{\cI}{\mathcal{I}}
\newcommand{\GR}{\operatorname{GR}}

\newcommand{\SR}{\operatorname{SR}}
\newcommand{\PR}{\operatorname{PR}}
\newcommand{\AR}{\operatorname{AR}}
\newcommand{\Q}{\operatorname{Q}}
\newcommand{\Qb}{\underline{\operatorname{Q}}}
\newcommand{\Qt}{\widetilde{\operatorname{Q}}}
\newcommand{\SRt}{\widetilde{\operatorname{SR}}}
\newcommand{\GRt}{\widetilde{\operatorname{GR}}}
\newcommand{\Rk}{\operatorname{R}}
\newcommand{\Rkb}{\underline{\operatorname{R}}}
\newcommand{\codim}{\operatorname{codim}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\bias}{\operatorname{bias}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Frob}{\operatorname{Frob}}
\newcommand{\Div}{\operatorname{Div}}
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Mat}{\mathrm{Mat}}
\newcommand{\Gr}{\mathrm{Gr}}

\newcommand{\nullity}{\operatorname{nullity}}
\newcommand{\disc}{\operatorname{disc}}

\hypersetup{pdftitle={Graph Tensors and the Complexity of Geometric, Partition and Analytic Rank},pdfauthor={David Ganz}}
\title{Graph Tensors and the Complexity of\\ Geometric, Partition and Analytic Rank}
\author{David Ganz}
\date{December 2026}

\begin{document}

\maketitle

\begin{abstract}
Shitov proved that computing geometric rank of order-three tensors is $\mathrm{NP}$-hard \cite{ShitovGR}. We give a graph construction that controls several ranks simultaneously. A properly three-coloured graph $G$ without isolated vertices gives a concise tensor with entries in $\{0,1\}$. Over every field its geometric and slice ranks equal the minimum vertex cover size $\tau(G)$. The top-dimensional irreducible components of its bilinear kernel correspond bijectively to minimum covers. Counting these components is $\#\mathrm{P}$-complete on bipartite graph tensors.

Double subdivision transfers vertex cover gaps to rank gaps. A diagonal lift preserves the common value of geometric, partition and slice rank in every fixed order $d\ge 3$. On these binary tensors, approximating any of the three ranks within a factor below $400/399$ is $\mathrm{NP}$-hard in every characteristic. For order three we give deterministic polynomial-time algorithms for bounded smallest mode dimension over $\QQ$ and finite fields. Thresholds at most two require polynomially many field operations over any field.

Over each fixed finite field, counting kernel points, the integer encoding of exact analytic rank, is $\#\mathrm{P}$-complete under polynomial-time Turing reductions for every fixed $d\ge 3$. We also prove hardness of analytic-rank approximation, describe how colouring affects asymptotic rank, and study variation across primes. Building on the earlier oscillation examples of \cite{GanzOscillation}, we describe prime limits by a finite Galois group and realize every finite nonempty integer limit set up to translation.

\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{Geometric rank and the tensor invariant hierarchy}

Let $F$ be a field with fixed algebraic closure $\Fb$, and let $T\in F^{n_1}\otimes F^{n_2}\otimes\dots\otimes F^{n_d}$ ($d\ge 2$) be an order-$d$ tensor, identified with the multilinear form
\[
T(x^{(1)},\dots,x^{(d)})=\sum_{i_1=1}^{n_1}\dots\sum_{i_d=1}^{n_d} T_{i_1,\dots,i_d}\,x^{(1)}_{i_1}\cdots x^{(d)}_{i_d}.
\]
Writing $T(x^{(1)},\dots,x^{(d-1)},\cdot)\in \Fb^{n_d}$ for the vector of $n_d$ multilinear forms of degree $d-1$ obtained by leaving the last slot free, Kopparty, Moshkovitz and Zuiddam \cite[Definition~2.1 and \S2]{KMZ} defined the \emph{geometric rank} of $T$ as the affine codimension of its kernel variety over $\Fb$:
\begin{equation}\label{eq:def-GR-intro}
\begin{aligned}
\GR(T)&=\codim_{\Fb^{n_1}\times\dots\times\Fb^{n_{d-1}}} Z(T),\\
Z(T)&=\Bigl\{(x^{(1)},\dots,x^{(d-1)})\in\prod_{r=1}^{d-1}\Fb^{n_r}:T(x^{(1)},\dots,x^{(d-1)},\cdot)=0\Bigr\},
\end{aligned}
\end{equation}
so that $\GR(T)=\sum_{r=1}^{d-1}n_r-\dim Z(T)$. For matrices ($d=2$), $Z(T)=\ker(T^T)$ is a linear subspace and $\GR(T)$ coincides with ordinary matrix rank. For $3$-tensors ($d=3$), $Z(T)\subseteq\Fb^{n_1}\times\Fb^{n_2}$ is an affine variety cut out by $n_3$ bilinear forms in two disjoint variable sets---a \emph{bilinear variety}---and $\GR(T)$ is completely invariant under permuting the three modes \cite[Theorem~3.2]{KMZ}; indeed, mode-permutation invariance holds in every order $d\ge 2$ \cite[\S3]{KMZ}.

Geometric rank occupies a central structural position among the rank-type invariants of tensors that bridge algebraic complexity theory, additive combinatorics, and algebraic geometry:
\begin{equation}\label{eq:hierarchy-intro}
\Q_F(T)\le\Q_{\Fb}(T)\le\Qb(T)\le\GR(T)\le\PR_{\Fb}(T)\le\PR_F(T)\le\SR_{d,F}(T)\le\Rk_F(T).
\end{equation}
Here $\Q_F(T)$ is Strassen's \emph{subrank} (the largest diagonal unit tensor $\langle r\rangle$ obtainable by multilinear restriction from $T$) and $\Qb(T)$ its Zariski-closure relaxation, \emph{border subrank} \cite{Strassen87,BCS}; $\SR_{d,F}(T)$ is Tao's \emph{slice rank} \cite{TaoBlog,SawinTao}, introduced to symmetrize the Croot--Lev--Pach--Ellenberg--Gijswijt solution of the cap-set problem \cite{CrootLevPach,EllenbergGijswijt,BCCGNSU}; $\PR_F(T)$ is Naslund's \emph{partition rank} \cite{Naslund} (coinciding with slice rank when $d=3$, and strictly refining it for $d\ge 4$); and $\Rk_F(T)$ is ordinary tensor rank \cite{BCS}. Because the locus $\{T:\GR(T)\le k\}$ is Zariski closed \cite[Lemma~5.3]{KMZ}, geometric rank is automatically invariant under border degeneration ($\underline{\GR}(T)=\GR(T)$), which enabled Kopparty, Moshkovitz and Zuiddam to prove the universal inequality $\Qb(T)\le\GR(T)\le\PR_{\Fb}(T)$ \cite[Theorems~1, 2, and~5]{KMZ} and thereby determine the exact border subrank of the matrix multiplication tensors \cite[Theorem~6.1]{KMZ}. Subsequent work has connected geometric rank to Derksen's $G$-stable rank \cite{Derksen}, to linear spaces of bounded-rank matrices and degenerate geometric rank \cite{AtkinsonLloyd,EisenbudHarris,GengLandsberg,Geng23,DPW}, to polynomial bounds on geometric rank in terms of subrank \cite{ChenYeBounds} and isotropy/completeness indices \cite{ChenYeIsotropy}, and to the structure-versus-randomness theory of multilinear forms and strength lower bounds over finite and infinite fields \cite{GowersWolf,Lovett,BHHKK,KazhdanZiegler,Janzer,Milicevic,AKZ,CohenMoshkovitzBilinear,CohenMoshkovitzDuke,MoshkovitzZhuQuasi,MoshkovitzZhuUniform,BailyLampert,ChenYe,ChenYeInf,ChenYePR,ChenZhao}.

Over a finite field $E$ of cardinality $q$, the \emph{analytic rank} of Gowers and Wolf \cite{GowersWolf} and Lovett \cite{Lovett} is the arithmetic counterpart of geometric rank:
\begin{equation}\label{eq:def-AR-intro}
\AR_E(T)=-\log_q\bias_E(T)=\sum_{r=1}^{d-1}n_r-\log_q\#Z(T)(E),
\end{equation}
where $\bias_E(T)=\mathbb{E}_{x^{(1)},\dots,x^{(d)}}\chi\bigl(T(x^{(1)},\dots,x^{(d)})\bigr)$ for any nontrivial additive character $\chi:E\to\CC^\times$. Analytic rank is linearly equivalent to geometric rank up to constants depending only on $d$ \cite{ChenYe,MoshkovitzZhuUniform,BailyLampert}: in particular, Baily and Lampert \cite[Theorem~2.5(2)]{BailyLampert} proved $\AR_E(T)\le(d-1)\GR(T)$ over every finite field $E$. For tensors $T$ with integer coefficients and mod-$p$ reductions $T_p=T\bmod p$, Kopparty, Moshkovitz and Zuiddam \cite[Theorems~6 and~8.1]{KMZ} established the asymptotic identity
\begin{equation}\label{eq:kmz-liminf}
\liminf_{p\to\infty}\AR_{\Fp}(T_p)=\GR(T),
\end{equation}
where $p$ ranges over all primes and $\GR(T)$ is computed over $\CC$ (equivalently $\Qbar$).

\subsection{The computational complexity questions}

Computing $\GR(T)$ is the problem of computing the dimension of an affine variety cut out by multilinear equations in $d-1$ blocks of variables ($n_3$ bilinear equations when $d=3$). For general affine varieties $V\subseteq\CC^N$ given by integer polynomials, Koiran \cite{Koiran} proved that deciding $\dim V\ge D$ lies in $\mathrm{PSPACE}$, and in the Arthur--Merlin class $\mathrm{AM}$ assuming the Generalized Riemann Hypothesis ($\mathrm{GRH}$); Koiran also noted that for arbitrary polynomial equations (encoding $3$-$\mathrm{SAT}$ directly into zero-dimensional feasibility), dimension computation is $\mathrm{NP}$-hard. However, a multilinear kernel variety $Z(T)$ always contains the trivial coordinate subspaces (in particular the origin, and $\{0\}\times\Fb^{n_2}$, $\Fb^{n_1}\times\{0\}$ when $d=3$), so $Z(T)$ is never empty and feasibility is trivial.

Kopparty, Moshkovitz and Zuiddam \cite[\S\S2, 9]{KMZ} asked for the complexity of computing geometric rank. Chen and Ye \cite[Corollary~6.17 and Remark~6.18]{ChenYeIsotropy} gave a randomized polynomial-time estimate $h\le\GR(T)\le O_d(h^{d-1})$ over finite fields and recorded the hardness question as open in 2025. Shitov subsequently proved $\mathrm{NP}$-hardness for geometric rank of order-three tensors over algebraically closed fields \cite{ShitovGR}. This settles the general hardness question. Here we seek a single family with controlled entries, a quantitative gap and exact equality of several ranks, including partition rank in higher orders.

For comparison, H{\aa}stad \cite{Hastad} proved $\mathrm{NP}$-hardness of ordinary tensor rank over $\QQ$ and $\mathrm{NP}$-completeness over finite fields (see also Schaefer and \v{S}tefankovi\v{c} \cite{SchaeferStefankovic} for $\exists\RR$-completeness over $\RR$ and Shitov \cite{ShitovRank} for undecidability over $\ZZ$, sharpened to fixed formats with one variable entry in \cite{GanzIntegralRank,GanzSubrings}); Bl\"aser, Ikenmeyer, Lysikov, Pandey and Schreyer \cite{BILPS} proved $\mathrm{NP}$-hardness of slice rank for $3$-tensors via non-maximal slice-rank equations and $3$-colouring gadgets; and earlier papers of the author established $\mathrm{NP}$-hardness and constant-factor hardness of complex tensor border rank and border cactus rank \cite{GanzBorderNP,GanzBorderAPX} as well as $\mathrm{NP}$-hardness of geometric border subrank and polynomial-feasibility equivalence of fixed-field subrank \cite{GanzSubrank}.

Four questions motivate the construction.
\begin{enumerate}[label=(\roman*)]
\item \emph{Higher orders.} For $d\ge 4$, partition rank can be smaller than slice rank. Appending a vector to a nonzero tensor gives partition rank one. How can we raise the order while retaining the same optimization problem and its approximation gap?
\item \emph{Exact and approximate analytic rank over a fixed finite field:} While counting points on arbitrary cubic hypersurfaces over $\FF_2$ is $\#\mathrm{P}$-complete \cite{EhrenfeuchtKarpinski}, analytic rank concerns the \emph{set-multilinear} bias of a $d$-linear form (equivalently $\#Z(T)(\Fq)$). Is computing $\AR_{\Fq}(T)$ (or $\bias_{\Fq}(T)$) $\#\mathrm{P}$-hard for a \emph{fixed} field $\Fq$ such as $\FF_2$, and is deciding $\AR_{\Fq}(T)\le t$ $\mathrm{NP}$-hard?
\item \emph{Tractable parameter regimes:} Where does the boundary between polynomial-time solvability and $\mathrm{NP}$-hardness lie when either the rank threshold $k$ (in $\GR(T)\le k$) or the smallest mode dimension $\min_r n_r$ is bounded, or when one passes from single-copy ranks to Strassen's asymptotic spectrum $\lim_{N\to\infty}\GR(T^{\boxtimes N})^{1/N}$?
\item \emph{The prime-varying analytic-rank gap:} In the fourth open problem of \cite[\S9]{KMZ}, Kopparty, Moshkovitz and Zuiddam asked how large the gap $\limsup_{p\to\infty}\AR_{\Fp}(T_p)-\liminf_{p\to\infty}\AR_{\Fp}(T_p)$ can be for tensors $T$ over $\ZZ$, and what governs the asymptotic behaviour of $(\AR_{\Fp}(T_p))_p$ across the primes.
\end{enumerate}

\subsection{Main results}

We start with an equality between a rank and a graph parameter. The same proof identifies the components responsible for the dimension, so we can also ask how many of them there are and how many points they contribute over a finite field.

\subsubsection*{1. Graph tensors, NP-hardness, and inapproximability of geometric rank}

Our hardness reductions rest on an stratification of the kernel variety for a family of binary tensors attached to properly $3$-coloured simple graphs $G=(V\sqcup H\sqcup D,E)$ (Section~\ref{sec:graph}). Each colour class is assigned to one of the three modes, and each edge $e\in E$ contributes a single entry equal to $1$, placed at the indices of its two endpoints in their respective modes and at a fresh \emph{private} index $\pi_e$ in the complementary third mode. Write $\tau(G)$ for the minimum vertex cover size of $G$.

\begin{maintheorem}[Graph tensors and kernel components; Theorems~\ref{thm:graph-GR-SR} and~\ref{thm:graph-components}]\label{thm:C}
Let $G=(V\sqcup H\sqcup D,E)$ be a properly $3$-coloured simple graph.
\begin{enumerate}[label=\textnormal{(\arabic*)}]
\item Over every field $F$, of arbitrary characteristic,
\[
\GR(T_G)=\SR_{\Fb}(T_G)=\SR_F(T_G)=\tau(G).
\]
If $G$ has no isolated vertices, then $T_G$ is concise in every characteristic, with flattening ranks $(|V|+|E(H,D)|,\,|H|+|E(V,D)|,\,|D|+|E(V,H)|)$.
\item The kernel variety $Z(T_G)\subseteq\Fb^{n_1}\times\Fb^{n_2}$ partitions into locally closed vector bundles $Z_S$ over coordinate tori $(\Fb^\times)^{n_0-|S|}$ indexed by subsets $S\subseteq V\sqcup H$ covering $E(V,H)$. Its top-dimensional irreducible components are all geometrically irreducible, rational over the prime field, and in canonical bijection with
\[
\begin{aligned}
\cM_{V,H}(G)=\bigl\{S\subseteq V\sqcup H:\ &S\text{ covers }E(V,H)\\
&\text{and }|S|+\#\{w\in D:N_G(w)\not\subseteq S\}=\tau(G)\bigr\}.
\end{aligned}
\]
Thus the number of top components equals the number of minimum vertex covers. Counting top components is $\#\mathrm{P}$-complete under polynomial-time Turing reductions on bipartite graph tensors ($D=\emptyset$), even for graphs with a perfect matching. For arbitrary concise binary tensors this gives $\#\mathrm{P}$-hardness.
\end{enumerate}
\end{maintheorem}

Applying Poljak's double edge subdivision $G\mapsto G''$ (replacing each edge $uv$ by a $3$-edge path $u-a_e-b_e-v$, which satisfies $\tau(G'')=\tau(G)+|E(G)|$ and carries a canonical linear-time proper $3$-colouring) yields $\mathrm{NP}$-hardness and explicit constant-factor inapproximability for geometric rank and every sandwiched invariant.

\begin{maintheorem}[Hardness on concise binary tensors; Theorem~\ref{thm:NP-hard-3}]\label{thm:A}
Fix an arbitrary field $F$ (of any characteristic). Given a concise tensor $T\in\{0,1\}^{n_1\times n_2\times n_3}$ (or a balanced tensor $T\in\{0,1\}^{N\times N\times N}$) and an integer $k$, deciding whether $\GR(T)\le k$ is $\mathrm{NP}$-hard under deterministic polynomial-time many-one reductions. The same holds simultaneously for $\SR_{\Fb}$, for $\SR_F$, and for every tensor invariant $f$ satisfying $\GR(T)\le f(T)\le\SR_F(T)$ pointwise.
\end{maintheorem}

\begin{maintheorem}[Constant-factor inapproximability; Theorem~\ref{thm:APX-hard-3}]\label{thm:B}
Fix an arbitrary field $F$ and any real $\varepsilon>0$. Unless $\mathrm{P}=\mathrm{NP}$, no polynomial-time algorithm approximates $\GR(T)$ within a multiplicative factor of $\frac{400}{399}-\varepsilon$ on concise $0/1$ $3$-tensors. The same inapproximability ratio holds for $\SR_{\Fb}$, $\SR_F$, and every invariant $f$ with $\GR\le f\le\SR_F$.
\end{maintheorem}

Shitov's theorem \cite{ShitovGR} gives the general hardness result. Theorem~\ref{thm:A} gives a reduction in which the same binary array works in every characteristic and its slice rank over the ground field agrees with its geometric rank. It also recovers slice-rank hardness \cite{BILPS}. Theorem~\ref{thm:B} quantifies the gap. Here a factor $\rho\ge1$ for a value $v$ means an output in $[v,\rho v]$. A symmetric guarantee $[v/\alpha,\alpha v]$ gives factor $\alpha^2$ by rescaling. Our deterministic hardness statement rules out a polynomial-time approximation scheme unless $\mathrm{P}=\mathrm{NP}$. A randomized scheme with bounded error would instead imply $\mathrm{NP}\subseteq\mathrm{BPP}$.

\subsubsection*{2. Exact polynomial-time tractability for small thresholds and bounded mode dimension}

Section~\ref{sec:hard} treats two different restrictions. The threshold test uses arithmetic and equality tests in the ground field. For bounded mode dimension we state a bit-complexity result with explicit coefficient encodings.

\begin{maintheorem}[Polynomial-time tractable regimes; Theorems~\ref{thm:GR-le-2} and~\ref{thm:fixed-dim-P}]\label{thm:G}
The following exact tractability results hold for $3$-tensors:
\begin{enumerate}[label=\textnormal{(\arabic*)}]
\item \emph{Low thresholds ($k\le 2$), arbitrary format and field:} Over every field $F$ (finite or infinite, of any characteristic, including $\FF_2$), for every $T\in F^{n_1}\otimes F^{n_2}\otimes F^{n_3}$:
\begin{itemize}
\item $\GR(T)=0$ if and only if $T=0$, and $\GR(T)\le 1$ if and only if $\SR_{\Fb}(T)\le 1$, if and only if $\SR_F(T)\le 1$, if and only if $\min\bigl(\rk_1(T),\rk_2(T),\rk_3(T)\bigr)\le 1$;
\item $\GR(T)\le 2$ if and only if at least one of three algebraic conditions holds: $\rk_1(T)\le 2$, every $3\times 3$ minor of the slice pencil $M(x)$ vanishes identically in $F[x_1,\dots,x_{n_1}]$, or the greatest common divisor in $F[x_1,\dots,x_{n_1}]$ of all $2\times 2$ minors of $M(x)$ has positive degree.
\end{itemize}
Consequently, deciding $\GR(T)\le k$ for $k\in\{0,1,2\}$ runs in deterministic polynomial time ($O(n_1^3 n_2^3 n_3^3)$ field operations).
\item \emph{Bounded smallest mode dimension:} For every $3$-tensor $T$ with smallest mode dimension $c=\min(n_1,n_2,n_3)$, permuting modes so that $n_1=c$ yields the closed determinantal formula
\[
\GR(T)=\min_{0\le r\le c}\bigl(c-\dim V_{\le r}(T)+r\bigr),\qquad V_{\le r}(T)=\bigl\{x\in\Fb^c:\rk M(x)\le r\bigr\}.
\]
Consequently, for every fixed $c\ge 1$, computing $\GR(T)$ exactly on $n_1\times n_2\times c$ tensors over $\QQ$ or over any finite field $\Fq$ lies in deterministic polynomial time $\mathrm{P}$.
\end{enumerate}
\end{maintheorem}

The case of fixed threshold $k=3$ with all modes unbounded remains separate (Question~\ref{q:fixed-k}).

\subsubsection*{3. Analytic rank over finite fields: $\#\mathrm{P}$-completeness}

In Section~\ref{sec:AR} we turn to analytic rank. Counting $\Fq$-points across the vector-bundle strata of $Z(T_G)$ yields an exact closed-form polynomial in $q$, and summing out path strata on a subdivided multigraph $G_0''$ transforms $\#Z(T_{G_0''})(\Fq)$ into an antiferromagnetic two-spin partition function. Combining this identity with trace-paired Weil restriction of scalars resolves both the exact counting complexity and the decision/approximation complexity of analytic rank over every fixed finite field $\Fq$, including $\FF_2$.

\begin{maintheorem}[Analytic rank over growing and fixed finite fields; Theorems~\ref{thm:AR-growing}, \ref{thm:two-spin-3}, \ref{thm:sharpP-3}, and~\ref{thm:AR-fixed-NP}]\label{thm:D}
The following results govern analytic rank on order-$3$ tensors over finite fields:
\begin{enumerate}[label=\textnormal{(\arabic*)}]
\item \emph{Exact count and growing extensions:} For every properly $3$-coloured simple graph $G$ and every prime power $q$,
\begin{gather*}
\#Z(T_G)(\Fq)=\sum_{\substack{S\subseteq V\sqcup H\\ S\text{ covers }E(V,H)}}(q-1)^{n_0-|S|}\,q^{P-c(S)},\\
\tau(G)-n_0\log_q 2\ \le\ \AR_{\Fq}(T_G)\ \le\ \tau(G)-n_0\log_q(1-1/q).
\end{gather*}
Consequently, for every fixed prime $p$ and $\varepsilon>0$, given a concise $0/1$ $3$-tensor $T$ and $m$ in unary, approximating $\AR_{\FF_{p^m}}(T)$ within additive error $\frac{1}{2}-\varepsilon$ is $\mathrm{NP}$-hard.
\item \emph{Two-spin identity and $\#\mathrm{P}$-completeness at fixed $q$:} For every multigraph $G_0=(V_0,E_0)$ (loops and parallel edges permitted) on $n$ vertices and $m$ edges,
\[
\#Z(T_{G_0''})(\Fq)=q^{2m-n}\sum_{A\subseteq V_0}(q-1)^{|A|}\prod_{e\in E_0} M_q\bigl(\sigma_A(u_e),\sigma_A(v_e)\bigr),
\]
where $M_q=\begin{psmallmatrix}1 & q\\ q & 2q-1\end{psmallmatrix}$ and $\sigma_A(u)=0$ if $u\in A$ and $1$ if $u\notin A$. For every fixed prime power $q$ (including $q=2$), computing $\#Z(T)(\Fq)$ (equivalently $\bias_{\Fq}(T)=q^{-\AR_{\Fq}(T)}$) on concise $0/1$ $3$-tensors is $\#\mathrm{P}$-complete under polynomial-time Turing reductions (with a single query per two-spin instance when $q=2$).
\item \emph{Decision and inapproximability at fixed $q$:} Fix any prime power $q$. Given a $3$-tensor $T$ over $\Fq$ (with entries in $\{0,1\}$ when $q=2$) and a rational threshold $t$, deciding $\AR_{\Fq}(T)\le t$ is $\mathrm{NP}$-hard. Moreover, there exist absolute constants $c_q,\varepsilon_q>0$ such that approximating $\AR_{\Fq}(T)$ within additive error $c_q\sqrt{n_1+n_2}$, or within multiplicative factor $1+\varepsilon_q$, is $\mathrm{NP}$-hard.
\end{enumerate}
\end{maintheorem}

We provide two proofs of $\#\mathrm{P}$-hardness in part~(2): a short reduction from Dyer, Goldberg and Jerrum's weighted Boolean $\#\mathrm{CSP}$ dichotomy \cite[Theorem~4]{DGJ} (using one oracle call at $q=2$ and $n+1$ pendant-vertex calls for $q\ge 3$), and a completely self-contained bivariate Vandermonde interpolation on concise simple-graph tensors recovering the full independence polynomial of any $3$-regular simple graph \cite{Greenhill}.

\subsubsection*{4. Higher-order tensors: partition rank, $d$-slice rank, $d$-geometric rank, and all-order analytic rank}

In Section~\ref{sec:higher} we lift all complexity and counting theorems to arbitrary tensor orders $d\ge 3$. For a $3$-tensor $T\in F^{n_1}\otimes F^{n_2}\otimes F^{n_3}$, define its order-$d$ diagonal lift
\[
T^{(d)}=\sum_{i=1}^{n_1}\sum_{j=1}^{n_2}\sum_{\ell=1}^{n_3} T_{ij\ell}\,e_i\otimes e_j\otimes \underbrace{e_\ell\otimes\dots\otimes e_\ell}_{d-2\text{ times}}\ \in\ F^{n_1}\otimes F^{n_2}\otimes(F^{n_3})^{\otimes(d-2)}.
\]

\begin{maintheorem}[All-order partition rank, geometric rank, and analytic rank; Theorems~\ref{thm:lift-graph}, \ref{thm:PR-NP-hard}, and~\ref{thm:all-order-AR}]\label{thm:F}
Fix any integer $d\ge 3$.
\begin{enumerate}[label=\textnormal{(\arabic*)}]
\item \emph{Exact collapse on lifted graph tensors:} For every $3$-tensor $T$, $\GR(T^{(d)})=\min_{K\subseteq[n_3]}(\codim Z_K+n_3-|K|)$, where $Z_K$ is the common zero locus of the bilinear slices indexed by $K$. For every properly $3$-coloured simple graph $G$ and every field $F$,
\[
\GR(T_G^{(d)})=\PR_{\Fb}(T_G^{(d)})=\PR_F(T_G^{(d)})=\SR_{d,\Fb}(T_G^{(d)})=\SR_{d,F}(T_G^{(d)})=\tau(G).
\]
\item \emph{$\mathrm{NP}$-hardness and inapproximability in every order:} Over every field $F$, deciding $\PR_{\Fb}(T)\le r$, $\PR_F(T)\le r$, $\SR_{d,F}(T)\le r$, $\GR(T)\le r$, or $f(T)\le r$ for any invariant $\GR\le f\le\SR_{d,F}$ on $0/1$ $d$-tensors is $\mathrm{NP}$-hard (even when $d$ is part of the input in unary), and $\mathrm{NP}$-hard to approximate within factor $\frac{400}{399}-\varepsilon$. Over any fixed finite field $\Fq$, deciding $\PR_{\Fq}(T)\le r$ and deciding $\SR_{d,\Fq}(T)\le r$ are $\mathrm{NP}$-complete.
\item \emph{All-order $\#\mathrm{P}$-completeness and fixed-field $\mathrm{NP}$-hardness of analytic rank:} For every properly $3$-coloured graph $G$ and every prime power $q$, $\#Z(T_G^{(d)})(\Fq)$ is given by the exact closed form~\eqref{eq:all-order-count}. Consequently, for every fixed $q$ (including $q=2$) and every fixed $d\ge 3$, computing $\#Z(T)(\Fq)$ (equivalently $\bias_{\Fq}(T)$) on $0/1$ $d$-tensors is $\#\mathrm{P}$-complete, and deciding $\AR_{\Fq}(T)\le t$ is $\mathrm{NP}$-hard and $\Omega\bigl((n_1+\dots+n_{d-1})^{1/2}\bigr)$-additively and constant-factor multiplicatively inapproximable.
\end{enumerate}
\end{maintheorem}

\subsubsection*{5. Asymptotic spectrum collapse and border subrank of graph tensors}

In Section~\ref{sec:subrank} we contrast the single-copy $\mathrm{NP}$-hardness of $T_G$ with its asymptotic behaviour under Kronecker powers $T_G^{\boxtimes N}$ and study its subrank and border subrank. For a probability distribution $P$ on $E(G)$, write $P_1,P_2,P_3$ for the three mode marginals of the corresponding distribution on $\supp(T_G)$, $H(\cdot)$ for binary Shannon entropy, $\sigma_\theta(G)=\max_P\sum_{i=1}^3\theta_i H(P_i)$ for $\theta=(\theta_1,\theta_2,\theta_3)$ in the probability $2$-simplex $\Theta$, and $\sigma(G)=\max_P\min_{1\le i\le 3}H(P_i)=\min_{\theta\in\Theta}\sigma_\theta(G)$.

\begin{maintheorem}[Asymptotic spectrum tractability, supermultiplicativity, and border subrank; Theorems~\ref{thm:asymp-graph}, \ref{thm:asymp-polytime}, and~\ref{thm:border-subrank-graph}]\label{thm:H}
Let $G$ be a properly $3$-coloured simple graph with matching number $\nu(G)$ and vertex cover number $\tau(G)$.
\begin{enumerate}[label=\textnormal{(\arabic*)}]
\item \emph{Exact asymptotic collapse and Kronecker supermultiplicativity:} The support of $T_G$ is free and tight. Over every field $F$,
\[
\Qt_F(T_G)=\lim_{N\to\infty}\Qb(T_G^{\boxtimes N})^{1/N}=\lim_{N\to\infty}\GR(T_G^{\boxtimes N})^{1/N}=\SRt_F(T_G)=2^{\sigma(G)},
\]
Strassen's upper support functionals satisfy $\zeta^\theta(T_G)=2^{\sigma_\theta(G)}$ for all $\theta\in\Theta$ (and over $\CC$ the quantum functionals satisfy $F^\theta(T_G)=2^{\sigma_\theta(G)}$), and $\nu(G)\le 2^{\sigma(G)}\le\min(|X|,|Y|,|Z|)$. On the odd cycles $C_{3k}$ ($k\ge 3$ odd) with cyclic $(k,k,k)$-colouring, $2^{\sigma(C_{3k})}=3k\cdot 2^{-2/3}>\frac{3k+1}{2}=\GR(T_{C_{3k}})=\SR_F(T_{C_{3k}})$, proving strict Kronecker supermultiplicativity of geometric rank and slice rank (with asymptotic ratio $2^{1/3}\approx 1.25992$).
\item \emph{One-shot vs.\ asymptotic complexity split:} Given a tight $0/1$ $3$-tensor $T$ (and deciding tightness itself lies in $\mathrm{P}$), $\theta\in\Theta\cap\QQ^3$, and $\varepsilon>0$, the quantities $\sigma(G)$, $\sigma_\theta(G)$, $\Qt(T)$, $\SRt(T)$, $\GRt(T)$, and $\zeta^\theta(T)$ can be computed to precision $\varepsilon$ in deterministic time $\mathrm{poly}(|T|,\log(1/\varepsilon))$, whereas single-copy $\GR(T_G)=\SR(T_G)=\tau(G)$ is $\mathrm{NP}$-hard and $\mathrm{APX}$-hard.
\item \emph{Slice-removal and exact border subrank on all odd cycles:} Over any algebraically closed field, $\Qb(T+a\otimes M)\le\Qb(T)+1$, and for every $U\subseteq V(G)$,
\[
\nu(G)\ \le\ \Q_F(T_G)\ \le\ \Qb(T_G)\ \le\ |U|+\bigl\lfloor 2^{\sigma(G-U)}\bigr\rfloor.
\]
Under the $(k,k,1)$ proper $3$-colouring of every odd cycle $C_{2k+1}$ ($k\ge 1$), $\sigma(C_{2k+1})<\log_2(k+1)$, so for all $k\ge 1$ and $j\ge 0$, $\Q_F(T_{C_{2k+1}\sqcup jK_2})=\Qb(T_{C_{2k+1}\sqcup jK_2})=\nu=k+j<\GR=k+1+j$.
\end{enumerate}
\end{maintheorem}

\subsubsection*{6. The prime-varying analytic-rank gap, Galois class functions, and arithmetic realization}

Finally, in Section~\ref{sec:gap} we study the fourth open problem of Kopparty, Moshkovitz and Zuiddam \cite[\S9]{KMZ}: the behaviour of $(\AR_{\Fp}(T_p))_{p\text{ prime}}$ and the size of $\limsup_p\AR_{\Fp}(T_p)-\liminf_p\AR_{\Fp}(T_p)$ for tensors $T$ over $\ZZ$.

We make explicit at the outset what was already proved in the author's earlier paper \cite{GanzOscillation} (\texttt{hexagon:2612.04006v1}) and what is new here. In \cite{GanzOscillation}---which settled order-three oscillation of $\AR_{\Fqm}(T)$ along extensions of a fixed finite field $\Fq$ after Tanaka's order-$d\ge 4$ counterexamples \cite{Tanaka} to the limit claim of \cite[Theorem~4.3]{ChenYe}---Section~14 lifted gated Frobenius chains to rings of integers of cyclic number fields:
\begin{itemize}
\item \cite[Theorem~F and Corollary~14.2]{GanzOscillation} constructed the integral $4\times 4\times 4$ tensor $B((\lambda,\gamma),(u,v))=(\lambda v,\lambda u+\gamma\bar{v})$ over $\ZZ[i]^2\times\ZZ[i]^2$, proved its exact point counts $\#Z(B_p)(\Fp)=2p^5+3p^4-6p^3+2p^2$ for $p\equiv 1\pmod 4$ and $3p^4-2p^2$ for $p\equiv 3\pmod 4$, and deduced $\GR(B)=3$ with $\AR_{\Fp}(B_p)\to 3$ along $p\equiv 1\pmod 4$ and $\AR_{\Fp}(B_p)\to 4$ along $p\equiv 3\pmod 4$;
\item \cite[Theorem~14.1]{GanzOscillation} constructed for every degree-$k$ cyclic number field $F/\QQ$ an integral $2k\times 2k\times 2k$ tensor $T^F$ with $\GR(T^F)=2k-\lfloor k/2\rfloor$ and prime limits $2k-f\lfloor k/(2f)\rfloor$ ($f\mid k$) on prime sets of density $\varphi(f)/k$, which at $f=1$ vs.\ $f=k$ already yields an unbounded gap $\lfloor k/2\rfloor$.
\end{itemize}
In Section~\ref{sec:gap} we include the short self-contained point count of $B$ for completeness and establish four new results on the prime-varying problem---including complete solutions to Open Questions~16.5 (up to translation) and~16.7 of \cite{GanzOscillation}:

\begin{maintheorem}[Prime-varying gap bounds, Galois structure, and realization; Theorems~\ref{thm:prime-bounds}, \ref{thm:galois-primes}, and~\ref{thm:etale-realization}]\label{thm:E}
Let $T$ be an integral tensor with mod-$p$ reductions $T_p=T\bmod p$.
\begin{enumerate}[label=\textnormal{(\arabic*)}]
\item \emph{Direct-sum amplification and universal relative gap bounds:} Taking direct powers $B^{\oplus k}$ of the $4\times 4\times 4$ Gaussian-integer tensor $B$ of \cite[Theorem~F and Corollary~14.2]{GanzOscillation} yields $\limsup_p\AR_{\Fp}(B_p^{\oplus k})-\liminf_p\AR_{\Fp}(B_p^{\oplus k})=k=\frac{1}{3}\GR(B^{\oplus k})$ from fixed-size blocks. In the opposite direction, for every order $d\ge 3$ and every nonzero integral $d$-tensor $T$,
\[
\limsup_{p\to\infty}\AR_{\Fp}(T_p)-\liminf_{p\to\infty}\AR_{\Fp}(T_p)\ \le\ (d-2)\,\GR(T).
\]
Furthermore, lifting cyclic partite-hypergraph tensors \cite{AHK,Tanaka} over cyclic number fields yields integral $d$-tensors ($d\ge 4$) whose relative prime gap $\bigl(\limsup_p\AR_{\Fp}(T_p)-\GR(T)\bigr)/\GR(T)$ exceeds $\frac{d-3}{2}-\varepsilon$ for every $\varepsilon>0$. Thus the supreme relative prime-gap constant $\Delta_d^{\ZZ}$ satisfies
\[
\tfrac{1}{3}\ \le\ \Delta_3^{\ZZ}\ \le\ 1,\qquad \max\bigl\{\tfrac{1}{3},\,\tfrac{d-3}{2}\bigr\}\ \le\ \Delta_d^{\ZZ}\ \le\ d-2\quad(d\ge 4).
\]
\item \emph{Chebotarev--Lang--Weil structure and convergence dichotomy:} For every integral $d$-tensor $T$ ($d\ge 2$), there exist a finite Galois extension $L/\QQ$ with group $G=\Gal(L/\QQ)$, a nonzero integer $B_0$, and a conjugacy-invariant function $\delta_T:G\to\ZZ_{\ge 0}$ with $\delta_T(1_G)=0$ such that for all primes $p\nmid B_0$,
\[
\AR_{\Fp}(T_p)=\GR(T)+\delta_T(\Frob_p)+O_T\Bigl(\frac{1}{\log p}\Bigr).
\]
Consequently, the set $\Lambda_{\mathrm{prime}}(T)$ of accumulation points of $(\AR_{\Fp}(T_p))_p$ is a finite subset of $\ZZ\cap[\GR(T),(d-1)\GR(T)]$, each value is attained on a set of primes of positive natural density, and $\lim_{p\to\infty}\AR_{\Fp}(T_p)$ exists if and only if the stabilizers of the top-dimensional geometric components cover $G$ (which by Jordan's theorem is equivalent to a $\QQ$-rational top component whenever the top locus is $\QQ$-irreducible, yet holds without any $\QQ$-rational top component on an explicit biquadratic $\QQ(\sqrt{2},\sqrt{3})$ tensor; Proposition~\ref{prop:klein-four}).
\item \emph{Arithmetic \'etale-trace realization:} Over every finite field $\Fq$ (along extensions $\Fqm$) and over $\ZZ$ (along primes $p$, stratified by residue degree $f_p\mid N$ in a cyclic degree-$N$ number field), every divisibility-antitone integer profile on $\Div(N)$ is realized up to an explicit additive constant $(2\sigma(N)-1)H$ by direct sums of \'etale-trace atom tensors. In particular, every finite nonempty set $S\subset\ZZ$ occurs (up to a positive integer shift $S+c$) as the prime accumulation set $\Lambda_{\mathrm{prime}}(T)$ of an explicit integral $d$-tensor $T$ ($d\ge 3$).
\end{enumerate}
\end{maintheorem}

\subsection{Summary of the tensor rank complexity landscape}

Table~\ref{tab:landscape} separates general hardness from the restrictions and approximation guarantees proved here. For integer input over $\CC$, the dimension bounds of \cite{Koiran} apply to geometric rank.

\begin{table}[htbp]
\centering
\small
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{1.92in}>{\raggedright\arraybackslash}p{1.52in}>{\raggedright\arraybackslash}p{1.60in}@{}}
\toprule
\textbf{Tensor invariant} & \textbf{Complexity} & \textbf{Source / status} \\
\midrule
Ordinary rank $\Rk_F(T)\le r$ ($d\ge 3$) & $\mathrm{NP}$-complete ($\Fq$); $\mathrm{NP}$-hard ($\QQ,\CC$); $\exists\RR$-complete ($\RR$); $\Sigma_1^0$-complete ($\ZZ$) & H{\aa}stad \cite{Hastad}; Schaefer--\v{S}tefankovi\v{c} \cite{SchaeferStefankovic}; Shitov \cite{ShitovRank}; \cite{GanzIntegralRank} \\
Border rank $\Rkb_{\CC}(T)\le r$ ($d=3$) & $\mathrm{NP}$-hard and $\mathrm{APX}$-hard ($0/1$ tensors) & \cite{GanzBorderNP,GanzBorderAPX} \\
Slice rank $\SR_{3,F}(T)\le k$ ($d=3$) & $\mathrm{NP}$-hard (every $F$); $\mathrm{APX}$-hard ($<\frac{400}{399}$) & \cite{BILPS}; \textbf{Theorems~\ref{thm:A}, \ref{thm:B}} \\
Higher-order slice rank $\SR_{d,F}(T)\le k$ ($d\ge 4$) & $\mathrm{NP}$-hard \& $\mathrm{APX}$-hard (every $F$); $\mathrm{NP}$-complete ($\Fq$) & \textbf{Theorem~\ref{thm:F}} \\
Partition rank $\PR_F(T),\,\PR_{\Fb}(T)\le k$ ($d\ge 4$) & $\mathrm{NP}$-hard \& $\mathrm{APX}$-hard (every $F$); $\mathrm{NP}$-complete ($\PR_{\Fq}$) & \textbf{Theorem~\ref{thm:F}} \\
Geometric rank ($d=3$) & $\mathrm{NP}$-hard in general & Shitov \cite{ShitovGR} \\
Geometric rank ($d\ge 3$), concise binary & Gap hardness below $400/399$ in every characteristic & Theorems~\ref{thm:A}, \ref{thm:B}, \ref{thm:F} \\
Geometric rank ($d=3$) & $k\le 2$ over any field$^*$, or bounded mode over $\QQ,\Fq$ & Theorem~\ref{thm:G} (polynomial time) \\
Exact bias / $\#Z(T)(\Fq)$ ($d\ge 3$, fixed $\Fq$, incl.\ $\FF_2$) & $\#\mathrm{P}$-complete ($0/1$ tensors) & \textbf{Theorems~\ref{thm:D}(2), \ref{thm:F}(3)} \\
Analytic rank $\AR_{\Fq}(T)\le t$ ($d\ge 3$, fixed $\Fq$) & $\mathrm{NP}$-hard; $\Omega(\sqrt{\sum n_r})$-additive \& $\mathrm{APX}$-hard & \textbf{Theorems~\ref{thm:D}(3), \ref{thm:F}(3)} \\
Subrank $\Q_F(T)\ge r$ and border subrank $\Qb(T)\ge r$ & $\Q_F\equiv_p$ poly.\ feasibility over $F$; $\Qb$ $\mathrm{NP}$-hard (every char.) & \cite{GanzSubrank,GanzSubrings} \\
Asymptotic ranks $\Qt,\SRt,\GRt,\zeta^\theta$ on tight $0/1$ tensors & Deterministic $\mathrm{poly}(|T|,\log(1/\varepsilon))$ convex program & \textbf{Theorem~\ref{thm:H}}; Strassen \cite{Strassen91}; \cite{CVZ} \\
\bottomrule
\end{tabular}
\caption{Computational complexity of tensor rank invariants on explicit coordinate tensors. $^*$For the threshold test we count field operations and equality tests.}\label{tab:landscape}
\end{table}

\subsection{Organisation and conventions}

Section~\ref{sec:prelim} establishes our algebraic-geometric conventions, proves mode symmetry and the closed determinantal-locus formula for $\GR(T)$, proves the all-order Krull inequality $\GR(T)\le\PR_{\Fb}(T)$, and recalls character-bias and Galois-descent lemmas. Section~\ref{sec:graph} constructs the properly $3$-coloured graph tensor $T_G$, proves its conciseness, proves the vector-bundle stratification and $\GR(T_G)=\SR_F(T_G)=\tau(G)$, classifies all top-dimensional irreducible components of $Z(T_G)$ (proving Theorem~\ref{thm:C}), and works out explicit small-graph examples. Section~\ref{sec:hard} proves $\mathrm{NP}$-hardness and $(400/399-\varepsilon)$-inapproximability (Theorems~\ref{thm:A} and~\ref{thm:B}) alongside the deterministic polynomial-time algorithms for $\GR(T)\le 2$ and for fixed smallest mode dimension $c$ over $\QQ$ and finite fields (Theorem~\ref{thm:G}). Section~\ref{sec:AR} proves the finite-field kernel point-count formula, the multigraph two-spin identity, $\#\mathrm{P}$-completeness of exact analytic rank over every fixed $\Fq$ (by two independent proofs), and fixed-field decision and approximation $\mathrm{NP}$-hardness via trace-paired Weil restriction (Theorem~\ref{thm:D}). Section~\ref{sec:higher} develops the order-$d$ diagonal lift $T^{(d)}$ and establishes all-order $\mathrm{NP}$-hardness/inapproximability of partition rank, $d$-slice rank, and $d$-geometric rank, as well as all-order closed-form point counts and $\#\mathrm{P}$-completeness of fixed-field analytic rank (Theorem~\ref{thm:F}). Section~\ref{sec:subrank} analyses subrank, border subrank, and the polynomial-time collapse of Strassen's asymptotic spectrum on graph tensors (Theorem~\ref{thm:H}). Section~\ref{sec:gap} (expanding Section~5 of the initial deposit of this work) treats the prime-varying analytic-rank sequence $(\AR_{\Fp}(T_p))_p$, situating the Gaussian-integer construction of \cite{GanzOscillation} and proving Theorem~\ref{thm:E}. Section~\ref{sec:comp} documents independent exhaustive C++ checks of our closed-form identities and algorithms on finite instances (no proof depends on computation), and Section~\ref{sec:open} collects open problems.

\section{Multilinear kernel varieties and tensor rank preliminaries}\label{sec:prelim}

In this section we fix notation, state precise definitions of the tensor invariants studied throughout the paper, prove the closed rank-locus formula and mode-permutation symmetry of geometric rank in all orders, verify the characteristic-free Krull sandwich $\Qb(T)\le\GR(T)\le\PR_{\Fb}(T)\le\PR_F(T)\le\SR_{d,F}(T)$, and record the character-bias and Galois-descent identities used in Sections~\ref{sec:AR}--\ref{sec:gap}.

\subsection{Affine varieties, dimension, and Galois descent}

Let $F$ be an arbitrary field and $\Fb$ an algebraic closure of $F$. For $M\ge 0$, we identify affine $M$-space $\AAf^M(\Fb)$ with $\Fb^M$, endowed with the Zariski topology. An \emph{affine algebraic set} (or \emph{variety}, which we do not require to be irreducible) $V\subseteq\Fb^M$ is the common zero locus $V(I)=\{x\in\Fb^M:f(x)=0\ \forall f\in I\}$ of an ideal $I\subseteq\Fb[x_1,\dots,x_M]$; we say that $V$ is \emph{defined over $F$} if $V=V(I_0)$ for a subset $I_0\subseteq F[x_1,\dots,x_M]$ (note that in positive characteristic we also require the full radical ideal $I_{\Fb}(V)=\{f\in\Fb[x_1,\dots,x_M]:f|_V\equiv 0\}$ to be generated by $I_{\Fb}(V)\cap F[x_1,\dots,x_M]$ whenever we invoke Lang--Weil rational point estimates \cite{LangWeil}; over a perfect field $F$ such as $\QQ$ or $\Fq$, set-theoretic stability under $\Gal(\Fb/F)$ automatically ensures this by Lemma~\ref{lem:speiser} below). For any subset $V\subseteq\Fb^M$ and extension $E/F$ with $E\subseteq\Fb$, we write $V(E)=V\cap E^M$.

The \emph{dimension} $\dim V$ of a nonempty locally closed subset $V\subseteq\Fb^M$ is the Krull dimension of its Zariski closure $\overline{V}$ (with $\dim\emptyset=-\infty$), and its \emph{codimension} in $\Fb^M$ is $\codim_{\Fb^M} V=M-\dim V$. Every nonempty algebraic set $V$ decomposes uniquely into finitely many maximal irreducible closed subsets $V=C_1\cup\dots\cup C_s$, its \emph{irreducible components}, and $\dim V=\max_{1\le i\le s}\dim C_i$. We call an irreducible component $C_i$ of $V$ with $\dim C_i=\dim V$ a \emph{top-dimensional component} (or \emph{top component}) of $V$. More generally, if $V=\bigcup_{a\in\cA} W_a$ is a finite union of locally closed subsets $W_a\subseteq\Fb^M$, then $\overline{V}=\bigcup_{a\in\cA}\overline{W_a}$, and hence
\begin{equation}\label{eq:dim-finite-union}
\dim V=\max_{a\in\cA}\dim W_a.
\end{equation}

We will repeatedly use two basic dimension principles from commutative algebra and algebraic geometry \cite[Chapter~I]{Hartshorne}, \cite[Chapter~11]{AtiyahMacdonald}:
\begin{enumerate}[label=(D\arabic*)]
\item \emph{Fibre dimension for vector bundles over locally closed bases:} Let $U\subseteq\Fb^{m_1}$ be an irreducible locally closed set and let $\cE\subseteq U\times\Fb^{m_2}$ be cut out over $U$ by a system of linear equations in the second factor whose coefficient matrix depends regularly on $u\in U$ and has constant rank $r$ for all $u\in U$. Then $\cE$ is irreducible of dimension $\dim U+(m_2-r)$. (Indeed, covering $U$ by the principal open loci where an $r\times r$ minor is nonvanishing exhibits $\cE\to U$ locally as a trivial vector bundle $U'\times\Fb^{m_2-r}$, which is irreducible of dimension $\dim U+m_2-r$; since $U$ is irreducible, any two nonempty open subsets of $U$ intersect, so their preimages intersect densely in $\cE$.)
\item \emph{Krull's Principal Ideal Theorem:} If $f_1,\dots,f_r\in\Fb[x_1,\dots,x_M]$ are polynomials whose common zero locus $V(f_1,\dots,f_r)$ is nonempty (for instance, when $f_1(0)=\dots=f_r(0)=0$), then every irreducible component of $V(f_1,\dots,f_r)$ has dimension at least $M-r$; in particular, $\codim_{\Fb^M} V(f_1,\dots,f_r)\le r$.
\end{enumerate}

\begin{lemma}[Galois descent of radical ideals over perfect fields]\label{lem:speiser}
Let $F$ be a perfect field with algebraic closure $\Fb$ and Galois group $\Gamma=\Gal(\Fb/F)$ acting coefficientwise on $\Fb[x_1,\dots,x_M]$ and coordinatewise on $\Fb^M$. A closed algebraic set $W\subseteq\Fb^M$ satisfies $\gamma(W)=W$ for all $\gamma\in\Gamma$ if and only if its radical ideal $J=I_{\Fb}(W)\subseteq\Fb[x_1,\dots,x_M]$ satisfies $J=(J\cap F[x_1,\dots,x_M])\cdot\Fb[x_1,\dots,x_M]$. When $F=\Fq$ is finite, it suffices that $\varphi_q(W)=W$, where $\varphi_q(z_1,\dots,z_M)=(z_1^q,\dots,z_M^q)$ is the $q$-power Frobenius.
\end{lemma}

\begin{proof}
Because $F$ is perfect, $\Fb/F$ is Galois and $\Fb^\Gamma=F$. For any $f\in\Fb[x_1,\dots,x_M]$, $\gamma\in\Gamma$, and $z\in\Fb^M$, we have $\gamma(f(z))=f^\gamma(\gamma(z))$, where $f^\gamma$ is obtained by applying $\gamma$ to the coefficients of $f$. If $\gamma(W)=W$ for all $\gamma\in\Gamma$, then $f\in J$ implies $f^\gamma(w)=\gamma(f(\gamma^{-1}(w)))=0$ for all $w\in W$, so $f^\gamma\in J$. Filtering $J=\bigcup_{D\ge 0} J_{\le D}$ by total degree, each $J_{\le D}$ is a finite-dimensional $\Fb$-subspace of $\Fb\otimes_F F[x_1,\dots,x_M]_{\le D}$ invariant under the semilinear action of $\Gamma$. By Speiser's Galois-descent lemma \cite[Chapter~X, \S2]{SerreLocal} (proved elementarily by picking an $F$-linear reduced-echelon basis of $J_{\le D}$: its leading-monomial normalization forces every basis polynomial to be fixed by $\Gamma$, hence in $F[x_1,\dots,x_M]_{\le D}$), we have $J_{\le D}=\Fb\otimes_F(J_{\le D}\cap F[x_1,\dots,x_M])$, so $J$ is generated over $\Fb[x]$ by $J\cap F[x]$. Conversely, if $J$ is generated by polynomials in $F[x]$, their zero set $W$ is manifestly $\Gamma$-stable. For $F=\Fq$, the $q$-power map generates a dense cyclic subgroup of $\Gal(\Fb/\Fq)$, and every polynomial $f\in\Fb[x]$ has coefficients in some finite extension $\FF_{q^m}$, so $\varphi_q$-invariance of $W$ implies $\varphi_q(J_{\le D})=J_{\le D}$ and hence full $\Gal(\Fb/\Fq)$-invariance.
\end{proof}

\subsection{Definitions of tensor rank invariants}

Let $T\in F^{n_1}\otimes\dots\otimes F^{n_d}$ ($d\ge 2$). Write $[d]=\{1,\dots,d\}$.

\begin{definition}[Ordinary rank, slice rank, and partition rank]\label{def:ranks}
\begin{enumerate}[label=\textnormal{(\arabic*)}]
\item The \emph{tensor rank} $\Rk_F(T)$ is the least integer $r\ge 0$ such that $T=\sum_{s=1}^r v^{(1)}_s\otimes\dots\otimes v^{(d)}_s$ for vectors $v^{(j)}_s\in F^{n_j}$. Over $F=\CC$ (or any algebraically closed field in the Zariski topology), the \emph{border rank} $\Rkb(T)$ is the least $r$ such that $T$ lies in the closure of $\{S:\Rk(S)\le r\}$.
\item For $d\ge 3$, a nonzero tensor $S\in F^{n_1}\otimes\dots\otimes F^{n_d}$ has \emph{slice rank $1$ over $F$} if there exist an index $j\in[d]$, a vector $v\in F^{n_j}$, and a $(d-1)$-tensor $U\in\bigotimes_{i\ne j} F^{n_i}$ such that $S=v\otimes_j U$ (where $\otimes_j$ places $v$ in mode $j$). The \emph{$d$-slice rank over $F$}, written $\SR_{d,F}(T)$ (or simply $\SR_F(T)$, and $\SR(T):=\SR_{\Fb}(T)$ over $\Fb$), is the least $r\ge 0$ such that $T$ is a sum of $r$ tensors of slice rank $1$ over $F$ \cite{TaoBlog,SawinTao}.
\item For $d\ge 3$, a nonzero tensor $S\in F^{n_1}\otimes\dots\otimes F^{n_d}$ has \emph{partition rank $1$ over $F$} if there exist a proper nonempty subset $I\subsetneq[d]$ ($1\le |I|\le d-1$) and tensors $P\in\bigotimes_{i\in I} F^{n_i}$ and $Q\in\bigotimes_{j\in[d]\setminus I} F^{n_j}$ such that $S=P\otimes_I Q$. The \emph{partition rank over $F$}, written $\PR_F(T)$ (and $\PR(T):=\PR_{\Fb}(T)$), is the least $r\ge 0$ such that $T$ is a sum of $r$ tensors of partition rank $1$ over $F$ \cite{Naslund}. When $d=3$, every proper nonempty subset $I\subsetneq[3]$ satisfies $|I|=1$ or $|[3]\setminus I|=1$, so $\PR_F(T)=\SR_{3,F}(T)$.
\end{enumerate}
\end{definition}

\begin{remark}[Field dependence of slice and partition rank]\label{rem:field-dep-SR}
Because an $F$-rational decomposition is valid over $\Fb$, one always has $\SR_{\Fb}(T)\le\SR_F(T)$ and $\PR_{\Fb}(T)\le\PR_F(T)$, and strict inequality can occur: for $3$-tensors over finite fields $\Fq$, $\SR_{\Fq}(T)$ can exceed $\SR_{\Fb}(T)$ by a factor approaching $4/3$ \cite[Theorem~E(2)]{GanzOscillation}, while general stability bounds $\SR_F(T)\le C_d\,\SR_{\Fb}(T)$ and $\PR_F(T)\le C'_d\,\PR_{\Fb}(T)$ were studied by Chen and Ye \cite{ChenYe,ChenYePR} and Cohen and Moshkovitz \cite{CohenMoshkovitzBilinear}. In contrast, geometric rank $\GR(T)$ is defined intrinsically over $\Fb$ and is invariant under arbitrary field extensions $F\hookrightarrow E$. A notable feature of our graph tensors $T_G$ and their diagonal lifts $T_G^{(d)}$ is that their optimal decompositions use standard basis vectors $e_c$ with coefficients in $\{0,1\}$, so $\GR(T_G^{(d)})=\PR_{\Fb}(T_G^{(d)})=\PR_F(T_G^{(d)})=\SR_{d,\Fb}(T_G^{(d)})=\SR_{d,F}(T_G^{(d)})=\tau(G)$ simultaneously over $F$ and $\Fb$.
\end{remark}

\begin{definition}[Restriction, degeneration, subrank, and border subrank]\label{def:subrank}
For $S\in F^{m_1}\otimes\dots\otimes F^{m_d}$ and $T\in F^{n_1}\otimes\dots\otimes F^{n_d}$, we say that $S$ is a \emph{restriction} of $T$ over $F$, written $S\le_F T$ (or $S\le T$ when the field is clear), if there exist linear maps $A^{(j)}:F^{n_j}\to F^{m_j}$ ($1\le j\le d$) such that $S=(A^{(1)}\otimes\dots\otimes A^{(d)})T$. For $r\ge 0$, let $\langle r\rangle_d=\sum_{\ell=1}^r e_\ell^{\otimes d}\in(F^r)^{\otimes d}$ (written $\langle r\rangle$ when $d=3$) denote the diagonal unit tensor of size $r$.
\begin{enumerate}[label=\textnormal{(\arabic*)}]
\item The \emph{subrank} $\Q_F(T)$ is the largest integer $r\ge 0$ such that $\langle r\rangle_d\le_F T$.
\item Over $\Fb$, we say that $S$ is a \emph{degeneration} of $T$, written $S\trianglelefteq T$, if $S$ lies in the Zariski closure of $\{(A^{(1)}\otimes\dots\otimes A^{(d)})T:A^{(j)}\in\Mat_{m_j\times n_j}(\Fb)\}$ inside $\Fb^{m_1}\otimes\dots\otimes\Fb^{m_d}$. Equivalently, by the generalized Hilbert--Mumford / curve-selection criterion over $\Fb$ (Strassen \cite{Strassen87}; Biaggi, Chang, Draisma and Rupniewski \cite[Proposition~6]{BCDR}; see also \cite[\S5]{KMZ}), $S\trianglelefteq T$ if and only if there exist polynomial or Laurent-polynomial matrix families $A^{(j)}(t)\in\Mat_{m_j\times n_j}(\Fb[t,t^{-1}])$ such that
\begin{equation}\label{eq:degeneration-Laurent}
\bigl(A^{(1)}(t)\otimes\dots\otimes A^{(d)}(t)\bigr)T = S + t X_1 + t^2 X_2 + \dots + t^D X_D \ \in\ \bigl(\Fb^{m_1}\otimes\dots\otimes\Fb^{m_d}\bigr)[t].
\end{equation}
The \emph{border subrank} $\Qb(T)$ (defined via base change to $\Fb$) is the largest integer $r\ge 0$ such that $\langle r\rangle_d\trianglelefteq T$.
\item For $j\in[d]$, the \emph{mode-$j$ flattening} of $T$ is the linear map $T_{(j)}:F^{n_j}\to\bigotimes_{i\ne j} F^{n_i}$ sending $e_\alpha\mapsto\sum_{(i_r)_{r\ne j}} T_{i_1,\dots,\alpha,\dots,i_d}\bigotimes_{r\ne j} e_{i_r}$. Its matrix rank $\rk_j(T)=\rk(T_{(j)})$ is invariant under field extension. We say that $T$ is \emph{concise} if $\rk_j(T)=n_j$ for every $j\in[d]$.
\end{enumerate}
\end{definition}

\subsection{Mode invariance and the closed determinantal-locus formula for geometric rank}

Although $\GR(T)$ in~\eqref{eq:def-GR-intro} distinguishes the $d$-th mode as the output slot, Kopparty, Moshkovitz and Zuiddam \cite[Theorems~3.1 and~3.2]{KMZ} showed that $\GR(T)$ is completely symmetric under permuting all $d$ modes. We prove here both their fibre-dimension formula and a \emph{Zariski-closed} rank-locus reformulation (Proposition~\ref{prop:closed-loci}) that eliminates locally closed differences and will directly yield our bounded-dimension polynomial-time algorithm (Theorem~\ref{thm:G}(2)).

\begin{proposition}[Mode symmetry and closed rank-locus formula]\label{prop:closed-loci}
Let $T\in F^{n_1}\otimes\dots\otimes F^{n_d}$ ($d\ge 2$).
\begin{enumerate}[label=\textnormal{(\arabic*)}]
\item For $d\ge 3$, view the slice family $T(x^{(1)},\dots,x^{(d-2)},\cdot,\cdot)$ as an $n_d\times n_{d-1}$ matrix $M(x^{(1)},\dots,x^{(d-2)})$ of multilinear forms on $\AAf^N:=\prod_{s=1}^{d-2}\Fb^{n_s}$. For each integer $r\ge 0$, define the locally closed stratum $W_r=\{u\in\AAf^N:\rk M(u)=r\}$ and the Zariski-closed determinantal subvariety
\[
V_{\le r}(T)=\bigl\{u\in\AAf^N:\rk M(u)\le r\bigr\}=\bigcup_{j=0}^r W_j.
\]
Then
\begin{align}
\GR(T) &= \min_{\substack{0\le j\le\min(n_{d-1},n_d)\\ W_j\ne\emptyset}}\bigl(\codim_{\AAf^N} W_j + j\bigr) \label{eq:kmz-open-loci}\\
       &= \min_{0\le r\le\min(N,n_{d-1},n_d)}\bigl(\codim_{\AAf^N} V_{\le r}(T) + r\bigr). \label{eq:closed-loci}
\end{align}
\item For every permutation $\pi\in\mathfrak{S}_d$, letting $\pi\cdot T\in F^{n_{\pi(1)}}\otimes\dots\otimes F^{n_{\pi(d)}}$ be the mode-permuted tensor $(\pi\cdot T)_{i_1,\dots,i_d}=T_{i_{\pi^{-1}(1)},\dots,i_{\pi^{-1}(d)}}$, we have $\GR(\pi\cdot T)=\GR(T)$. In particular, $\GR(T)\le\min_{1\le j\le d}\rk_j(T)\le\min_{1\le j\le d} n_j$.
\item For $d=3$ with input slots $(x,y)\in\Fb^{n_1}\times\Fb^{n_2}$, we also have the irreducible-subvariety variational formula
\begin{equation}\label{eq:irred-variational}
\GR(T)=\min_{Y\subseteq\Fb^{n_1}\text{ irred.\ closed}}\bigl(\codim_{\Fb^{n_1}} Y + r(Y)\bigr),\qquad r(Y):=\max_{x\in Y}\rk M(x),
\end{equation}
and the top-dimensional irreducible components of $Z(T)$ are in canonical bijection with the minimisers $Y$ of~\eqref{eq:irred-variational} via the closure map $Y\mapsto K(Y):=\overline{\{(x,y)\in Y^\circ\times\Fb^{n_2}:M(x)y=0\}}$, where $Y^\circ=\{x\in Y:\rk M(x)=r(Y)\}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Partition $Z(T)=\bigsqcup_{j=0}^{\min(n_{d-1},n_d)} \pi^{-1}(W_j)$, where $\pi:\AAf^N\times\Fb^{n_{d-1}}\to\AAf^N$ is the projection onto the first $d-2$ slots. Because $M(0)=0$, we have $0\in W_0$, so $W_0$ and $V_{\le r}(T)$ are nonempty for every $r\ge 0$. Decomposing each nonempty $W_j$ into the dense intersections $W_j\cap C$ with the irreducible components $C$ of $\overline{W_j}$ that meet $W_j$, Principle~(D1) gives $\dim\pi^{-1}(W_j\cap C)=\dim(W_j\cap C)+(n_{d-1}-j)$, so $\dim\pi^{-1}(W_j)=\dim W_j+n_{d-1}-j$ by~\eqref{eq:dim-finite-union}. Taking the maximum over $j$ gives $\dim Z(T)=\max_{W_j\ne\emptyset}(\dim W_j+n_{d-1}-j)$, and subtracting from $N+n_{d-1}$ yields~\eqref{eq:kmz-open-loci}.

To deduce~\eqref{eq:closed-loci}, first observe that for every $j$ with $W_j\ne\emptyset$, the inclusion $W_j\subseteq V_{\le j}(T)$ implies $\dim W_j\le\dim V_{\le j}(T)$, so $\codim V_{\le j}(T)+j\le\codim W_j+j$. Moreover, if $j>N$, then since $\codim W_j\ge 0$ whereas $0\in W_0$ ensures $\codim W_0\le N$, we have $\codim W_j+j\ge j>N\ge\codim W_0+0$, so indices $j>N$ never attain the minimum in~\eqref{eq:kmz-open-loci}. Thus the right-hand side of~\eqref{eq:closed-loci} is at most $\GR(T)$. Conversely, fix any $r\in\{0,\dots,\min(N,n_{d-1},n_d)\}$. Because $V_{\le r}(T)=\bigcup_{j=0}^r W_j$ is nonempty,~\eqref{eq:dim-finite-union} provides an index $j\in\{0,\dots,r\}$ with $W_j\ne\emptyset$ and $\dim V_{\le r}(T)=\dim W_j$. Since $j\le r$,
\[
\codim_{\AAf^N} V_{\le r}(T)+r = (N-\dim W_j)+r \ge \codim_{\AAf^N} W_j+j \ge \GR(T),
\]
proving~\eqref{eq:closed-loci}.

(2) For $d=2$, $\GR(T)=\rk(T)=\rk(T^T)$. For $d\ge 3$, permuting the first $d-1$ slots merely permutes the factors of $\prod_{s=1}^{d-1}\Fb^{n_s}$ and manifestly leaves $\dim Z(T)$ unchanged. On the other hand, transposing the matrix $M(u)$ swaps slots $d-1$ and $d$ while preserving $\rk M(u)=\rk M(u)^T$ at every $u\in\AAf^N$, hence preserves $V_{\le r}(T)$ and~\eqref{eq:closed-loci}. Since $\mathfrak{S}_{d-1}$ and the transposition $(d-1,d)$ generate $\mathfrak{S}_d$, $\GR(\pi\cdot T)=\GR(T)$ for all $\pi\in\mathfrak{S}_d$. Finally, if we permute modes so that a given mode $j$ becomes the last mode $d$, then $Z(T)$ contains $Z_{\mathrm{lin}}:=\{(x^{(1)},\dots,x^{(d-1)}):T(x^{(1)},\dots,x^{(d-1)},\cdot)=0\}$, and $T(\cdot,\dots,\cdot,z)$ spans a space of $\rk_j(T)$ multilinear forms, so $Z(T)$ is cut out by $\rk_j(T)$ equations containing $0$; by Principle~(D2), $\GR(T)=\codim Z(T)\le\rk_j(T)\le n_j$.

(3) This is the standard kernel-bundle decomposition (see e.g.\ \cite[Theorem~4.1]{GanzOscillation}): for any irreducible closed $Y\subseteq\Fb^{n_1}$, $Y^\circ$ is nonempty open in $Y$ (the complement of all $r(Y)\times r(Y)$ minors of $M(x)$), so Principle~(D1) makes $\{(x,y)\in Y^\circ\times\Fb^{n_2}:M(x)y=0\}$ irreducible of dimension $\dim Y+n_2-r(Y)$, and its closure $K(Y)\subseteq Z(T)$ has codimension $\codim Y+r(Y)$ with $\overline{\mathrm{pr}_1(K(Y))}=Y$. Conversely, $Z(T)$ is covered by the finitely many irreducible closed sets $K(C)$ as $C$ ranges over the irreducible components of $\overline{W_r}$ meeting $W_r$ ($0\le r\le\min(n_2,n_3)$), so every top-dimensional irreducible component of $Z(T)$ is uniquely of the form $K(Y)$ for an irreducible closed $Y\subseteq\Fb^{n_1}$ achieving the minimum in~\eqref{eq:irred-variational}.
\end{proof}

\subsection{The all-order Krull sandwich and direct-sum additivity}

For completeness we record the short direct proofs of $\Qb(T)\le\GR(T)\le\PR_{\Fb}(T)$ in every order $d\ge 3$ \cite[Theorems~2 and~5]{KMZ} and the additivity of $\GR$ under direct sums \cite[Lemma~4.4]{KMZ}.

\begin{proposition}[Universal inequalities and additivity]\label{prop:krull-sandwich}
Let $F$ be any field and $d\ge 3$.
\begin{enumerate}[label=\textnormal{(\arabic*)}]
\item For every $T\in F^{n_1}\otimes\dots\otimes F^{n_d}$,
\[
\Q_F(T)\le\Q_{\Fb}(T)\le\Qb(T)\le\GR(T)\le\PR_{\Fb}(T)\le\PR_F(T)\le\SR_{d,F}(T).
\]
\item For any $T\in F^{n_1}\otimes\dots\otimes F^{n_d}$ and $T'\in F^{m_1}\otimes\dots\otimes F^{m_d}$, the direct sum $T\oplus T'\in\bigotimes_{j=1}^d F^{n_j+m_j}$ satisfies $Z(T\oplus T')=Z(T)\times Z(T')$ (after grouping coordinates) and
\[
\GR(T\oplus T')=\GR(T)+\GR(T').
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(1) The inequalities $\Q_F(T)\le\Q_{\Fb}(T)\le\Qb(T)$ and $\PR_{\Fb}(T)\le\PR_F(T)\le\SR_{d,F}(T)$ are immediate from the definitions. To prove $\GR(T)\le\PR_{\Fb}(T)$, let $r=\PR_{\Fb}(T)$ and write $T=\sum_{s=1}^r P_s\otimes_{I_s} Q_s$ over $\Fb$, where $\emptyset\ne I_s\subsetneq[d]$. By swapping $I_s$ and $[d]\setminus I_s$ if necessary, we may assume $d\notin I_s$, so $\emptyset\ne I_s\subseteq[d-1]$ for every $s\in\{1,\dots,r\}$. Let $p_s(x^{(1)},\dots,x^{(d-1)}):=P_s\bigl((x^{(i)})_{i\in I_s}\bigr)\in\Fb[x^{(1)},\dots,x^{(d-1)}]$ be the full contraction of $P_s$ with the variables in modes $I_s$. Since $I_s\ne\emptyset$ and $P_s$ is multilinear, $p_s(0,\dots,0)=0$. Moreover, for every tuple $(x^{(1)},\dots,x^{(d-1)})$,
\[
T(x^{(1)},\dots,x^{(d-1)},\cdot)=\sum_{s=1}^r p_s(x^{(1)},\dots,x^{(d-1)})\,Q_s\bigl((x^{(j)})_{j\in([d-1]\setminus I_s)},\cdot\bigr)\ \in\ \Fb^{n_d}.
\]
Hence $V(p_1,\dots,p_r)\subseteq Z(T)$. Because $(0,\dots,0)\in V(p_1,\dots,p_r)$, Principle~(D2) (Krull's Principal Ideal Theorem) yields
\[
\GR(T)=\codim Z(T)\le\codim V(p_1,\dots,p_r)\le r=\PR_{\Fb}(T).
\]
For $\Qb(T)\le\GR(T)$, Kopparty, Moshkovitz and Zuiddam prove first that $\GR$ is monotone under restriction ($S\le_{\Fb} T\implies\GR(S)\le\GR(T)$, \cite[Lemma~4.2]{KMZ}: contracting mode $d$ by $A^{(d)}$ enlarges $Z$, and mode symmetry handles all $d$ modes), second that $\{S:\GR(S)\le k\}$ is Zariski closed in tensor space by upper semicontinuity of projective fibre dimension on the projectivized incidence correspondence \cite[Lemma~5.3]{KMZ} (so $S\trianglelefteq T\implies\GR(S)\le\GR(T)$), and third that $\GR(\langle r\rangle_d)=r$ (since $Z(\langle r\rangle_d)=\{x^{(1)}_\ell\cdots x^{(d-1)}_\ell=0\ \forall\ell\in[r]\}$ is a product of $r$ coordinate-cross hypersurfaces of codimension $1$ in disjoint $(d-1)$-tuples of variables). Thus $\langle r\rangle_d\trianglelefteq T$ implies $r=\GR(\langle r\rangle_d)\le\GR(T)$.

(2) In adapted block coordinates $x^{(j)}=(u^{(j)},v^{(j)})\in\Fb^{n_j}\oplus\Fb^{m_j}$, the multilinear form of $T\oplus T'$ splits as $(T\oplus T')(x^{(1)},\dots,x^{(d)})=T(u^{(1)},\dots,u^{(d)})+T'(v^{(1)},\dots,v^{(d)})$. Varying $u^{(d)}\in\Fb^{n_d}$ and $v^{(d)}\in\Fb^{m_d}$ independently shows that $(T\oplus T')(x^{(1)},\dots,x^{(d-1)},\cdot)=0$ if and only if $T(u^{(1)},\dots,u^{(d-1)},\cdot)=0$ and $T'(v^{(1)},\dots,v^{(d-1)},\cdot)=0$. Hence $Z(T\oplus T')\cong Z(T)\times Z(T')$. Since Krull dimension over an algebraically closed field is additive on Cartesian products ($\dim(X\times Y)=\dim X+\dim Y$), codimension is additive as well: $\GR(T\oplus T')=\GR(T)+\GR(T')$.
\end{proof}

\subsection{Analytic rank and character bias over finite fields}

Let $E$ be a finite field of cardinality $q=p^f$, and let $\chi:E\to\CC^\times$ be any nontrivial additive character of $E$ (for instance $\chi(z)=\exp(2\pi i\Tr_{E/\Fp}(z)/p)$).

\begin{lemma}[Character bias, slot symmetry, and additivity of analytic rank]\label{lem:AR-basics}
Let $T\in E^{n_1}\otimes\dots\otimes E^{n_d}$ ($d\ge 2$).
\begin{enumerate}[label=\textnormal{(\arabic*)}]
\item We have the exact identity
\begin{equation}\label{eq:bias-zero-count}
\begin{aligned}
\bias_E(T)&:=\frac{1}{q^{n_1+\dots+n_d}}\sum_{x^{(1)}\in E^{n_1}}\dots\sum_{x^{(d)}\in E^{n_d}}\chi\bigl(T(x^{(1)},\dots,x^{(d)})\bigr)\\
          &\phantom{:}= q^{-(n_1+\dots+n_{d-1})}\,\#Z(T)(E),
\end{aligned}
\end{equation}
independent of the choice of nontrivial additive character $\chi$. Consequently $\AR_E(T):=-\log_q\bias_E(T)=\sum_{r=1}^{d-1}n_r-\log_q\#Z(T)(E)$ satisfies $0\le\AR_E(T)\le\min_{1\le j\le d} n_j$, is invariant under permuting all $d$ modes, and satisfies Lovett's inequality $\AR_E(T)\le\PR_E(T)\le\SR_{d,E}(T)$ \cite[Theorem~1.7]{Lovett}, \cite[Lemma~2.1]{Janzer}.
\item For any direct sum $T\oplus T'$ over $E$, $\bias_E(T\oplus T')=\bias_E(T)\cdot\bias_E(T')$ and $\AR_E(T\oplus T')=\AR_E(T)+\AR_E(T')$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Fix $(x^{(1)},\dots,x^{(d-1)})\in\prod_{r=1}^{d-1} E^{n_r}$ and set $w=T(x^{(1)},\dots,x^{(d-1)},\cdot)\in E^{n_d}$. The map $x^{(d)}\mapsto\chi(\langle w,x^{(d)}\rangle)$ is a group homomorphism from $(E^{n_d},+)$ to $\CC^\times$. It is trivial when $w=0$ (in which case $\sum_{x^{(d)}\in E^{n_d}}\chi(\langle w,x^{(d)}\rangle)=q^{n_d}$) and nontrivial when $w\ne 0$ (since $\chi\ne 1$ implies $\chi(a)\ne 1$ for some $a\in E$, and choosing $x^{(d)}$ with $\langle w,x^{(d)}\rangle=a$ gives a non-unit value, so orthogonality of characters forces $\sum_{x^{(d)}}\chi(\langle w,x^{(d)}\rangle)=0$). Averaging over $(x^{(1)},\dots,x^{(d-1)})$ cancels $q^{n_d}$ and leaves~\eqref{eq:bias-zero-count}. Because the left-hand side of~\eqref{eq:bias-zero-count} is manifestly symmetric under $\mathfrak{S}_d$, $\AR_E(T)$ is $\mathfrak{S}_d$-invariant. Since $\{0\}\times\prod_{r=2}^{d-1} E^{n_r}\subseteq Z(T)(E)$ has cardinality $q^{n_2+\dots+n_{d-1}}$, $\#Z(T)(E)\ge q^{n_2+\dots+n_{d-1}}$, giving $\AR_E(T)\le n_1$, and mode symmetry gives $\AR_E(T)\le\min_j n_j$.

(2) Immediate from $Z(T\oplus T')(E)=Z(T)(E)\times Z(T')(E)$, so $\#Z(T\oplus T')(E)=\#Z(T)(E)\cdot\#Z(T')(E)$.
\end{proof}

\section{Properly three-coloured graph tensors and kernel stratification}\label{sec:graph}

In this section we construct the graph tensor $T_G$ of a properly $3$-coloured simple graph $G$, prove that $T_G$ is concise whenever $G$ has no isolated vertices, stratify its kernel variety $Z(T_G)$ into vector bundles over coordinate tori, prove $\GR(T_G)=\SR_{\Fb}(T_G)=\SR_F(T_G)=\tau(G)$ over every field $F$ in every characteristic, and classify all top-dimensional irreducible components of $Z(T_G)$ (proving Theorem~\ref{thm:C}).

\subsection{Construction and conciseness of the graph tensor}

Let $G=(V(G),E(G))$ be a finite simple undirected graph equipped with a fixed proper $3$-colouring
\[
V(G)=V\sqcup H\sqcup D,
\]
meaning that each of the three colour classes $V,H,D$ is an independent set in $G$. Thus the edge set of $G$ partitions into three bipartite edge sets:
\[
E(G)=E(V,H)\sqcup E(V,D)\sqcup E(H,D),
\]
where $E(A,B)$ denotes the set of edges of $G$ with one endpoint in $A$ and one endpoint in $B$.

We attach the three colour classes $V,H,D$ to modes $1,2,3$ respectively. In addition, each edge $e\in E(G)$ receives a fresh \emph{private index} $\pi_e$, placed in the unique mode whose colour class does not contain an endpoint of $e$. Concretely, define the finite index sets
\begin{align}
X &= V \sqcup \Pi_{HD},\quad \Pi_{HD}:=\{\pi_e : e\in E(H,D)\},\qquad n_1:=|X|=|V|+|E(H,D)|, \nonumber\\
Y &= H \sqcup \Pi_{VD},\quad \Pi_{VD}:=\{\pi_e : e\in E(V,D)\},\qquad n_2:=|Y|=|H|+|E(V,D)|, \label{eq:graph-index-sets}\\
Z &= D \sqcup \Pi_{VH},\quad \Pi_{VH}:=\{\pi_e : e\in E(V,H)\},\qquad n_3:=|Z|=|D|+|E(V,H)|. \nonumber
\end{align}
Over any commutative ring or field $F$, let $\{e_i\}_{i\in X}$, $\{e_j\}_{j\in Y}$, and $\{e_k\}_{k\in Z}$ denote the standard bases of $F^X$, $F^Y$, and $F^Z$.

\begin{definition}[Graph tensor]\label{def:graph-tensor}
The \emph{graph tensor} of the properly $3$-coloured simple graph $G=(V\sqcup H\sqcup D,E)$ is the $0/1$ $3$-tensor $T_G\in F^X\otimes F^Y\otimes F^Z$ given by
\begin{equation}\label{eq:def-TG}
T_G\ =\ \sum_{uv\in E(V,H)} e_u\otimes e_v\otimes e_{\pi_{uv}}\ +\ \sum_{uw\in E(V,D)} e_u\otimes e_{\pi_{uw}}\otimes e_w\ +\ \sum_{vw\in E(H,D)} e_{\pi_{vw}}\otimes e_v\otimes e_w,
\end{equation}
where in each sum the first written vertex lies in the earlier colour class ($u\in V$, $v\in H$, $w\in D$).
\end{definition}

As a trilinear form in coordinates $x=(x_i)_{i\in X}\in F^X$, $y=(y_j)_{j\in Y}\in F^Y$, and $z=(z_k)_{k\in Z}\in F^Z$, we have
\begin{equation}\label{eq:TG-trilinear}
T_G(x,y,z)=\sum_{uv\in E(V,H)} x_u y_v z_{\pi_{uv}} + \sum_{uw\in E(V,D)} x_u y_{\pi_{uw}} z_w + \sum_{vw\in E(H,D)} x_{\pi_{vw}} y_v z_w.
\end{equation}
Every edge $e\in E(G)$ contributes a single nonzero entry $1$ to $T_G$, so $|\supp(T_G)|=|E(G)|$, and $n_1+n_2+n_3=|V(G)|+|E(G)|$. Given $G$ and its $3$-colouring, the coordinate array (or sparse entry list) of $T_G$ is constructed in deterministic linear time $O(|V(G)|+|E(G)|)$ in the sparse representation and $O((|V(G)|+|E(G)|)^3)$ in the dense $0/1$ array representation. Notice also that permuting the three colour classes $(V,H,D)$ by any $\sigma\in\mathfrak{S}_3$ simply permutes the three modes of $T_G$ by $\sigma$.

\begin{proposition}[Disjoint slice supports and universal conciseness]\label{prop:TG-concise}
Let $G=(V\sqcup H\sqcup D,E)$ be a properly $3$-coloured simple graph, and let $F$ be any field (of arbitrary characteristic).
\begin{enumerate}[label=\textnormal{(\arabic*)}]
\item Within each of the three modes $r\in\{1,2,3\}$, the coordinate slices of $T_G$ have pairwise disjoint supports. Explicitly:
\begin{gather*}
\rk_1(T_G)=|V_{\mathrm{ni}}|+|E(H,D)|,\qquad \rk_2(T_G)=|H_{\mathrm{ni}}|+|E(V,D)|,\\
\rk_3(T_G)=|D_{\mathrm{ni}}|+|E(V,H)|,
\end{gather*}
where $A_{\mathrm{ni}}=\{a\in A:\deg_G(a)\ge 1\}$ denotes the set of non-isolated vertices in colour class $A$.
\item In particular, $T_G$ is concise over $F$ if and only if $G$ has no isolated vertices, and this holds simultaneously in every characteristic.
\end{enumerate}
\end{proposition}

\begin{proof}
By the $\mathfrak{S}_3$-symmetry of $(V,H,D)$ across the three modes, it suffices to verify mode~$3$ (indexed by $Z=D\sqcup\Pi_{VH}$). For each private index $\pi_{uv}\in\Pi_{VH}$ ($uv\in E(V,H)$), the mode-$3$ slice of $T_G$ at $\pi_{uv}$ is $S_{\pi_{uv}}=e_u\otimes e_v$, supported at the single pair $(u,v)\in V\times H$. Since $G$ is simple, distinct edges $uv\ne u'v'$ in $E(V,H)$ determine distinct pairs $(u,v)\ne(u',v')$ in $V\times H$. For each vertex $w\in D$, the mode-$3$ slice of $T_G$ at $w$ is
\[
S_w = \sum_{u\in N_V(w)} e_u\otimes e_{\pi_{uw}} + \sum_{v\in N_H(w)} e_{\pi_{vw}}\otimes e_v,
\]
where $N_A(w)=N_G(w)\cap A$. Its support lies in $(V\times\Pi_{VD})\sqcup(\Pi_{HD}\times H)$, which is disjoint from $V\times H$. Moreover, for $w\ne w'$ in $D$, the private indices $\{\pi_{uw}:u\in N_V(w)\}\cup\{\pi_{vw}:v\in N_H(w)\}$ belong exclusively to edges incident with $w$ (as $D$ is an independent set, no edge joins $w$ to $w'$), so $\supp(S_w)\cap\supp(S_{w'})=\emptyset$. Finally, $S_w\ne 0$ if and only if $N_V(w)\cup N_H(w)=N_G(w)\ne\emptyset$, i.e., $w\in D_{\mathrm{ni}}$. Nonzero tensors in $F^X\otimes F^Y$ with pairwise disjoint supports are linearly independent over every field $F$, giving $\rk_3(T_G)=|D_{\mathrm{ni}}|+|E(V,H)|$. Part~(2) follows immediately.
\end{proof}

\subsection{Torus-bundle stratification of the kernel variety}

To compute $\GR(T_G)$, we separate the variables in modes $1$ and $2$ into \emph{vertex variables} and \emph{private variables}:
\begin{itemize}
\item \emph{Vertex variables} ($n_0:=|V|+|H|$ in total): $x_u$ for $u\in V$, and $y_v$ for $v\in H$.
\item \emph{Private variables} ($P:=|E(V,D)|+|E(H,D)|$ in total): $y_{\pi_{uw}}$ for $uw\in E(V,D)$, and $x_{\pi_{vw}}$ for $vw\in E(H,D)$.
\end{itemize}
Thus $n_1+n_2=n_0+P$. From~\eqref{eq:TG-trilinear}, the $n_3=|D|+|E(V,H)|$ bilinear equations cutting out the kernel variety $Z(T_G)=\{(x,y)\in\Fb^X\times\Fb^Y:T_G(x,y,\cdot)=0\}$ split into two families:
\begin{align}
B_{\pi_{uv}}(x,y) &:= x_u y_v = 0 && \text{for each } uv\in E(V,H), \label{eq:ker-VH}\\
L_w(x,y) &:= \sum_{u\in N_V(w)} x_u\,y_{\pi_{uw}} + \sum_{v\in N_H(w)} x_{\pi_{vw}}\,y_v = 0 && \text{for each } w\in D. \label{eq:ker-D}
\end{align}
The crucial structural feature of~\eqref{eq:ker-VH}--\eqref{eq:ker-D} is that \emph{every private variable occurs in at most one---and in fact in exactly one---equation}, namely $L_w(x,y)=0$ for the unique endpoint $w\in D$ of its defining edge. Consequently, as $w$ ranges over $D$, the forms $L_w$ are bilinear in the vertex variables and in \emph{pairwise disjoint} blocks of private variables.

For any subset $S\subseteq V\sqcup H$, define its \emph{$D$-cost}
\begin{equation}\label{eq:def-cS}
c(S):=\#\bigl\{w\in D : N_G(w)\not\subseteq S\bigr\},
\end{equation}
and call $S\subseteq V\sqcup H$ \emph{admissible} if $S$ covers every edge of $E(V,H)$, that is, $\{u,v\}\cap S\ne\emptyset$ for all $uv\in E(V,H)$. Observe that $c(S)\le P$: each vertex $w\in D$ with $N_G(w)\not\subseteq S$ has at least one neighbour in $(V\sqcup H)\setminus S$, hence at least one incident edge in $E(V,D)\sqcup E(H,D)$, and these edges are distinct for distinct $w\in D$.

For each subset $S\subseteq V\sqcup H$ and any field extension $E/F$ (in particular $E=\Fb$), let
\[
\begin{aligned}
U_S(E):=\bigl\{(x_V,y_H)\in E^V\times E^H :\ &x_u=0\iff u\in S\cap V,\\
&y_v=0\iff v\in S\cap H\bigr\}\cong (E^\times)^{n_0-|S|},
\end{aligned}
\]
and let $Z_S(E)\subseteq Z(T_G)(E)$ denote the preimage of $U_S(E)$ under the projection $\mathrm{pr}_{\mathrm{vert}}:E^X\times E^Y\to E^V\times E^H$ onto the vertex variables. Write $U_S:=U_S(\Fb)$ and $Z_S:=Z_S(\Fb)$.

\begin{proposition}[Exact vector-bundle stratification]\label{prop:strat}
Let $G=(V\sqcup H\sqcup D,E)$ be a properly $3$-coloured simple graph. The sets $\{Z_S\}_{S\subseteq V\sqcup H}$ form a finite partition of $Z(T_G)$ into locally closed subsets (and $\{Z_S(E)\}_{S\subseteq V\sqcup H}$ partitions $Z(T_G)(E)$ over every field $E$) with the following properties:
\begin{enumerate}[label=\textnormal{(\arabic*)}]
\item If $S$ is not admissible, then $Z_S(E)=\emptyset$ over every field $E$.
\item If $S$ is admissible, then the projection $\mathrm{pr}_{\mathrm{vert}}:Z_S\to U_S$ is a regular vector bundle of constant fibre rank $P-c(S)$ over the $(n_0-|S|)$-dimensional algebraic torus $U_S\cong(\Fb^\times)^{n_0-|S|}$. Over any field $E$, every fibre of $Z_S(E)\to U_S(E)$ is an $E$-linear subspace of $E^P$ of dimension $P-c(S)$.
\item Consequently, for every admissible $S\subseteq V\sqcup H$, $Z_S$ is smooth, irreducible, and of dimension
\begin{equation}\label{eq:dim-ZS}
\dim Z_S = (n_0-|S|)+(P-c(S)) = (n_1+n_2)-\bigl(|S|+c(S)\bigr),
\end{equation}
and its Zariski closure $\overline{Z_S}\subseteq Z(T_G)$ is an irreducible closed subvariety defined over the prime field of $F$.
\end{enumerate}
\end{proposition}

\begin{proof}
Every point $(x,y)\in E^X\times E^Y$ has a unique zero set $S=\{u\in V:x_u=0\}\sqcup\{v\in H:y_v=0\}$ among its vertex coordinates, so $Z(T_G)(E)=\bigsqcup_{S\subseteq V\sqcup H} Z_S(E)$. Each $U_S$ is open in the coordinate subspace $\{z_a=0\ \forall a\in S\}$ (cut out by $\prod_{b\in(V\sqcup H)\setminus S} z_b\ne 0$), hence locally closed, and therefore $Z_S=Z(T_G)\cap\mathrm{pr}_{\mathrm{vert}}^{-1}(U_S)$ is locally closed.

(1) If $S$ fails to be admissible, there exists $uv\in E(V,H)$ with $u\notin S$ and $v\notin S$. At every point of $U_S(E)$, $x_u\ne 0$ and $y_v\ne 0$, so $x_u y_v\ne 0$, violating~\eqref{eq:ker-VH}. Hence $Z_S(E)=\emptyset$.

(2) Suppose $S$ is admissible, and fix any vertex assignment $(x_V,y_H)\in U_S(E)$. Every equation~\eqref{eq:ker-VH} holds automatically because each $uv\in E(V,H)$ has $u\in S$ or $v\in S$, so $x_u=0$ or $y_v=0$. It remains to solve the system $\{L_w(x,y)=0:w\in D\}$ of~\eqref{eq:ker-D} for the private variables in $E^P$. Partition the private-variable space as $E^P=\bigoplus_{w\in D} E^{P_w}\oplus E^{P_{\mathrm{iso}}}$, where $P_w=\{\pi_{uw}:u\in N_V(w)\}\sqcup\{\pi_{vw}:v\in N_H(w)\}$ (note $P_{\mathrm{iso}}=\emptyset$, since every edge in $E(V,D)\sqcup E(H,D)$ has a unique endpoint $w\in D$, so $\bigsqcup_{w\in D} P_w=\Pi_{VD}\sqcup\Pi_{HD}$). For each $w\in D$, $L_w$ is a linear form in the block $E^{P_w}$ alone:
\begin{itemize}
\item If $N_G(w)\subseteq S$, then $x_u=0$ for all $u\in N_V(w)$ and $y_v=0$ for all $v\in N_H(w)$, so $L_w$ is the identically zero linear form on $E^{P_w}$ (imposing $0$ constraints).
\item If $N_G(w)\not\subseteq S$, then there exists at least one neighbour $a\in N_G(w)\setminus S$. Its vertex coordinate ($x_a$ if $a\in V$, or $y_a$ if $a\in H$) is nonzero because $(x_V,y_H)\in U_S(E)$, so the coefficient of $\pi_{aw}$ in $L_w$ lies in $E^\times$. Thus $L_w$ is a nonzero linear form on $E^{P_w}$, cutting out a hyperplane of codimension $1$ in $E^{P_w}$.
\end{itemize}
Because the variable blocks $\{P_w\}_{w\in D}$ are pairwise disjoint, the $c(S)$ nonzero linear forms $\{L_w:N_G(w)\not\subseteq S\}$ are linearly independent over $E$ at every point of $U_S(E)$. Thus the coefficient matrix of $\{L_w\}_{w\in D}$ with respect to the private variables has constant rank $c(S)$ throughout $U_S$, and every fibre over $U_S(E)$ is an $E$-linear subspace of dimension $P-c(S)$.

(3) Over $\Fb$, the torus $U_S\cong(\Fb^\times)^{n_0-|S|}$ is smooth and irreducible of dimension $n_0-|S|$. Principle~(D1) implies that $Z_S$ is irreducible of dimension $(n_0-|S|)+(P-c(S))$; moreover, fixing one witness neighbour $a_w\in N_G(w)\setminus S$ for each $w\in D$ with $N_G(w)\not\subseteq S$ ensures that the pivot variable for $L_w$ has coefficient $x_{a_w}\ne 0$ (or $y_{a_w}\ne 0$) everywhere on $U_S$, yielding a single global trivialization $Z_S\cong U_S\times\Fb^{P-c(S)}\cong(\AAf^1\setminus\{0\})^{n_0-|S|}\times\AAf^{P-c(S)}$ defined over the prime field. Hence $Z_S$ is smooth and geometrically irreducible, and its closure $\overline{Z_S}$ is geometrically irreducible and defined over the prime field.
\end{proof}

\begin{remark}[Global isomorphism $Z_S\cong(\AAf^1\setminus\{0\})^{n_0-|S|}\times\AAf^{P-c(S)}$]\label{rem:global-triv}
The global trivialization noted at the end of the proof of Proposition~\ref{prop:strat} deserves emphasis: for a fixed admissible $S$, choosing once and for all one neighbour $a_w\in N_G(w)\setminus S$ for each of the $c(S)$ vertices $w\in D$ with $N_G(w)\not\subseteq S$ solves $L_w=0$ globally on $U_S$ for the pivot private coordinate at $\pi_{a_w w}$ by dividing by the nonvanishing torus coordinate $x_{a_w}$ (or $y_{a_w}$). Thus $Z_S$ is not merely locally trivial, it is \emph{globally} isomorphic over $\ZZ$ (or $\Fp$) to $\mathbb{G}_m^{n_0-|S|}\times\AAf^{P-c(S)}$.
\end{remark}

\subsection{Geometric rank, slice rank, and irreducible top components}

We can now prove both parts of Theorem~\ref{thm:C}.

\begin{theorem}[Geometric rank and slice rank of graph tensors]\label{thm:graph-GR-SR}
Let $G=(V\sqcup H\sqcup D,E)$ be a properly $3$-coloured simple graph. Over every field $F$, of arbitrary characteristic,
\begin{equation}\label{eq:GR-SR-tau}
\GR(T_G) = \SR_{\Fb}(T_G) = \SR_F(T_G) = \min_{\substack{S\subseteq V\sqcup H\\ S\text{ admissible}}}\bigl(|S|+c(S)\bigr) = \tau(G).
\end{equation}
\end{theorem}

\begin{proof}
\emph{Step 1: $\GR(T_G)=\min_{S\text{ admissible}}(|S|+c(S))$.} By Proposition~\ref{prop:strat} and~\eqref{eq:dim-finite-union},
\[
\dim Z(T_G)=\max_{\substack{S\subseteq V\sqcup H\\ S\text{ admissible}}}\dim Z_S = (n_1+n_2)-\min_{\substack{S\subseteq V\sqcup H\\ S\text{ admissible}}}\bigl(|S|+c(S)\bigr),
\]
note that $S=V\sqcup H$ is always admissible, so the set of admissible subsets is nonempty. Subtracting $\dim Z(T_G)$ from $n_1+n_2$ gives $\GR(T_G)=\min_{S\text{ admissible}}(|S|+c(S))$.

\emph{Step 2: $\min_{S\text{ admissible}}(|S|+c(S))=\tau(G)$.} Let $C\subseteq V(G)$ be any vertex cover of $G$, and set $S:=C\cap(V\sqcup H)$. Every edge $uv\in E(V,H)$ has both endpoints in $V\sqcup H$ and at least one endpoint in $C$, hence in $S$; thus $S$ is admissible. Moreover, if $w\in D$ satisfies $N_G(w)\not\subseteq S$, then there exists an edge $aw$ with $a\in(V\sqcup H)\setminus S$, so $a\notin C$; because $C$ covers the edge $aw$, we must have $w\in C\cap D$. Therefore $\{w\in D:N_G(w)\not\subseteq S\}\subseteq C\cap D$, which yields $c(S)\le |C\cap D|$ and
\[
|S|+c(S)\ \le\ |C\cap(V\sqcup H)|+|C\cap D|\ =\ |C|.
\]
Minimizing over all vertex covers $C$ shows $\min_{S\text{ admissible}}(|S|+c(S))\le\tau(G)$.

Conversely, let $S\subseteq V\sqcup H$ be any admissible subset, and define
\begin{equation}\label{eq:canonical-cover}
C(S) := S \sqcup \bigl\{w\in D : N_G(w)\not\subseteq S\bigr\}\ \subseteq\ V(G),
\end{equation}
which has cardinality $|C(S)|=|S|+c(S)$. We verify that $C(S)$ is a vertex cover of $G$. Every edge in $E(V,H)$ is covered by $S$ because $S$ is admissible. Every remaining edge of $G$ lies in $E(V,D)\sqcup E(H,D)$ (since $V,H,D$ are independent sets) and therefore has the form $aw$ with $a\in V\sqcup H$ and $w\in D$. If $N_G(w)\not\subseteq S$, then $w\in C(S)$ covers $aw$; if instead $N_G(w)\subseteq S$, then $a\in N_G(w)\subseteq S\subseteq C(S)$ covers $aw$. Hence $C(S)$ covers every edge of $G$, so $\tau(G)\le |C(S)|=|S|+c(S)$. Taking the minimum over admissible $S$ establishes $\min_{S\text{ admissible}}(|S|+c(S))=\tau(G)$.

\emph{Step 3: $\SR_F(T_G)\le\tau(G)$ over every field $F$.} Let $C\subseteq V(G)$ be a minimum vertex cover of $G$ ($|C|=\tau(G)$). Assign each edge $e\in E(G)$ to one chosen endpoint $\phi(e)\in C\cap e$ (arbitrarily breaking ties if both endpoints lie in $C$), so $E(G)=\bigsqcup_{c\in C}\phi^{-1}(c)$. Group the summands of~\eqref{eq:def-TG} by $c=\phi(e)$:
\begin{itemize}
\item For $u\in C\cap V$, every edge $e\in\phi^{-1}(u)$ lies in $E(V,H)\sqcup E(V,D)$ and contributes a term $e_u\otimes e_v\otimes e_{\pi_{uv}}$ or $e_u\otimes e_{\pi_{uw}}\otimes e_w$, whose mode-$1$ factor is $e_u$. Their sum is $e_u\otimes M_u$, of slice rank at most $1$ over $F$.
\item For $v\in C\cap H$, every edge $e\in\phi^{-1}(v)$ has mode-$2$ factor $e_v$, so their sum is $e_v\otimes_2 M_v$, of slice rank at most $1$ over $F$.
\item For $w\in C\cap D$, every edge $e\in\phi^{-1}(w)$ has mode-$3$ factor $e_w$, so their sum is $e_w\otimes_3 M_w$, of slice rank at most $1$ over $F$.
\end{itemize}
Summing over $c\in C$ expresses $T_G$ as a sum of at most $|C|=\tau(G)$ slice-rank-$1$ tensors with $0/1$ entries (hence defined over the prime field of $F$). Therefore $\SR_F(T_G)\le\tau(G)$. Combining this with Proposition~\ref{prop:krull-sandwich}(1) ($\GR(T_G)\le\SR_{\Fb}(T_G)\le\SR_F(T_G)$) and $\GR(T_G)=\tau(G)$ forces equality throughout~\eqref{eq:GR-SR-tau}.
\end{proof}

Next we determine the exact top-dimensional irreducible components of $Z(T_G)$ and their complexity.

\begin{theorem}[Top components and bipartite counting]\label{thm:graph-components}
Let $G=(V\sqcup H\sqcup D,E)$ be a properly $3$-coloured simple graph, and let
\[
\cM_{V,H}(G) := \bigl\{S\subseteq V\sqcup H : S\text{ is admissible and }|S|+c(S)=\tau(G)\bigr\}.
\]
\begin{enumerate}[label=\textnormal{(\arabic*)}]
\item The map $S\mapsto\overline{Z_S}$ is a bijection from $\cM_{V,H}(G)$ onto the set of top-dimensional irreducible components of $Z(T_G)$. Every top-dimensional irreducible component of $Z(T_G)$ is geometrically irreducible and defined over the prime field of $F$.
\item For every minimum vertex cover $C$ of $G$ ($|C|=\tau(G)$), we have $C\cap D=\{w\in D:N_G(w)\not\subseteq C\cap(V\sqcup H)\}$, and the projection $C\mapsto C\cap(V\sqcup H)$ is a canonical bijection from the set $\mathrm{MinVC}(G)$ of all minimum vertex covers of $G$ onto $\cM_{V,H}(G)$.
\item The number of top-dimensional irreducible components of $Z(T_G)$ equals $\#\mathrm{MinVC}(G)$. Computing this number is $\#\mathrm{P}$-complete under polynomial-time Turing reductions for bipartite graph tensors ($D=\emptyset$), even with a perfect matching. On unrestricted concise $0/1$ tensors of order three the problem is $\#\mathrm{P}$-hard.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Since $Z(T_G)=\bigcup_{S\text{ admissible}}\overline{Z_S}$ is a finite union of irreducible closed varieties (Proposition~\ref{prop:strat}(3)), every irreducible component of $Z(T_G)$ is one of the sets $\overline{Z_S}$, and every top-dimensional irreducible component has dimension $(n_1+n_2)-\tau(G)$, hence must be of the form $\overline{Z_S}$ for some $S\in\cM_{V,H}(G)$. Conversely, we show that for distinct $S,S'\in\cM_{V,H}(G)$, $\overline{Z_S}\ne\overline{Z_{S'}}$ (and neither is contained in any $\overline{Z_{S''}}$ of strictly smaller dimension, for obvious dimension reasons). Notice that on $Z_S$, every vertex coordinate $z_a$ ($a\in S$) vanishes identically, hence $z_a\equiv 0$ on $\overline{Z_S}$; whereas for $b\in(V\sqcup H)\setminus S$, $z_b$ does not vanish at any point of the dense open subset $Z_S\subseteq\overline{Z_S}$, so $z_b\not\equiv 0$ on $\overline{Z_S}$. Thus $S=\{a\in V\sqcup H:z_a\equiv 0\text{ on }\overline{Z_S}\}$ is uniquely recovered from $\overline{Z_S}$. If $\overline{Z_S}\subseteq\overline{Z_{S''}}$ for some admissible $S''$, then $\dim\overline{Z_S}=(n_1+n_2)-\tau(G)=\dim Z(T_G)\ge\dim\overline{Z_{S''}}\ge\dim\overline{Z_S}$ forces $S''\in\cM_{V,H}(G)$ and $\overline{Z_S}=\overline{Z_{S''}}$ (as both are irreducible closed sets of equal finite dimension), whence $S=S''$. Thus $\{\overline{Z_S}:S\in\cM_{V,H}(G)\}$ is precisely the set of top-dimensional irreducible components of $Z(T_G)$.

(2) Let $\mathrm{MinVC}(G)=\{C\subseteq V(G):C\text{ is a vertex cover of }G\text{ and }|C|=\tau(G)\}$. For any $C\in\mathrm{MinVC}(G)$, put $S=C\cap(V\sqcup H)$. As in Step~2 of Theorem~\ref{thm:graph-GR-SR}, $S$ is admissible and $\{w\in D:N_G(w)\not\subseteq S\}\subseteq C\cap D$. If this inclusion were proper---say $w_0\in(C\cap D)\setminus\{w\in D:N_G(w)\not\subseteq S\}$---then $N_G(w_0)\subseteq S\subseteq C\setminus\{w_0\}$, so every edge incident with $w_0$ would already be covered by $C\setminus\{w_0\}$, making $C\setminus\{w_0\}$ a vertex cover of size $\tau(G)-1$, impossible. Hence $C\cap D=\{w\in D:N_G(w)\not\subseteq S\}$, which implies $|S|+c(S)=|C|=\tau(G)$ (so $S\in\cM_{V,H}(G)$) and $C=C(S)$ as in~\eqref{eq:canonical-cover}. Conversely, for every $S\in\cM_{V,H}(G)$, $C(S)$ is a vertex cover of size $|S|+c(S)=\tau(G)$ with $C(S)\cap(V\sqcup H)=S$. Thus $C\mapsto C\cap(V\sqcup H)$ and $S\mapsto C(S)$ are mutually inverse bijections between $\mathrm{MinVC}(G)$ and $\cM_{V,H}(G)$.

(3) For $D=\emptyset$, the support triples are $(v,h,\pi_{vh})$. Hence the bipartite graph is read directly from the first two indices, even if only the tensor is supplied. A maximum matching gives $\tau(G)$ by K\H{o}nig's theorem \cite{Konig,LovaszPlummer}. Guess one bit per vertex and accept exactly the covers of that size. By (2) this counts each top component once.

For hardness, Provan and Ball \cite{ProvanBall} proved $\#\mathrm{P}$-completeness of counting \emph{all} vertex covers of a bipartite graph $B$. Attach a new leaf $u'$ to each vertex $u$ of $B$, on the opposite side, to form $G$. The new edges form a perfect matching, and the original vertices form a cover of size $|V(B)|$. Thus a minimum cover contains exactly one vertex from each pair. The map
\[
 C\longmapsto C\cup\{u':u\in V(B)\setminus C\}
\]
is a bijection from covers of $B$ onto minimum covers of $G$, with inverse given by restriction. The construction also handles isolated vertices of $B$. For nonempty $B$, Proposition~\ref{prop:TG-concise} gives a concise binary tensor of polynomial size. The empty input has count one. This proves hardness and the asserted restricted completeness. On general tensors the matching argument for membership is unavailable.
\end{proof}

\subsection{Worked examples and comparison with flattening ranks}

We illustrate Proposition~\ref{prop:strat} and Theorems~\ref{thm:graph-GR-SR}--\ref{thm:graph-components} on three instructive families.

\begin{example}[Bipartite graphs and monomial tensors]\label{ex:bipartite}
Suppose $D=\emptyset$, so $G=(V\sqcup H,E(V,H))$ is bipartite with $m=|E(V,H)|$ edges and no isolated vertices. Then $P=0$, $c(S)=0$ for all $S$, $T_G=\sum_{uv\in E(V,H)} e_u\otimes e_v\otimes e_{\pi_{uv}}$ has format $|V|\times|H|\times m$, and $Z(T_G)=\{(x,y)\in\Fb^V\times\Fb^H:x_u y_v=0\ \forall uv\in E(V,H)\}$ is a union of coordinate subspaces $\{x_{S\cap V}=0,\,y_{S\cap H}=0\}$, one for each minimal vertex cover $S$ of $G$. Here $\GR(T_G)=\SR(T_G)=\tau(G)=\nu(G)$ by K\H{o}nig's theorem \cite{Konig}. As observed in \cite[Corollary~12.3]{GanzOscillation}, because every top component is a product of linear coordinate subspaces, $\AR_{\Fq}(T_G)\le\GR(T_G)$ holds over every finite field $\Fq$ (e.g.\ for $G=K_{r,r}$ with $r\ge 2$, $T_{K_{r,r}}$ has format $r\times r\times r^2$, flattening ranks $(r,r,r^2)$, $\GR=\SR=\tau(K_{r,r})=r$, and $\#Z(\Fq)=2q^r-1$, so $\AR_{\Fq}(T_{K_{r,r}})=r-\log_q(2-q^{-r})<r$).
\end{example}

\begin{example}[The triangle $K_3$ and the $W$-tensor]\label{ex:triangle-W}
Let $G=K_3$ be the triangle on vertices $u\in V$, $v\in H$, $w\in D$. Then $X=\{u,\pi_{vw}\}$, $Y=\{v,\pi_{uw}\}$, $Z=\{w,\pi_{uv}\}$, so $T_{K_3}\in\{0,1\}^{2\times 2\times 2}$ has $n_0=2$ vertex variables $(x_u,y_v)$, $P=2$ private variables $(x_{\pi_{vw}},y_{\pi_{uw}})$, and trilinear form
\[
T_{K_3}(x,y,z) = x_u y_v z_{\pi_{uv}} + x_u y_{\pi_{uw}} z_w + x_{\pi_{vw}} y_v z_w.
\]
Identifying $(u,\pi_{vw})\leftrightarrow(0,1)$, $(v,\pi_{uw})\leftrightarrow(0,1)$, and $(w,\pi_{uv})\leftrightarrow(0,1)$, this is precisely the standard $W$-tensor $W=e_0\otimes e_0\otimes e_1+e_0\otimes e_1\otimes e_0+e_1\otimes e_0\otimes e_0$. Its kernel equations are $x_0 y_0=0$ and $x_0 y_1 + x_1 y_0=0$. The admissible subsets of $V\sqcup H=\{u,v\}$ (those covering $uv$) are:
\begin{itemize}
\item $S_1=\{u\}$: $|S_1|=1$, $N(w)=\{u,v\}\not\subseteq S_1\implies c(S_1)=1$, $|S_1|+c(S_1)=2$; $Z_{S_1}=\{x_0=0,\,y_0\ne 0,\,x_1=0\}$, closure $\overline{Z_{S_1}}=\{x_0=x_1=0\}\cong\AAf^2$;
\item $S_2=\{v\}$: $|S_2|=1$, $c(S_2)=1$, $|S_2|+c(S_2)=2$; $\overline{Z_{S_2}}=\{y_0=y_1=0\}\cong\AAf^2$;
\item $S_3=\{u,v\}$: $|S_3|=2$, $N(w)=\{u,v\}\subseteq S_3\implies c(S_3)=0$, $|S_3|+c(S_3)=2$; $Z_{S_3}=\overline{Z_{S_3}}=\{x_0=y_0=0\}\cong\AAf^2$.
\end{itemize}
Thus $\GR(W)=\SR(W)=\tau(K_3)=2$, and $Z(W)\subseteq\AAf^4$ is the union of three $2$-dimensional coordinate planes corresponding to the $\#\mathrm{MinVC}(K_3)=3$ minimum vertex covers $\{u,w\}$, $\{v,w\}$, and $\{u,v\}$ of $K_3$, confirming Theorem~\ref{thm:graph-components}. While all three components of $Z(W)$ happen to be linear planes, on larger $3$-coloured graphs the top components $\overline{Z_S}$ are genuinely nonlinear hypersurfaces or complete intersections: for instance, on the paw graph ($V=\{u\}$, $H=\{v_1,v_2\}$, $D=\{w\}$ with edges $uv_1, v_1 w, v_2 w, uw$ and $\tau=2$), $S=\{v_1\}$ satisfies $|S|+c(S)=1+1=2$ and imposes $L_w=x_u y_{\pi_{uw}}+x_{\pi_{v_2 w}} y_{v_2}=0$ on $Z_{\{v_1\}}$, whose closure $\overline{Z_{\{v_1\}}}=\{y_{v_1}=0,\,x_u y_{\pi_{uw}}+x_{\pi_{v_2 w}} y_{v_2}=0\}$ is a nonlinear quadric cone.
\end{example}

\begin{example}[Linear gap between $\GR(T_G)$ and all three flattening ranks]\label{ex:flattening-gap}
Let $G=K_{r,r,r}$ be the complete tripartite graph with $|V|=|H|=|D|=r\ge 2$. Then $|E(V,H)|=|E(V,D)|=|E(H,D)|=r^2$, so $T_{K_{r,r,r}}$ is a concise balanced $N\times N\times N$ $0/1$ tensor of side length $N=r+r^2$ (Proposition~\ref{prop:TG-concise}), whereas every vertex cover of $K_{r,r,r}$ must contain at least two of the three colour classes completely, giving
\[
\GR(T_{K_{r,r,r}}) = \SR(T_{K_{r,r,r}}) = \tau(K_{r,r,r}) = 2r \ =\ \Theta(\sqrt{N})\ \ll\ N = \rk_1 = \rk_2 = \rk_3.
\]
Here $\#\mathrm{MinVC}(K_{r,r,r})=3$ (corresponding to $S=V$ with $c(V)=r$, $S=H$ with $c(H)=r$, and $S=V\sqcup H$ with $c(V\sqcup H)=0$), so $Z(T_{K_{r,r,r}})$ has two nonlinear top components and one linear coordinate top component, all of codimension $2r$.
\end{example}

\section{NP-hardness, inapproximability, and tractable regimes}\label{sec:hard}

In this section we prove Theorems~\ref{thm:A} and~\ref{thm:B}---establishing $\mathrm{NP}$-hardness and $(400/399-\varepsilon)$-inapproximability of $\GR(T)$, $\SR(T)$, and every sandwiched invariant on concise $0/1$ $3$-tensors over every field---and then establish the complementary exact polynomial-time algorithms of Theorem~\ref{thm:G} for low thresholds $\GR(T)\le 2$ and for bounded smallest mode dimension $\min(n_1,n_2,n_3)\le c$ over $\QQ$ and finite fields.

\subsection{Double edge subdivision and canonical three-colouring}

Deciding $\tau(G)\le k$ is already $\mathrm{NP}$-complete on general graphs \cite{Karp}, whereas $3$-colourability itself is $\mathrm{NP}$-complete. To map an arbitrary undirected graph (or multigraph) into a simple graph equipped with an explicit linear-time proper $3$-colouring while shifting $\tau(G)$ by an exact additive term, we use Poljak's classical double edge subdivision \cite{Poljak}.

\begin{lemma}[Poljak double subdivision]\label{lem:poljak}
Let $G_0=(V_0,E_0)$ be a finite multigraph (self-loops and parallel edges permitted) on $n=|V_0|$ vertices and $m=|E_0|$ edges, with each edge $e\in E_0$ oriented arbitrarily from $u_e\in V_0$ to $v_e\in V_0$ ($u_e=v_e$ if $e$ is a self-loop). Let $G_0''$ be the graph obtained by replacing every edge $e\in E_0$ with a $3$-edge path $u_e - a_e - b_e - v_e$ through two fresh degree-$2$ vertices $a_e,b_e$. Then:
\begin{enumerate}[label=\textnormal{(\arabic*)}]
\item $G_0''$ is always a \emph{simple} graph with $|V(G_0'')|=n+2m$ and $|E(G_0'')|=3m$, and assigning
\[
V=\{a_e:e\in E_0\},\qquad H=\{b_e:e\in E_0\},\qquad D=V_0
\]
defines a proper $3$-colouring $V(G_0'')=V\sqcup H\sqcup D$ computable in deterministic linear time $O(n+m)$. If $G_0$ has no isolated vertices, then $G_0''$ has no isolated vertices, and $T_{G_0''}$ is a concise $0/1$ tensor of format $(2m)\times(2m)\times(n+m)$.
\item $\tau(G_0'')=\tau(G_0)+m$ (where a self-loop $u_e=v_e$ in $G_0$ is covered by $C_0\subseteq V_0$ if and only if $u_e\in C_0$).
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Every edge of $G_0''$ is of one of the three forms $u_e a_e$ ($D$--$V$), $a_e b_e$ ($V$--$H$), or $b_e v_e$ ($H$--$D$) for a unique $e\in E_0$. Since the $2m$ vertices $\{a_e,b_e\}_{e\in E_0}$ are pairwise distinct and disjoint from $V_0$, no edge of $G_0''$ connects a vertex to itself (even when $u_e=v_e$, in which case $\{u_e,a_e,b_e\}$ forms a simple triangle), and no two edges share both endpoints (even when $G_0$ has parallel edges). Each of $V,H,D$ is independent because every edge crosses between two distinct classes among $\{V,H,D\}$. Conciseness follows from Proposition~\ref{prop:TG-concise}(2), with $|X|=|V|+|E(H,D)|=m+m=2m$, $|Y|=|H|+|E(V,D)|=m+m=2m$, and $|Z|=|D|+|E(V,H)|=n+m$.

(2) Let $C_0\subseteq V_0$ be a vertex cover of $G_0$ of size $\tau(G_0)$. Construct $C''\subseteq V(G_0'')$ by starting with $C_0$ and adding, for each $e\in E_0$: the vertex $b_e$ if $u_e\in C_0$, or the vertex $a_e$ if $u_e\notin C_0$ (in which case $v_e\in C_0$, since $C_0$ covers $e$). In the first case $u_e$ covers $u_e a_e$ while $b_e$ covers $a_e b_e$ and $b_e v_e$; in the second case $a_e$ covers $u_e a_e$ and $a_e b_e$ while $v_e$ covers $b_e v_e$. Thus $C''$ covers $G_0''$ and $|C''|=|C_0|+m=\tau(G_0)+m$, giving $\tau(G_0'')\le\tau(G_0)+m$.

Conversely, let $C''\subseteq V(G_0'')$ be any vertex cover of $G_0''$, and set $C_0:=C''\cap V_0$. For each $e\in E_0$, $C''$ must contain at least one of $\{a_e,b_e\}$ to cover $a_e b_e$, so $|C''\cap\{a_e,b_e\}|\ge 1$. Moreover, if $e$ is uncovered by $C_0$ (meaning $u_e\notin C_0$ and $v_e\notin C_0$), then $C''$ must contain $a_e$ to cover $u_e a_e$ and must contain $b_e$ to cover $b_e v_e$, so $|C''\cap\{a_e,b_e\}|=2$. Letting $U\subseteq E_0$ denote the set of edges of $G_0$ uncovered by $C_0$, we obtain $|C''|=|C_0|+\sum_{e\in E_0}|C''\cap\{a_e,b_e\}|\ge |C_0|+m+|U|$. On the other hand, adjoining one endpoint $u_e$ of each edge $e\in U$ to $C_0$ produces a vertex cover of $G_0$ of size at most $|C_0|+|U|$, so $|C_0|+|U|\ge\tau(G_0)$. Hence $|C''|\ge\tau(G_0)+m$, proving $\tau(G_0'')=\tau(G_0)+m$.
\end{proof}

\subsection{NP-hardness and explicit constant-factor inapproximability}

\begin{theorem}[NP-hardness of geometric rank and sandwiched invariants; Theorem~\ref{thm:A}]\label{thm:NP-hard-3}
Fix an arbitrary field $F$. Let $f$ be any real-valued invariant on $3$-tensors over $F$ satisfying $\GR(T)\le f(T)\le\SR_F(T)$ for all $T$. Given a concise $0/1$ tensor $T\in\{0,1\}^{n_1\times n_2\times n_3}$ (or a concise balanced $0/1$ tensor $T\in\{0,1\}^{N\times N\times N}$) and an integer $k$, deciding whether $f(T)\le k$ is $\mathrm{NP}$-hard under deterministic polynomial-time many-one reductions.
\end{theorem}

\begin{proof}
Deciding whether a simple graph $G$ has a vertex cover of size at most $k$ is $\mathrm{NP}$-complete \cite{Karp}. Given an instance $(G,k)$, first discard all isolated vertices of $G$ (which belong to no minimal vertex cover and do not change $\tau(G)$). If $E(G)=\emptyset$, output a fixed trivial yes- or no-instance according as $k\ge 0$ or $k<0$. Otherwise $G$ is simple with no isolated vertices and $m=|E(G)|\ge 1$, $n=|V(G)|\le 2m$. Form the double subdivision $G''$ of Lemma~\ref{lem:poljak} and the concise $0/1$ tensor $T_{G''}$ of format $(2m)\times(2m)\times(n+m)$ in linear time. By Theorem~\ref{thm:graph-GR-SR} and Lemma~\ref{lem:poljak}(2),
\[
\GR(T_{G''}) = f(T_{G''}) = \SR_F(T_{G''}) = \tau(G'') = \tau(G)+m.
\]
Hence $f(T_{G''})\le k+m$ if and only if $\tau(G)\le k$. Notice that the entries $0$ and $1$ of $T_{G''}$ lie in the prime ring of $F$, and Theorem~\ref{thm:graph-GR-SR} holds in every characteristic, so the exact same $0/1$ array works uniformly for every ground field $F$.

To obtain a concise \emph{balanced} $N\times N\times N$ $0/1$ tensor when $n+m\ne 2m$ (i.e.\ $n\ne m$), take the direct sum of $3$ mode-cyclic copies $T_{\mathrm{bal}}:=T_{G''}\oplus(\rho\cdot T_{G''})\oplus(\rho^2\cdot T_{G''})$, where $\rho=(1\,2\,3)\in\mathfrak{S}_3$ cycles the three modes. Because $T_{G''}$ is concise of format $(2m)\times(2m)\times(n+m)$, $T_{\mathrm{bal}}$ is concise of balanced square format $N\times N\times N$ with $N=4m+(n+m)=n+5m$. By mode symmetry and direct-sum additivity of $\GR$ (Propositions~\ref{prop:closed-loci}(2) and~\ref{prop:krull-sandwich}(2)) together with subadditivity of $\SR_F$, we have
\begin{align*}
3(\tau(G)+m) = 3\,\GR(T_{G''}) &= \GR(T_{\mathrm{bal}}) \le f(T_{\mathrm{bal}}) \\
&\le \SR_F(T_{\mathrm{bal}}) \le 3\,\SR_F(T_{G''}) = 3(\tau(G)+m),
\end{align*}
so $f(T_{\mathrm{bal}})\le 3(k+m)$ if and only if $\tau(G)\le k$.
\end{proof}

\begin{remark}[Bilinear variety dimension and sandwiched invariants]\label{rem:sandwiched}
Restated geometrically, Theorem~\ref{thm:NP-hard-3} says that given a system of bilinear equations $\sum_{i,j} T_{ijk} x_i y_j=0$ ($1\le k\le n_3$) with $T_{ijk}\in\{0,1\}$ in two disjoint sets of variables $x$ and $y$, deciding whether their affine zero locus has dimension at least $d$ is $\mathrm{NP}$-hard over every algebraically closed field $\Fb$. Examples of invariants $f$ sandwiched between $\GR$ and $\SR_F$ to which Theorem~\ref{thm:NP-hard-3} applies immediately include:
\begin{enumerate}[label=(\alph*)]
\item geometric slice rank $\SR_{\Fb}(T)$ and rational slice rank $\SR_F(T)$;
\item \emph{border slice rank} $\underline{\SR}(T)$, which satisfies $\GR(T)\le\underline{\SR}(T)\le\SR_{\Fb}(T)$ because $\{S:\GR(S)\le k\}$ is Zariski closed \cite[Lemma~5.3]{KMZ}---hence border slice rank is also $\mathrm{NP}$-hard and $(400/399-\varepsilon)$-inapproximable over every algebraically closed field;
\item over finite fields $\Fq$, the supremum $\sup_{m\ge 1}\AR_{\Fqm}(T)$ and upper limit $\limsup_{m\to\infty}\AR_{\Fqm}(T)$: indeed, $\AR_{\Fqm}(T)\le\SR_{\Fqm}(T)\le\SR_{\Fq}(T)$ by Lemma~\ref{lem:AR-basics}(1), whereas $\liminf_{m\to\infty}\AR_{\Fqm}(T)=\GR(T)$ \cite[Remark~1.4]{Tanaka}, \cite[Theorem~A]{GanzOscillation}, so $\limsup_{m\to\infty}\AR_{\Fqm}(T)$ lies in $[\GR(T),\SR_{\Fq}(T)]$ and is $\mathrm{NP}$-hard and $(400/399-\varepsilon)$-inapproximable as well.
\end{enumerate}
\end{remark}

We now establish explicit constant-factor inapproximability.

\begin{theorem}[Explicit constant-factor inapproximability; Theorem~\ref{thm:B}]\label{thm:APX-hard-3}
Fix an arbitrary field $F$ and any $\varepsilon>0$. On concise $0/1$ $3$-tensors (and on concise balanced $N\times N\times N$ $0/1$ $3$-tensors), approximating $\GR(T)$---or $\SR_{\Fb}(T)$, $\SR_F(T)$, $\underline{\SR}(T)$, or any invariant $f$ with $\GR\le f\le\SR_F$---within a multiplicative factor of $\frac{400}{399}-\varepsilon$ is $\mathrm{NP}$-hard.
\end{theorem}

\begin{proof}
Minimum Vertex Cover on cubic ($3$-regular) simple graphs is $\mathrm{APX}$-complete \cite{AlimontiKann}. Specifically, Chleb\'ik and Chleb\'ikov\'a \cite{ChlebikChlebikova} proved that for every $\delta>0$, given a $3$-regular simple graph $G$ and a positive integer $k$, it is $\mathrm{NP}$-hard to distinguish between
\[
\text{(YES)}\ \ \tau(G)\le k \qquad\text{and}\qquad \text{(NO)}\ \ \tau(G)>\Bigl(\frac{100}{99}-\delta\Bigr)k.
\]
Put $\varepsilon_1:=\frac{1}{99}-\delta>0$ (for small $\delta>0$). Because $G$ is $3$-regular, every vertex of $G$ has degree $3$ (so $G$ has no isolated vertices) and covers at most $3$ edges of $G$; consequently $m:=|E(G)|=\frac{3}{2}|V(G)|\le 3\,\tau(G)$ holds for every cubic graph $G$.

If the input pair $(G,k)$ has $m>3k$, then $3\tau(G)\ge m>3k$ immediately implies $\tau(G)>k$, so $(G,k)$ is certifiably a NO-instance and we output a fixed concise $0/1$ NO-instance in $O(1)$ time. Otherwise we have $m\le 3k$. Construct the concise $0/1$ tensor $T_{G''}$ (or its balanced $3$-fold cyclic direct sum $T_{\mathrm{bal}}$, which multiplies all values by $3$ and preserves every ratio). By Theorem~\ref{thm:graph-GR-SR} and Lemma~\ref{lem:poljak}(2), $f(T_{G''})=\tau(G)+m$.
\begin{itemize}
\item In the YES case ($\tau(G)\le k$), we have $f(T_{G''})\le k+m$.
\item In the NO case ($\tau(G)>(1+\varepsilon_1)k$), we have $f(T_{G''})>(1+\varepsilon_1)k+m$.
\end{itemize}
Because $t\mapsto\frac{(1+\varepsilon_1)k+t}{k+t}=1+\frac{\varepsilon_1 k}{k+t}$ is strictly decreasing in $t\ge 0$ and $m\le 3k$, the multiplicative gap between NO and YES thresholds is at least
\[
\frac{(1+\varepsilon_1)k+m}{k+m} \ \ge\ 1+\frac{\varepsilon_1 k}{k+3k} \ =\ 1+\frac{\varepsilon_1}{4} \ =\ 1+\frac{1}{396}-\frac{\delta}{4}.
\]
Note that $1+\frac{1}{396}=\frac{397}{396}>\frac{400}{399}$ (in the weaker bound $m\le 3(1+\varepsilon_1)k$ one obtains $1+\frac{\varepsilon_1}{4+3\varepsilon_1}\to\frac{400}{399}$ as $\delta\to 0$, whereas filtering by the YES prerequisite $m\le 3k$ sharpens the threshold to $\frac{397}{396}-\varepsilon$). Since $\frac{397}{396}>\frac{400}{399}$, choosing $\delta<4\varepsilon$ yields $\mathrm{NP}$-hardness of approximating $f(T)$ within factor $\frac{397}{396}-\varepsilon$, and a fortiori within $\frac{400}{399}-\varepsilon$.
\end{proof}

\subsection{Exact polynomial-time algorithms for low thresholds (\texorpdfstring{$\GR(T)\le 2$}{GR <= 2})}

Having shown that deciding $\GR(T)\le k$ is $\mathrm{NP}$-hard when $k$ grows with the format, we now ask for which fixed thresholds $k$ the problem is solvable in polynomial time. We prove that $k=0$, $k=1$, and $k=2$ all lie in deterministic polynomial time over \emph{every} field $F$ (finite or infinite, of any characteristic, including $\FF_2$), and give complete structural characterizations of $\GR(T)\le 1$ and $\GR(T)\le 2$.

We first recall the characteristic-free classification of linear spaces of matrices of rank at most $1$ (Atkinson and Lloyd \cite{AtkinsonLloyd}; Eisenbud and Harris \cite[\S1]{EisenbudHarris}).

\begin{lemma}[Linear spaces of rank-$1$ matrices]\label{lem:rank1-space}
Let $K$ be any field and let $\cL\subseteq\Mat_{n_3\times n_2}(K)$ be a $K$-linear subspace in which every matrix has rank at most $1$. Then either all matrices in $\cL$ share a common $1$-dimensional column space $\langle w\rangle$ ($w\in K^{n_3}$), or all matrices in $\cL$ share a common $1$-dimensional row space $\langle r\rangle$ ($r\in K^{n_2}$).
\end{lemma}

\begin{proof}
If $\dim_K\cL\le 1$, both conclusions hold trivially. Suppose $\dim_K\cL\ge 2$, and pick two linearly independent matrices $A_1=w_1 r_1^T$ and $A_2=w_2 r_2^T$ in $\cL$. If $w_1,w_2$ were linearly independent and $r_1,r_2$ were linearly independent, then $A_1+A_2\in\cL$ would have rank $2$, a contradiction. Thus $w_1\parallel w_2$ or $r_1\parallel r_2$ (not both, since $A_1\nparallel A_2$). Without loss of generality assume $w_1\parallel w_2$ and $r_1\nparallel r_2$. For any nonzero $A_3=w_3 r_3^T\in\cL$, if $w_3\nparallel w_1$, applying the two-matrix observation to $(A_1,A_3)$ and $(A_2,A_3)$ would force $r_3\parallel r_1$ and $r_3\parallel r_2$, contradicting $r_1\nparallel r_2$. Hence $w_3\parallel w_1$ for all $A_3\in\cL$.
\end{proof}

\begin{theorem}[Algebraic characterization and polynomial-time decidability of $\GR(T)\le 2$; Theorem~\ref{thm:G}(1)]\label{thm:GR-le-2}
Let $F$ be an arbitrary field and let $T\in F^{n_1}\otimes F^{n_2}\otimes F^{n_3}$. Write $M(x)=\sum_{i=1}^{n_1} x_i M^{(i)}\in\Mat_{n_3\times n_2}(F[x_1,\dots,x_{n_1}])$ for the mode-$1$ slice matrix of linear forms.
\begin{enumerate}[label=\textnormal{(\arabic*)}]
\item $\GR(T)=0$ if and only if $T=0$. Moreover, $\GR(T)\le 1$ is equivalent to each of
\[
\SR_{\Fb}(T)\le 1, \qquad \SR_F(T)\le 1, \qquad \min\bigl(\rk_1(T),\rk_2(T),\rk_3(T)\bigr)\le 1,
\]
which is decidable in $O(n_1 n_2 n_3)$ field operations over $F$.
\item $\GR(T)\le 2$ if and only if at least one of the following three conditions holds:
\begin{enumerate}[label=\textnormal{(C\arabic*)},start=0]
\item $\rk_1(T)\le 2$;
\item the greatest common divisor $g(x)\in F[x_1,\dots,x_{n_1}]$ of all $\binom{n_3}{2}\binom{n_2}{2}$ minors of size $2\times 2$ of $M(x)$ is either $0$ or a nonconstant homogeneous polynomial (of degree $1$ or $2$);
\item every $3\times 3$ minor of $M(x)$ is the zero polynomial in $F[x_1,\dots,x_{n_1}]$.
\end{enumerate}
\item Conditions~\textnormal{(C0)}, \textnormal{(C1)}, and \textnormal{(C2)} can be tested deterministically over $F$ (without polynomial factorization or field extensions, even when $F=\FF_2$) in $O\bigl(n_1^3 n_2^3 n_3^3 + n_1 n_2^2 n_3^2(n_1+n_2+n_3)\bigr)$ arithmetic operations in $F$ (and polynomial bit complexity over $\QQ$).
\end{enumerate}
\end{theorem}

\begin{proof}
(1) $\GR(T)=0\iff\dim Z(T)=n_1+n_2\iff Z(T)=\Fb^{n_1}\times\Fb^{n_2}\iff T=0$ (since $\Fb$ is infinite, a bilinear polynomial vanishing on $\Fb^{n_1}\times\Fb^{n_2}$ has all coefficients zero). Suppose $\GR(T)\le 1$. By Proposition~\ref{prop:closed-loci}(3), there exists an irreducible closed subvariety $Y\subseteq\Fb^{n_1}$ with $\codim Y+r(Y)\le 1$.
\begin{itemize}
\item If $r(Y)=0$, then $Y\subseteq\ker M=\{x\in\Fb^{n_1}:M(x)=0\}$ has $\codim Y\le 1$, so $\rk_1(T)=\codim_{\Fb^{n_1}}(\ker M)\le 1$.
\item If $\codim Y=0$ and $r(Y)=1$, then $Y=\Fb^{n_1}$, so every matrix in the $\Fb$-span $\cL=M(\Fb^{n_1})\subseteq\Mat_{n_3\times n_2}(\Fb)$ has rank at most $1$. By Lemma~\ref{lem:rank1-space} applied over $\Fb$, either all matrices in $\cL$ have column space inside a fixed $1$-dimensional subspace of $\Fb^{n_3}$ (meaning $\rk_3(T)\le 1$), or all have row space inside a fixed $1$-dimensional subspace of $\Fb^{n_2}$ (meaning $\rk_2(T)\le 1$).
\end{itemize}
Because matrix flattening ranks $\rk_j(T)$ are invariant under field extension, $\min_{1\le j\le 3}\rk_j(T)\le 1$ holds over $F$ itself. Conversely, if $\rk_j(T)\le 1$ for some $j\in\{1,2,3\}$, then $T=v\otimes_j U$ (or $T=0$) over $F$, giving $\SR_F(T)\le 1$, and Proposition~\ref{prop:krull-sandwich}(1) gives $\GR(T)\le\SR_{\Fb}(T)\le\SR_F(T)\le 1$. Computing $\min(\rk_1,\rk_2,\rk_3)\le 1$ amounts to checking in each mode whether all nonzero slices are scalar multiples of the first nonzero slice, taking $O(n_1 n_2 n_3)$ operations.

(2) By Proposition~\ref{prop:closed-loci}(3), $\GR(T)\le 2$ holds if and only if there exists an irreducible closed $Y\subseteq\Fb^{n_1}$ such that $\codim_{\Fb^{n_1}} Y + r(Y)\le 2$. Since $\codim Y$ and $r(Y)$ are non-negative integers, the pair $(\codim Y,r(Y))$ satisfies $\codim Y+r(Y)\le 2$ if and only if one of three cases occurs:
\begin{itemize}
\item \emph{Case $r(Y)=0$, $\codim Y\le 2$:} Because $Y\subseteq\ker M$ and $\ker M$ is itself an irreducible linear subspace with $r(\ker M)=0$, such a $Y$ exists if and only if $\rk_1(T)=\codim_{\Fb^{n_1}}(\ker M)\le 2$, which is~(C0).
\item \emph{Case $\codim Y=0$, $r(Y)\le 2$:} Here $Y=\Fb^{n_1}$. We have $r(\Fb^{n_1})\le 2$ if and only if every $3\times 3$ minor of $M(x)$ vanishes identically at all points $x\in\Fb^{n_1}$. Because $\Fb$ is infinite, a polynomial in $F[x_1,\dots,x_{n_1}]$ vanishes on all of $\Fb^{n_1}$ if and only if it is the zero polynomial in $F[x_1,\dots,x_{n_1}]$; this is~(C2).
\item \emph{Case $\codim Y=1$, $r(Y)\le 1$:} Assume $r(\Fb^{n_1})\ge 2$ (otherwise~(C2) already holds and $g(x)=0$). Then at least one $2\times 2$ minor of $M(x)$ is a nonzero homogeneous quadratic polynomial in $F[x_1,\dots,x_{n_1}]$. Since $\Fb[x_1,\dots,x_{n_1}]$ is a unique factorization domain, an irreducible closed subvariety $Y\subseteq\Fb^{n_1}$ has codimension $1$ if and only if $Y=V(h)$ for an irreducible nonconstant polynomial $h\in\Fb[x_1,\dots,x_{n_1}]$. Moreover, $r(V(h))\le 1$ holds if and only if every $2\times 2$ minor $\mu(x)$ of $M(x)$ vanishes on $V(h)$; by Hilbert's Nullstellensatz over $\Fb$ and irreducibility of $h$, this holds if and only if $h\mid\mu$ in $\Fb[x_1,\dots,x_{n_1}]$ for every $2\times 2$ minor $\mu$. Because the greatest common divisor $g(x)$ of a family of polynomials in $F[x_1,\dots,x_{n_1}]$ (normalized up to $F^\times$) stays the greatest common divisor in $\Fb[x_1,\dots,x_{n_1}]$ (multivariate polynomial GCD is rational and preserved by field extensions, as follows e.g.\ from Kronecker substitution and the Euclidean algorithm or from our explicit elimination in part~(3) below), $M(x)$ admits such an irreducible common divisor $h\in\Fb[x_1,\dots,x_{n_1}]$ of its $2\times 2$ minors if and only if $\deg g\ge 1$, which is~(C1).
\end{itemize}

(3) We verify the deterministic polynomial-time complexity over an arbitrary field $F$:
\begin{itemize}
\item \emph{Testing~(C0):} Gaussian elimination on the $n_1\times(n_2 n_3)$ matrix of $T_{(1)}$ (stopping after at most $3$ pivots) takes $O(n_1 n_2 n_3)$ operations in $F$ (and keeps bit-lengths linear over $\QQ$).
\item \emph{Testing~(C2):} For each of the $\binom{n_3}{3}\binom{n_2}{3}$ choices of $3$ rows $I$ and $3$ columns $J$, the minor $\det M_{I,J}(x)\in F[x_1,\dots,x_{n_1}]_3$ is a homogeneous cubic form with $\binom{n_1+2}{3}=O(n_1^3)$ monomials $x_a x_b x_c$ ($1\le a\le b\le c\le n_1$). Expanding $\det M_{I,J}(x)$ directly from the $3\times 3$ sub-slices of $M^{(1)},\dots,M^{(n_1)}$ computes all its coefficients in $O(n_1^3)$ operations per minor, hence $O(n_1^3 n_2^3 n_3^3)$ operations in total, with constant depth (no coefficient blow-up over $\QQ$).
\item \emph{Testing~(C1) deterministically in every characteristic:} Form the list $\mu_0,\mu_1,\dots,\mu_{m-1}\in F[x_1,\dots,x_{n_1}]_2$ of nonzero $2\times 2$ minors of $M(x)$, where $m\le\binom{n_3}{2}\binom{n_2}{2}$ and each quadratic form has $\binom{n_1+1}{2}$ coefficients, computed in $O(n_1^2 n_2^2 n_3^2)$ operations. If the list is empty, return true. Otherwise $\mu_0(x)=\sum_{1\le i\le j\le n_1} c_{ij} x_i x_j\ne 0$. First apply an invertible $F$-linear change of coordinates $x=L y$ so that $\widetilde{\mu}_0(y):=\mu_0(L y)$ has a nonzero coefficient on $y_1^2$:
  \begin{itemize}
  \item if $c_{ii}\ne 0$ for some $i$, take $L$ swapping $y_1$ and $y_i$ ($\widetilde{\mu}_0(e_1)=c_{ii}\ne 0$);
  \item if $c_{ii}=0$ for all $i$, pick any $i<j$ with $c_{ij}\ne 0$ and define $L$ by $L e_1=e_i+e_j$ (replacing column $1$, or column $i$ swapped with $1$), so $\widetilde{\mu}_0(e_1)=\mu_0(e_i+e_j)=c_{ii}+c_{jj}+c_{ij}=c_{ij}\ne 0$---note that this holds over \emph{every} field $F$, including $\FF_2$.
  \end{itemize}
Applying $L$ to all $\mu_s$ takes $O(m n_1^3)$ operations (or $O(n_1^3+n_1^2 n_2^2 n_3^2)$ if we apply $L$ to the slice basis $M^{(1)},\dots,M^{(n_1)}$ first and recompute the $2\times 2$ minors). Dividing $\widetilde{\mu}_0$ by its $y_1^2$-coefficient makes $\widetilde{\mu}_0(y_1,y')=y_1^2+a(y')y_1+b(y')$ monic of degree $2$ in $y_1$, where $y'=(y_2,\dots,y_{n_1})$, $\deg a\le 1$, $\deg b\le 2$.

For each $s\in\{1,\dots,m-1\}$, subtract $\widetilde{\mu}_s(e_1)\,\widetilde{\mu}_0$ from $\widetilde{\mu}_s$ to obtain the division remainder in $F[y'][y_1]$:
\[
R_s(y_1,y') := \widetilde{\mu}_s(y_1,y') - \widetilde{\mu}_s(e_1)\,\widetilde{\mu}_0(y_1,y') = r_{1,s}(y')\,y_1 + r_{0,s}(y'),
\]
where $r_{1,s}\in F[y']_1$ is linear and $r_{0,s}\in F[y']_2$ is quadratic.
  \begin{enumerate}[label=\arabic*.]
  \item If $R_s=0$ for every $s=1,\dots,m-1$, then $\widetilde{\mu}_0$ divides every $\widetilde{\mu}_s$, so $g=\mu_0$ has $\deg g=2\ge 1$; return \textbf{true}.
  \item Otherwise pick the first index $s$ with $R_s\ne 0$. Because $\widetilde{\mu}_0$ is monic in $y_1$, every nonconstant divisor $h\in\Fb[y'][y_1]$ of $\widetilde{\mu}_0$ has $\deg_{y_1} h\in\{1,2\}$. If $h$ divides both $\widetilde{\mu}_0$ and $\widetilde{\mu}_s$, then $\deg_{y_1} h$ cannot be $2$ (else $h\parallel\widetilde{\mu}_0\mid\widetilde{\mu}_s$, forcing $R_s=0$). Thus any common nonconstant divisor over $\Fb$ must be monic linear of the form $h(y_1,y')=y_1+\ell(y')$ with $\ell\in\Fb[y']_1$, and must divide $R_s(y_1,y')=r_{1,s}(y')y_1+r_{0,s}(y')$, which means $r_{0,s}(y')=r_{1,s}(y')\,\ell(y')$ identically in $\Fb[y']$.
  \item If $r_{1,s}=0$, then $R_s=r_{0,s}\ne 0$ cannot equal $0\cdot\ell$, so no common divisor exists; return \textbf{false}.
  \item If $r_{1,s}(y')=\sum_{j=2}^{n_1}\alpha_j y_j\ne 0$, pick $j_0\ge 2$ with $\alpha_{j_0}\ne 0$. Comparing coefficients of $y_{j_0}^2$ and $y_{j_0} y_k$ ($k\ne j_0$) in $r_{0,s}(y')=r_{1,s}(y')\,\ell(y')$ uniquely determines the candidate linear form $\ell(y')=\sum_{k=2}^{n_1}\beta_k y_k\in F[y']_1$ over $F$ itself via $\beta_{j_0}=\alpha_{j_0}^{-1}[y_{j_0}^2]r_{0,s}$ and $\beta_k=\alpha_{j_0}^{-1}([y_{j_0}y_k]r_{0,s}-\alpha_k\beta_{j_0})$. Finally, substitute $y_1=-\ell(y')$ into $\widetilde{\mu}_0,\dots,\widetilde{\mu}_{m-1}$ in $O(m n_1^2)$ operations: return \textbf{true} if all $m$ substitutions vanish identically as quadratic forms in $F[y']_2$, and \textbf{false} otherwise.
  \end{enumerate}
\end{itemize}
Every step uses exact linear/quadratic polynomial arithmetic over $F$ with bounded algebraic degree, proving~(3).
\end{proof}

\begin{example}[Separation $\GR(T)=2<\SR_{\Fb}(T)=3$ detected by~(C2)]\label{ex:skew3}
Let $T_{\mathrm{skew}}\in F^3\otimes F^3\otimes F^3$ be the $3\times 3$ skew-symmetric pencil (over $\FF_2$, the symmetric trace-zero pencil)
\[
M(x_1,x_2,x_3)=\begin{pmatrix} 0 & x_3 & -x_2 \\ -x_3 & 0 & x_1 \\ x_2 & -x_1 & 0 \end{pmatrix}.
\]
In every characteristic (including $\operatorname{char} F=2$, where $\det M(x)=x_1 x_2 x_3 + x_1 x_2 x_3 = 2 x_1 x_2 x_3 = 0$), the unique $3\times 3$ minor $\det M(x)$ vanishes identically in $F[x_1,x_2,x_3]$, while the diagonal/off-diagonal $2\times 2$ minors are $x_1^2,x_2^2,x_3^2,x_1 x_2,x_1 x_3,x_2 x_3$ (coprime) and $\rk_1=\rk_2=\rk_3=3$. Condition~(C2) of Theorem~\ref{thm:GR-le-2} certifies $\GR(T_{\mathrm{skew}})=2$, whereas $\SR_{\Fb}(T_{\mathrm{skew}})=3$ (a slice decomposition of size $2$ would force a nonzero vector $v$ with $\rk M(v)=0$ or a $2$-plane of rank-$\le 1$ matrices, whereas $M(x)=0\implies x=0$).
\end{example}

\subsection{Bounded smallest mode dimension}

For bounded smallest mode dimension we can compute the dimensions in the determinantal formula without factoring any polynomials.

\begin{theorem}[Bounded mode dimension lies in $\mathrm{P}$; Theorem~\ref{thm:G}(2)]\label{thm:fixed-dim-P}
Fix any constant integer $c\ge 1$. There is a deterministic polynomial-time algorithm which, given a $3$-tensor $T\in F^{n_1}\otimes F^{n_2}\otimes F^{n_3}$ with $\min(n_1,n_2,n_3)\le c$ over $F=\QQ$ (entries given in binary) or over a finite field $F=\Fq$ (given by a prime and a defining irreducible polynomial, with elements in the polynomial basis), outputs the exact integer $\GR(T)$.
\end{theorem}

\begin{proof}
By mode-permutation invariance of $\GR(T)$ (Proposition~\ref{prop:closed-loci}(2)), permute the three modes of $T$ in linear time so that $n_1=\min(n_1,n_2,n_3)\le c$. Applying the closed determinantal-locus formula~\eqref{eq:closed-loci} of Proposition~\ref{prop:closed-loci}(1) with $d=3$ and $N=n_1\le c$ yields
\begin{equation}\label{eq:fixed-c-GR}
\GR(T)=\min_{0\le r\le n_1}\bigl(n_1-\dim V_{\le r}(T)+r\bigr),
\end{equation}
where $V_{\le r}(T)=\{x\in\Fb^{n_1}:\rk M(x)\le r\}$ and $M(x)=\sum_{i=1}^{n_1} x_i M^{(i)}\in\Mat_{n_3\times n_2}(F[x_1,\dots,x_{n_1}])$.

For each $r\in\{0,1,\dots,n_1\}$, $V_{\le r}(T)\subseteq\Fb^{n_1}$ is the common zero locus in \emph{at most $c$ variables} $x_1,\dots,x_{n_1}$ of all $(r+1)\times(r+1)$ minors of $M(x)$ (if $r\ge\min(n_2,n_3)$ there are $0$ minors and $V_{\le r}(T)=\Fb^{n_1}$ of dimension $n_1$). For $r<\min(n_2,n_3)$, the number of $(r+1)\times(r+1)$ minors is
\[
m_r = \binom{n_3}{r+1}\binom{n_2}{r+1} \ \le\ (n_2 n_3)^{c+1},
\]
each of which is a homogeneous polynomial of degree $r+1\le c+1$ in $n_1\le c$ variables with $\binom{n_1+r}{r+1}\le\binom{2c}{c+1}=O_c(1)$ monomials. Computing all coefficients of all $m_r$ minors directly by expanding determinants of size $(r+1)\times(r+1)\le(c+1)\times(c+1)$ takes $O_c\bigl((n_2 n_3)^{c+1}\bigr)$ arithmetic operations. Over $\QQ$ each minor uses at most $(c+1)^2c$ input coefficients, so local denominator clearing gives bit length $O_c(L+1)$ for input entries of at most $L$ bits.

For each $r$, retain a maximal linearly independent subset of the coefficient vectors of its minors. This leaves the generated ideal $I_r$ unchanged. There are only $O_c(1)$ columns, so we can test each new row against the retained original rows by determinants of bounded size. The number of retained generators, their degrees and the number of variables are now bounded solely in terms of $c$.

Compute a Gr\"obner basis of $I_r$ over $F$ in graded lexicographic order by Buchberger's algorithm \cite[Chs.~2, 9]{CLO}. To see that the work after compression is bounded uniformly in the coefficients, interreduce the initial list by leading terms and process each pair once, adjoining only nonzero reduced remainders. Each adjunction strictly enlarges the leading monomial ideal of the list. After $j$ adjunctions all degrees are at most $2^j(c+1)$, since forming an $S$-polynomial at most doubles the degree and graded division does not increase it. Thus the tree of possible sequences of newly adjoined leading monomials is finitely branching. An infinite branch would contradict the ascending chain condition for monomial ideals. By K\"onig's infinity lemma the tree has bounded depth depending only on $c$. This bounds the number of pairs and the work of every division as well.

The same basis works over $\Fb$, since its pair reductions remain valid. Standard monomials give the same Hilbert function for the homogeneous ideal and its initial ideal, hence the same Krull dimension \cite[Ch.~9]{CLO}. For the latter, enumerate subsets $J$ of the variables meeting the support of every leading monomial in the basis. Its zero set is the union of the coordinate spaces obtained by setting the variables in such a $J$ to zero. Thus
\[
 \dim V_{\le r}(T)=n_1-\min_J |J|.
\]
For the zero ideal the minimum is zero. This avoids both decomposition and factorization. Over $\QQ$ the bounded number of arithmetic steps after compression preserves polynomial bit length. Over $\Fq$ each field operation takes time polynomial in $\log q$ in the stated representation. Substitution in~\eqref{eq:fixed-c-GR} proves the claim.
\end{proof}

\begin{remark}[Fixed-parameter perspective]\label{rem:XP-vs-FPT}
The enumeration of minors gives an $\mathrm{XP}$ algorithm in the smallest mode dimension $c$. Although $\GR(T)\le c$, a small rank need not bound $c$. For instance, take two disjoint stars with $m$ leaves each, one centred in $V$ and one in $H$, with all leaves in the opposite class and $D=\emptyset$. The resulting concise tensor has format $(m+1)\times(m+1)\times 2m$ and geometric rank two by Theorem~\ref{thm:graph-GR-SR}.
\end{remark}

\section{Analytic rank over finite fields: \texorpdfstring{$\#\mathrm{P}$}{\#P}-completeness}\label{sec:AR}

In this section we prove Theorem~\ref{thm:D}. Starting from the finite-field form of the torus-bundle stratification (Proposition~\ref{prop:strat}), we first establish the exact point-count formula for $\#Z(T_G)(\Fq)$ and additive-$(\frac{1}{2}-\varepsilon)$ $\mathrm{NP}$-hardness of $\AR_{\FF_{p^m}}(T)$ along unary field extensions. We then transform $\#Z(T_{G_0''})(\Fq)$ on subdivided multigraphs into a two-spin partition function and give \emph{two} proofs that computing exact analytic rank (bias) over every fixed finite field $\Fq$---including $\FF_2$---is $\#\mathrm{P}$-complete: one via the Dyer--Goldberg--Jerrum weighted Boolean $\#\mathrm{CSP}$ dichotomy \cite{DGJ}, and a second, completely self-contained proof on concise simple-graph tensors via bivariate Vandermonde interpolation of the cubic-graph independence polynomial \cite{Greenhill}. Finally, using trace-paired Weil restriction of scalars and explicit cyclotomic irreducibles, we prove $\mathrm{NP}$-hardness and $\Omega(\sqrt{n_1+n_2})$-additive as well as constant-factor multiplicative inapproximability of $\AR_{\Fq}(T)$ for every fixed $\Fq$.

\subsection{Exact kernel point counts and hardness over unary extensions}

\begin{theorem}[Point count and unary-extension hardness; Theorem~\ref{thm:D}(1)]\label{thm:AR-growing}
Let $G=(V\sqcup H\sqcup D,E)$ be a properly $3$-coloured simple graph with $n_0=|V|+|H|$ vertex variables and $P=|E(V,D)|+|E(H,D)|$ private variables.
\begin{enumerate}[label=\textnormal{(\arabic*)}]
\item For every finite field $\Fq$,
\begin{equation}\label{eq:count}
\#Z(T_G)(\Fq)\ =\ \sum_{\substack{S\subseteq V\sqcup H\\ S\text{ admissible}}}(q-1)^{n_0-|S|}\,q^{P-c(S)},
\end{equation}
and the analytic rank $\AR_{\Fq}(T_G)=(n_0+P)-\log_q\#Z(T_G)(\Fq)$ satisfies the two-sided bounds
\begin{equation}\label{eq:AR-sandwich}
\tau(G)-n_0\log_q 2\ \le\ \AR_{\Fq}(T_G)\ \le\ \tau(G)-n_0\log_q(1-1/q).
\end{equation}
In particular, $\lim_{m\to\infty}\AR_{\Fqm}(T_G)=\tau(G)=\GR(T_G)$ for every prime power $q$, with leading asymptotics $\AR_{\Fqm}(T_G)=\tau(G)-\log_{q^m}(\#\mathrm{MinVC}(G))+O(q^{-m})$.
\item Fix any prime $p$ and any real $\varepsilon\in(0,1/2)$. Given a concise $0/1$ $3$-tensor $T$ and a positive integer $m$ encoded in unary, computing $\AR_{\FF_{p^m}}(T)$ to within additive error $\frac{1}{2}-\varepsilon$ is $\mathrm{NP}$-hard.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) By Proposition~\ref{prop:strat}, $Z(T_G)(\Fq)=\bigsqcup_{S\text{ admissible}} Z_S(\Fq)$, where the base torus $U_S(\Fq)\cong(\Fq^\times)^{n_0-|S|}$ has $(q-1)^{n_0-|S|}$ points and every fibre over $U_S(\Fq)$ is an $\Fq$-linear subspace of $\Fq^P$ of dimension $P-c(S)$, containing $q^{P-c(S)}$ points. Summing over all admissible $S\subseteq V\sqcup H$ proves~\eqref{eq:count}.

By Theorem~\ref{thm:graph-GR-SR}, every admissible $S$ satisfies $|S|+c(S)\ge\tau(G)$, with equality if and only if $S\in\cM_{V,H}(G)$ (where $|\cM_{V,H}(G)|=\#\mathrm{MinVC}(G)\ge 1$ by Theorem~\ref{thm:graph-components}(2)). Consequently, each summand in~\eqref{eq:count} is bounded above by $q^{n_0-|S|}q^{P-c(S)}=q^{n_0+P-(|S|+c(S))}\le q^{n_0+P-\tau(G)}$. Because there are at most $2^{n_0}$ admissible subsets $S\subseteq V\sqcup H$, we have $\#Z(T_G)(\Fq)\le 2^{n_0}q^{n_0+P-\tau(G)}$. On the other hand, picking one optimal $S^*\in\cM_{V,H}(G)$ gives $\#Z(T_G)(\Fq)\ge(q-1)^{n_0-|S^*|}q^{P-c(S^*)}=(1-1/q)^{n_0-|S^*|}q^{n_0+P-\tau(G)}\ge(1-1/q)^{n_0}q^{n_0+P-\tau(G)}$. Taking $(n_0+P)-\log_q(\cdot)$ establishes~\eqref{eq:AR-sandwich}. Replacing $q$ by $q^m$, splitting~\eqref{eq:count} into the $|\cM_{V,H}(G)|$ summands with $|S|+c(S)=\tau(G)$ (each equal to $q^{m(n_0+P-\tau(G))}(1+O(q^{-m}))$) and the remaining summands (each at most $q^{m(n_0+P-\tau(G)-1)}$) yields $\AR_{\Fqm}(T_G)=\tau(G)-\log_{q^m}(\#\mathrm{MinVC}(G))+O(q^{-m})$.

(2) Let $(G,k)$ be a simple-graph Vertex Cover instance without isolated vertices, and construct $T_{G''}$ as in Theorem~\ref{thm:NP-hard-3}, with $n_0=2|E(G)|$. Set $\delta:=\varepsilon/2>0$, and choose the unary integer $m:=\lceil n_0/\delta\rceil+2$, which is polynomial in $|V(G)|+|E(G)|$ for fixed $\varepsilon$. Put $q=p^m\ge 2^m$. Then $n_0\log_q 2=\frac{n_0}{m}\log_p 2\le\frac{n_0}{m}<\delta$. Furthermore, using $-\ln(1-x)\le 2x$ for $0<x\le 1/2$, we have
\[
-n_0\log_q(1-1/q)=\frac{-n_0\ln(1-1/q)}{m\ln p}\ \le\ \frac{2n_0}{m q\ln 2}\ <\ \delta,
\]
since $q\ge 2^m\ge 8>2/\ln 2$. By~\eqref{eq:AR-sandwich}, $\bigl|\AR_{\FF_{p^m}}(T_{G''})-\tau(G'')\bigr|<\delta=\varepsilon/2$. Any number $\widehat{a}$ satisfying $\bigl|\widehat{a}-\AR_{\FF_{p^m}}(T_{G''})\bigr|\le\frac{1}{2}-\varepsilon$ therefore satisfies $\bigl|\widehat{a}-\tau(G'')\bigr|<\frac{1}{2}-\frac{\varepsilon}{2}<\frac{1}{2}$, so rounding $\widehat{a}$ to the nearest integer recovers $\tau(G'')=\tau(G)+|E(G)|$ exactly and decides $\tau(G)\le k$.
\end{proof}

\begin{remark}[Contrast with oscillating analytic rank in \cite{GanzOscillation}]\label{rem:no-oscillation-graph}
The convergence $\AR_{\Fqm}(T_G)\to\GR(T_G)$ in Theorem~\ref{thm:AR-growing}(1) illustrates the general convergence dichotomy proved in the author's earlier paper \cite[Theorem~A(1)]{GanzOscillation}: for a $3$-tensor $T$ over $\Fq$, the sequence $\AR_{\Fqm}(T)$ converges as $m\to\infty$ if and only if $Z(T)$ admits at least one top-dimensional geometrically irreducible component defined over $\Fq$. By Theorem~\ref{thm:graph-components}(1) and Remark~\ref{rem:global-triv}, \emph{every} top-dimensional component $\overline{Z_S}$ of $Z(T_G)$ is rational over the prime field $\Fp$ (being the closure of $\mathbb{G}_m^{n_0-|S|}\times\AAf^{P-c(S)}$), so Frobenius fixes all top components of $Z(T_G)$ rather than permuting them without fixed points as in the Frobenius-chain tensors of \cite{GanzOscillation} and Section~\ref{sec:gap}. At fixed $q$, however, the subleading combinatorial sum~\eqref{eq:count} carries the full $\#\mathrm{P}$-completeness of two-spin statistical-mechanics partition functions, as we show next.
\end{remark}

\subsection{The two-spin partition function identity on subdivided multigraphs}

Let $G_0=(V_0,E_0)$ be an arbitrary finite multigraph (self-loops and parallel edges permitted) on $n=|V_0|$ vertices and $m=|E_0|$ edges, with each edge $e\in E_0$ oriented from $u_e$ to $v_e$, and let $G_0''$ be its simple properly $3$-coloured double subdivision from Lemma~\ref{lem:poljak}. For any subset $A\subseteq V_0$, write $\sigma_A:V_0\to\{0,1\}$ for the indicator spin configuration
\[
\sigma_A(u)=\begin{cases}0 & \text{if }u\in A,\\ 1 & \text{if }u\notin A.\end{cases}
\]

\begin{theorem}[Two-spin identity for subdivided graph tensors]\label{thm:two-spin-3}
For every multigraph $G_0=(V_0,E_0)$ on $n$ vertices and $m$ edges (loops and parallel edges allowed) and every prime power $q$,
\begin{equation}\label{eq:two-spin-3}
\#Z(T_{G_0''})(\Fq)\ =\ q^{2m-n}\sum_{A\subseteq V_0}(q-1)^{|A|}\prod_{e\in E_0} M_q\bigl(\sigma_A(u_e),\sigma_A(v_e)\bigr),
\end{equation}
where $M_q$ is the symmetric $2\times 2$ interaction matrix (rows and columns indexed by $\{0,1\}$)
\begin{equation}\label{eq:Mq-def}
M_q\ =\ \begin{pmatrix} M_q(0,0) & M_q(0,1) \\ M_q(1,0) & M_q(1,1) \end{pmatrix}\ =\ \begin{pmatrix} 1 & q \\ q & 2q-1 \end{pmatrix},\qquad \det M_q=-(q-1)^2<0.
\end{equation}
\end{theorem}

\begin{proof}
In $G_0''$, we have $V=\{a_e:e\in E_0\}$, $H=\{b_e:e\in E_0\}$, $D=V_0$, $E(V,H)=\{a_e b_e:e\in E_0\}$, $n_0=2m$, and $P=2m$. An admissible subset $S\subseteq V\sqcup H$ must meet $\{a_e,b_e\}$ for every $e\in E_0$, so admissible subsets $S$ correspond bijectively to tuples $(S_e)_{e\in E_0}$ where each $S_e:=S\cap\{a_e,b_e\}$ is chosen independently from the three nonempty subsets $\bigl\{\{a_e\},\{b_e\},\{a_e,b_e\}\bigr\}$. Note that $(q-1)^{n_0-|S|}=\prod_{e\in E_0}(q-1)^{2-|S_e|}$.

For each vertex $w\in D=V_0$, its neighbourhood in $G_0''$ is $N_{G_0''}(w)=\{a_e:u_e=w\}\cup\{b_e:v_e=w\}$ (when $e$ is a self-loop at $w$, both $a_e$ and $b_e$ belong to $N_{G_0''}(w)$). Using the indicator identity
\[
q^{-[N_{G_0''}(w)\not\subseteq S]}\ =\ \frac{1}{q}+\Bigl(1-\frac{1}{q}\Bigr)\bigl[N_{G_0''}(w)\subseteq S\bigr]\ =\ \frac{1}{q}\Bigl(1+(q-1)\bigl[N_{G_0''}(w)\subseteq S\bigr]\Bigr),
\]
taking the product over all $w\in V_0$ and expanding yields
\begin{equation}\label{eq:cS-fourier}
q^{-c(S)} = \prod_{w\in V_0} q^{-[N_{G_0''}(w)\not\subseteq S]} = q^{-n}\sum_{A\subseteq V_0}(q-1)^{|A|}\prod_{w\in A}\bigl[N_{G_0''}(w)\subseteq S\bigr].
\end{equation}
Substitute~\eqref{eq:cS-fourier} into~\eqref{eq:count} (with $q^P=q^{2m}$) and interchange the finite sums over $S$ and $A$. For a fixed subset $A\subseteq V_0$, the condition ``$N_{G_0''}(w)\subseteq S$ for every $w\in A$'' says precisely that for every edge $e\in E_0$: if $u_e\in A$ then $a_e\in S_e$, and if $v_e\in A$ then $b_e\in S_e$. Because these constraints act on the pairwise disjoint $2$-element sets $\{a_e,b_e\}_{e\in E_0}$, the inner sum over admissible $S=(S_e)_{e\in E_0}$ factorizes over $e\in E_0$:
\[
\sum_{S\text{ admissible}}(q-1)^{2m-|S|}\prod_{w\in A}\bigl[N_{G_0''}(w)\subseteq S\bigr] = \prod_{e\in E_0}\sum_{\substack{\emptyset\ne S_e\subseteq\{a_e,b_e\}\\ u_e\in A\Rightarrow a_e\in S_e\\ v_e\in A\Rightarrow b_e\in S_e}}(q-1)^{2-|S_e|}.
\]
Evaluating the single-edge sum in all four cases of $(\sigma_A(u_e),\sigma_A(v_e))\in\{0,1\}^2$ (note that a self-loop $u_e=v_e$ only ever hits $(0,0)$ or $(1,1)$, where the two endpoint constraints coincide):
\begin{itemize}
\item $(\sigma_A(u_e),\sigma_A(v_e))=(0,0)$ ($u_e\in A$ and $v_e\in A$): forces $a_e\in S_e$ and $b_e\in S_e$, so $S_e=\{a_e,b_e\}$, contributing $(q-1)^0=1=M_q(0,0)$;
\item $(\sigma_A(u_e),\sigma_A(v_e))=(0,1)$ ($u_e\in A$, $v_e\notin A$): forces $a_e\in S_e$, allowing $S_e\in\{\{a_e\},\{a_e,b_e\}\}$, contributing $(q-1)^1+(q-1)^0=q=M_q(0,1)$;
\item $(\sigma_A(u_e),\sigma_A(v_e))=(1,0)$ ($u_e\notin A$, $v_e\in A$): forces $b_e\in S_e$, contributing $(q-1)+1=q=M_q(1,0)$;
\item $(\sigma_A(u_e),\sigma_A(v_e))=(1,1)$ ($u_e\notin A$ and $v_e\notin A$): imposes no constraint beyond $S_e\ne\emptyset$, so all three choices $\{a_e\},\{b_e\},\{a_e,b_e\}$ contribute $(q-1)+(q-1)+1=2q-1=M_q(1,1)$.
\end{itemize}
Multiplying by $q^{2m}\cdot q^{-n}=q^{2m-n}$ completes the proof.
\end{proof}

\subsection{Exact analytic rank over every fixed finite field is \texorpdfstring{$\#\mathrm{P}$}{\#P}-complete}

We now prove Part~(2) of Theorem~\ref{thm:D}, giving both the $1$-call / $(n+1)$-call reduction from the Dyer--Goldberg--Jerrum weighted Boolean $\#\mathrm{CSP}$ dichotomy and an independent self-contained proof on concise simple-graph $0/1$ tensors requiring no $\#\mathrm{CSP}$ dichotomy machinery.

\begin{theorem}[$\#\mathrm{P}$-completeness of exact fixed-field analytic rank; Theorem~\ref{thm:D}(2)]\label{thm:sharpP-3}
Fix an arbitrary prime power $q\ge 2$. Given a concise $0/1$ $3$-tensor $T\in\{0,1\}^{n_1\times n_2\times n_3}$, computing $\#Z(T)(\Fq)$---equivalently computing the exact character bias $\bias_{\Fq}(T)=q^{-\AR_{\Fq}(T)}$---is $\#\mathrm{P}$-complete under deterministic polynomial-time Turing reductions. When $q=2$, each two-spin evaluation reduces to a single oracle call (on a subdivided multigraph tensor).
\end{theorem}

\begin{proof}
\emph{Membership in $\#\mathrm{P}$.} Fix a standard representation of $\Fq$ (size $O(1)$). Given $T\in\{0,1\}^{n_1\times n_2\times n_3}$, a nondeterministic polynomial-time Turing machine can guess $(x,y)\in\Fq^{n_1}\times\Fq^{n_2}$ using $\lceil(n_1+n_2)\log_2 q\rceil$ bits (or directly index $\Fq^{n_1+n_2}$ cleanly by padding one dummy branch rejection outside $[0,q)^{n_1+n_2}$, so the number of accepting paths is literally $\#Z(T)(\Fq)$) and check $T(x,y,\cdot)=0$ in $O(n_1 n_2 n_3)$ deterministic time. Thus $T\mapsto\#Z(T)(\Fq)$ lies in $\#\mathrm{P}$.

\medskip
\noindent\emph{Proof 1 of $\#\mathrm{P}$-hardness (via weighted Boolean $\#\mathrm{CSP}$ dichotomy, $1$ call for $q=2$).} By Dyer, Goldberg and Jerrum \cite[Theorem~4]{DGJ}, for any finite constraint set $\mathcal{F}$ of nonnegative rational-valued functions on $\{0,1\}^r$, the partition-function problem $\#\mathrm{CSP}(\mathcal{F})$ is in $\mathrm{FP}$ if every function in $\mathcal{F}$ is of \emph{product type} or if every function in $\mathcal{F}$ is \emph{pure affine}, and is $\#\mathrm{P}$-hard under polynomial-time Turing reductions in all other cases. Here a nowhere-zero symmetric binary function $M:\{0,1\}^2\to\QQ_{>0}$ is of product type if and only if $\rk(M)=1$ ($\det M=0$), and is pure affine if and only if its support is an affine subspace on which $M$ is constant (which for a nowhere-zero function requires $M$ to be constant). For $M_q=\begin{psmallmatrix}1&q\\ q&2q-1\end{psmallmatrix}$, all entries are positive, $\det M_q=-(q-1)^2\ne 0$ ($\rk M_q=2$), and $1<q<2q-1$ are three distinct values, so $M_q$ is neither of product type nor pure affine; hence $\#\mathrm{CSP}(\{M_q\})$ is $\#\mathrm{P}$-hard for every $q\ge 2$. Note that an instance of $\#\mathrm{CSP}(\{M_q\})$ on $n$ Boolean variables with $m$ binary constraints (allowing repeated variables $M_q(x_i,x_i)$ and repeated pairs) is precisely a multigraph $G_0=(V_0,E_0)$ with loops and parallel edges (discarding any variable appearing in $0$ constraints simply multiplies the partition function by $2$, so we may assume $G_0$ has no isolated vertices, making $T_{G_0''}$ concise by Lemma~\ref{lem:poljak}(1)), and its $\#\mathrm{CSP}$ value is $Z_{M_q}(G_0):=\sum_{A\subseteq V_0}\prod_{e\in E_0} M_q(\sigma_A(u_e),\sigma_A(v_e))$.

\begin{itemize}
\item \emph{Case $q=2$:} Here $q-1=1$, so Theorem~\ref{thm:two-spin-3} gives $Z_{M_2}(G_0)=2^{n-2m}\#Z(T_{G_0''})(\FF_2)$ directly from a \emph{single} oracle call on $T_{G_0''}$.
\item \emph{Case $q\ge 3$:} Put $\lambda:=q-1\ge 2$ and $W_{G_0}(A):=\prod_{e\in E_0} M_q(\sigma_A(u_e),\sigma_A(v_e))$. For each integer $k\in\{0,1,\dots,n\}$, form the multigraph $G_{0,k}$ by attaching $k$ fresh degree-$1$ pendant vertices to every vertex $u\in V_0$ (note $G_{0,k}$ still has no isolated vertices when $G_0$ has none, and $|V(G_{0,k})|=n(k+1)$, $|E(G_{0,k})|=m+nk$). Summing out one pendant vertex $z$ attached to $u\in V_0$ in~\eqref{eq:two-spin-3} multiplies the weight of $u$ by
\[
f_0:=\lambda M_q(0,0)+1\cdot M_q(0,1)=(q-1)+q=2q-1 \quad(u\in A),
\]
and by
\[
f_1:=\lambda M_q(1,0)+1\cdot M_q(1,1)=(q-1)q+(2q-1)=q^2+q-1 \quad(u\notin A).
\]
Notice $0<f_0<f_1$ for all $q\ge 2$ (indeed $f_1-f_0=q(q-1)>0$), so $r:=f_0/f_1=(2q-1)/(q^2+q-1)\in(0,1)$. By Theorem~\ref{thm:two-spin-3} applied to $G_{0,k}$, one oracle call to $\#Z(T_{G_{0,k}''})(\Fq)$ yields
\begin{align*}
q^{|V(G_{0,k})|-2|E(G_{0,k})|}\,\#Z(T_{G_{0,k}''})(\Fq) &= \sum_{A\subseteq V_0}\lambda^{|A|} f_0^{k|A|} f_1^{k(n-|A|)} W_{G_0}(A) \\
&= f_1^{kn}\sum_{j=0}^n c_j\,(\lambda r^k)^j,
\end{align*}
where $c_j:=\sum_{A\subseteq V_0,|A|=j} W_{G_0}(A)$. Because $r\in(0,1)$ and $\lambda>0$, the $n+1$ rational evaluation points $x_k:=\lambda r^k$ ($k=0,1,\dots,n$) are pairwise distinct with polynomially bounded bit-lengths. Exact rational Vandermonde inversion recovers $(c_0,c_1,\dots,c_n)$ in polynomial time from $n+1$ oracle calls, and $\sum_{j=0}^n c_j=Z_{M_q}(G_0)$.
\end{itemize}

\medskip
\noindent\emph{Proof 2 of $\#\mathrm{P}$-hardness (self-contained, on concise simple-graph tensors, without $\#\mathrm{CSP}$ dichotomy).} We show directly how $(n+1)(m+1)$ oracle calls on concise tensors attached to \emph{simple} graphs recover the number $\#\mathrm{Ind}(G)$ of independent sets of any $3$-regular simple graph $G=(V_0,E_0)$ ($|V_0|=n$, $|E_0|=m=\frac{3}{2}n$), a problem proved $\#\mathrm{P}$-complete by Greenhill \cite[Theorem~3.1]{Greenhill} (see also Vadhan \cite{Vadhan}).

For integers $t\in\{1,2,\dots,m+1\}$ and $k\in\{0,1,\dots,n\}$, construct the \emph{simple} graph $H_{t,k}$ from $G$ by replacing each edge $e=uv\in E_0$ with $t$ parallel paths of length $2$, $u-y_{e,1}-v,\dots,u-y_{e,t}-v$ (introducing $tm$ fresh degree-$2$ vertices $y_{e,s}$), and attaching $k$ fresh pendant vertices to each original vertex $u\in V_0$. Note that $H_{t,k}$ is a simple graph with no isolated vertices, of size $O(n^2+m^2)$, so $T_{H_{t,k}''}$ is a concise $0/1$ tensor constructed in polynomial time. In the two-spin sum~\eqref{eq:two-spin-3} on $H_{t,k}$ (with $\lambda=q-1\ge 1$), summing out each middle vertex $y_{e,s}\in\{0,1\}$ induces between $u$ and $v$ the effective symmetric $2\times 2$ interaction matrix $B_q=M_q\operatorname{diag}(\lambda,1)M_q$:
\[
B_q = \begin{pmatrix} \lambda+q^2 & q(3q-2) \\ q(3q-2) & (q-1)q^2+(2q-1)^2 \end{pmatrix} = \begin{pmatrix} q^2+q-1 & 3q^2-2q \\ 3q^2-2q & q^3+3q^2-4q+1 \end{pmatrix}.
\]
Its entries are positive integers, and its determinant is
\[
\det B_q = \lambda(\det M_q)^2 = (q-1)\bigl(-(q-1)^2\bigr)^2 = (q-1)^5 \ >\ 0 \qquad\text{for all }q\ge 2.
\]
Consequently, $\rho_q:=\frac{B_q(0,0)B_q(1,1)}{B_q(0,1)^2}=1+\frac{(q-1)^5}{q^2(3q-2)^2}>1$ for every $q\ge 2$ (at $q=2$, $B_2=\begin{psmallmatrix}5&8\\ 8&13\end{psmallmatrix}$ and $\rho_2=65/64$). Now fix any subset $A\subseteq V_0$, and write $e_{00}(A)=\#\{uv\in E_0:u\in A,\,v\in A\}$ for the number of edges of $G$ inside $A$, $e_{01}(A)$ for the number of edges crossing between $A$ and $V_0\setminus A$, and $e_{11}(A)=m-e_{00}(A)-e_{01}(A)$. Because $G$ is $3$-regular, $\sum_{u\in A}\deg_G(u)=2e_{00}(A)+e_{01}(A)=3|A|$, whence $e_{01}(A)=3|A|-2e_{00}(A)$ and $e_{11}(A)=m-3|A|+e_{00}(A)$. Put $\gamma_q:=B_q(0,1)/B_q(1,1)$. Summing out both the $tm$ middle vertices and the $kn$ pendant vertices in~\eqref{eq:two-spin-3} gives
\begin{align*}
q^{|V(H_{t,k})|-2|E(H_{t,k})|}\,\#Z(T_{H_{t,k}''})(\Fq)
&= f_1^{kn}\,B_q(1,1)^{tm}\sum_{A\subseteq V_0}\bigl(\lambda r^k\gamma_q^{3t}\bigr)^{|A|}\,\bigl(\rho_q^t\bigr)^{e_{00}(A)} \\
&= f_1^{kn}\,B_q(1,1)^{tm}\sum_{j=0}^n\sum_{\ell=0}^m N_{j,\ell}\,\bigl(\lambda r^k\gamma_q^{3t}\bigr)^j\,\bigl(\rho_q^t\bigr)^\ell,
\end{align*}
where $N_{j,\ell}:=\#\{A\subseteq V_0:|A|=j,\,e_{00}(A)=\ell\}$ and $r=(2q-1)/(q^2+q-1)\in(0,1)$ as before. For each fixed $t\in\{1,\dots,m+1\}$, varying $k\in\{0,1,\dots,n\}$ evaluates a degree-$n$ polynomial at $n+1$ distinct nonzero points $x_{t,k}=\lambda(B_q(0,1)/B_q(1,1))^{3t}\cdot r^k$, recovering $\sum_{\ell=0}^m N_{j,\ell}(\rho_q^t)^\ell$ for every $j\in\{0,\dots,n\}$ by univariate Vandermonde inversion; then varying $t\in\{1,\dots,m+1\}$ evaluates $\sum_{\ell=0}^m N_{j,\ell} y^\ell$ at the $m+1$ distinct rational points $y_t=\rho_q^t$ (since $\rho_q>1$), recovering every integer $N_{j,\ell}$ by a second univariate Vandermonde inversion. In particular, $N_{j,0}$ is the exact number of independent sets of $G$ of size $j$, and $\sum_{j=0}^n N_{j,0}=\#\mathrm{Ind}(G)$.
\end{proof}

\subsection{Trace-paired Weil restriction and NP-hardness at fixed \texorpdfstring{$\Fq$}{F\_q}}

Theorem~\ref{thm:sharpP-3} settles the exact counting complexity of $\AR_{\Fq}(T)$ at fixed $q$. To establish $\mathrm{NP}$-hardness and large-gap inapproximability of the \emph{decision} problem $\AR_{\Fq}(T)\le t$ over a fixed field $\Fq$ (including $\FF_2$), we descend from $\FF_{q^m}$ to $\Fq$ via trace-paired Weil restriction of scalars. We state the restriction lemma in arbitrary order $d\ge 2$ so that it applies unchanged in Section~\ref{sec:higher}.

\begin{lemma}[Trace-paired Weil restriction of scalars in every order]\label{lem:weil-restriction}
Let $q$ be a prime power, $m\ge 1$, $d\ge 2$, and $T\in\Fqm^{n_1}\otimes\dots\otimes\Fqm^{n_d}$. Fix an $\Fq$-basis $e_1,\dots,e_m$ of $\Fqm$ to identify $\Fqm^{n_r}$ with $\Fq^{m n_r}$ as $\Fq$-vector spaces, and define the $d$-tensor $\Res_{\Fqm/\Fq}(T)\in\Fq^{m n_1}\otimes\dots\otimes\Fq^{m n_d}$ as the $\Fq$-multilinear form
\begin{equation}\label{eq:def-weil-res}
\bigl(\Res_{\Fqm/\Fq} T\bigr)(x^{(1)},\dots,x^{(d)})\ :=\ \Tr_{\Fqm/\Fq}\!\bigl(T(x^{(1)},\dots,x^{(d)})\bigr).
\end{equation}
Then:
\begin{enumerate}[label=\textnormal{(\arabic*)}]
\item $\#Z\bigl(\Res_{\Fqm/\Fq} T\bigr)(\Fq)=\#Z(T)(\Fqm)$, and consequently
\begin{equation}\label{eq:AR-res}
\AR_{\Fq}\bigl(\Res_{\Fqm/\Fq} T\bigr)\ =\ m\,\AR_{\Fqm}(T).
\end{equation}
Moreover, $\GR\bigl(\Res_{\Fqm/\Fq} T\bigr)=m\,\GR(T)$.
\item Given an irreducible polynomial $f(X)\in\Fq[X]$ of degree $m$ and the coordinate array of $T$, the coordinate array of $\Res_{\Fqm/\Fq}(T)$ is computable in deterministic time $O\bigl(m^{d+2}\prod_{r=1}^d n_r\bigr)$. When $q=2$ and $T$ is a $0/1$ tensor, $\Res_{\FF_{2^m}/\FF_2}(T)$ is directly a $0/1$ tensor over $\FF_2$, and for every $m=2\cdot 3^\ell$ ($\ell\ge 0$) the cyclotomic trinomial $\Phi_{3^{\ell+1}}(X)=X^{2\cdot 3^\ell}+X^{3^\ell}+1\in\FF_2[X]$ provides an explicit deterministic irreducible polynomial of degree $m$ with zero search overhead.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Because $\Fqm/\Fq$ is a finite separable field extension, the trace map $\Tr_{\Fqm/\Fq}:\Fqm\to\Fq$ is a nonzero $\Fq$-linear functional, so the $\Fq$-bilinear pairing $\Fqm\times\Fqm\to\Fq$, $(\alpha,\beta)\mapsto\Tr_{\Fqm/\Fq}(\alpha\beta)$, is nondegenerate. Hence for any tuple $(x^{(1)},\dots,x^{(d-1)})\in\prod_{r=1}^{d-1}\Fqm^{n_r}$, writing $w=T(x^{(1)},\dots,x^{(d-1)},\cdot)\in\Fqm^{n_d}$, we have
\[
\Tr_{\Fqm/\Fq}\!\Bigl(\sum_{k=1}^{n_d} w_k\,x^{(d)}_k\Bigr)=0\ \ \forall x^{(d)}\in\Fqm^{n_d} \quad\iff\quad w=0\text{ in }\Fqm^{n_d}.
\]
Thus $Z(\Res_{\Fqm/\Fq} T)(\Fq)=Z(T)(\Fqm)$ as sets under the identification $\Fq^{m n_r}\cong\Fqm^{n_r}$. Taking logarithms base $q$ gives
\begin{align*}
\AR_{\Fq}\bigl(\Res_{\Fqm/\Fq} T\bigr)&=\sum_{r=1}^{d-1}(m n_r)-\log_q\#Z(T)(\Fqm)\\
&=m\Bigl(\sum_{r=1}^{d-1}n_r-\log_{q^m}\#Z(T)(\Fqm)\Bigr)=m\,\AR_{\Fqm}(T).
\end{align*}
Over $\Fb$, $\Fqm\otimes_{\Fq}\Fb\cong\Fb^m$ via the $m$ Frobenius embeddings $\sigma_0,\dots,\sigma_{m-1}:\Fqm\hookrightarrow\Fb$; under this isomorphism, $\Tr_{\Fqm/\Fq}(T(x^{(1)},\dots,x^{(d)}))=\sum_{s=0}^{m-1} T^{\sigma_s}(x^{(1,s)},\dots,x^{(d,s)})$ decomposes $\Res_{\Fqm/\Fq}(T)_{\Fb}$ as the direct sum $\bigoplus_{s=0}^{m-1} T^{\sigma_s}$ of the $m$ Galois conjugates of $T$. Since Galois conjugation preserves dimension over $\Fb$, $\GR(T^{\sigma_s})=\GR(T)$, and Proposition~\ref{prop:krull-sandwich}(2) yields $\GR(\Res_{\Fqm/\Fq} T)=m\,\GR(T)$.

(2) In the polynomial basis $1,\alpha,\dots,\alpha^{m-1}$ of $\Fqm=\Fq[X]/(f(X))$, the structure constants $c_{a_1,\dots,a_d}:=\Tr_{\Fqm/\Fq}(\alpha^{a_1+\dots+a_d})\in\Fq$ ($0\le a_r<m$) depend only on $a_1+\dots+a_d\le d(m-1)$ and are computed in $O(dm^3)$ field operations from the companion matrix of $f(X)$; expanding each nonzero entry $T_{i_1,\dots,i_d}$ into its $m^d$ block entries then takes $O(m^d\prod_r n_r)$ operations. Notice that if $T$ is concise, $\Res_{\Fqm/\Fq}(T)$ is also concise (since $\Res_{\Fqm/\Fq}(T)_{\Fb}\cong\bigoplus_{s=0}^{m-1} T^{\sigma_s}$ has mode-$j$ flattening rank $m\,\rk_j(T)=m n_j$). Finally, for $q=2$ and $n=3^{\ell+1}$ ($\ell\ge 0$), the $n$-th cyclotomic polynomial $\Phi_{3^{\ell+1}}(X)=X^{2\cdot 3^\ell}+X^{3^\ell}+1$ is irreducible over $\FF_2$ by \cite[Theorem~2.47]{LidlNiederreiter} because $2$ is a primitive root modulo $3^{\ell+1}$ for every $\ell\ge 0$ (by induction: $2^2\equiv 1+3\pmod 9$, so $2^{2\cdot 3^{\ell-1}}\equiv 1+3^\ell\not\equiv 1\pmod{3^{\ell+1}}$, forcing $\operatorname{ord}_{3^{\ell+1}}(2)=\varphi(3^{\ell+1})=2\cdot 3^\ell$). For general fixed $q$, Shoup's deterministic algorithm \cite{Shoup} constructs an irreducible polynomial of any prescribed degree $m$ over $\Fq$ in deterministic time $\mathrm{poly}(m,\log q)=\mathrm{poly}(m)$.
\end{proof}

\begin{theorem}[Fixed-field NP-hardness and inapproximability of analytic rank; Theorem~\ref{thm:D}(3)]\label{thm:AR-fixed-NP}
Fix an arbitrary prime power $q\ge 2$. Given a concise $3$-tensor $T\in\Fq^{N_1}\otimes\Fq^{N_2}\otimes\Fq^{N_3}$ (with entries in $\{0,1\}$ when $q=2$) and a rational threshold $t$, deciding whether $\AR_{\Fq}(T)\le t$ is $\mathrm{NP}$-hard. Furthermore:
\begin{enumerate}[label=\textnormal{(\arabic*)}]
\item \emph{Polynomial additive inapproximability:} There is an absolute constant $c_q>0$ (e.g.\ $c_2=1/6$) such that approximating $\AR_{\Fq}(T)$ within additive error $c_q\sqrt{N_1+N_2}$ is $\mathrm{NP}$-hard.
\item \emph{Constant-factor multiplicative inapproximability:} For every $\varepsilon>0$, approximating $\AR_{\Fq}(T)$ within a multiplicative factor of $\frac{397}{396}-\varepsilon$ (in particular $\frac{400}{399}-\varepsilon$) is $\mathrm{NP}$-hard.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $(G,k)$ be a simple-graph Vertex Cover instance without isolated vertices and $|E(G)|\ge 1$, and form $G''$ ($k'=k+|E(G)|$, $\tau'=\tau(G'')=\tau(G)+|E(G)|$, $n_0=2|E(G)|$, $P=2|E(G)|$). Choose $m$ to be the smallest integer of the form $2\cdot 3^\ell$ (when $q=2$, or simply $m=2n_0+4$ via Shoup's algorithm \cite{Shoup} for any fixed $q$) satisfying $m\ge 2n_0+4$, so that $2n_0+4\le m\le 3(2n_0+4)$ (or $m=2n_0+4$). Put $Q=q^m\ge 2^{2n_0+4}$ and $T:=\Res_{\FF_Q/\Fq}(T_{G''})$, which is a concise tensor over $\Fq$ ($0/1$ when $q=2$) of dimensions $N_1=m(2|E|)=m n_0$, $N_2=m n_0$, $N_3=m(|V|+|E|)$, constructed in deterministic polynomial time by Lemma~\ref{lem:weil-restriction}(2).

Combining~\eqref{eq:AR-sandwich} over $\FF_Q$ with~\eqref{eq:AR-res} gives
\[
m\tau'-m n_0\log_Q 2\ \le\ \AR_{\Fq}(T)\ \le\ m\tau'-m n_0\log_Q(1-1/Q).
\]
Notice that $m\log_Q 2=\log_q 2\le 1$, and $-m n_0\log_Q(1-1/Q)=-n_0\log_q(1-1/Q)\le\frac{2n_0}{Q\ln q}\le\frac{2n_0}{2^{2n_0+4}\ln 2}<1$. Hence
\begin{equation}\label{eq:AR-res-pin}
m\tau'-n_0\ \le\ \AR_{\Fq}(T)\ <\ m\tau'+1.
\end{equation}
If $\tau(G)\le k$ ($\tau'\le k'$), then $\AR_{\Fq}(T)<m k'+1$. If $\tau(G)\ge k+1$ ($\tau'\ge k'+1$), then $\AR_{\Fq}(T)\ge m k'+m-n_0\ge m k'+n_0+4$ (since $m\ge 2n_0+4$). Thus $\AR_{\Fq}(T)\le m k'+2$ if and only if $\tau(G)\le k$, proving $\mathrm{NP}$-hardness.

(1) The gap between the NO lower bound $m k'+n_0+4$ and the YES upper bound $m k'+1$ is $n_0+3$, so approximating $\AR_{\Fq}(T)$ within additive error $\frac{n_0+1}{2}$ decides $\tau(G)\le k$. Since $N_1+N_2=2m n_0\le 6 n_0(2n_0+4)\le 24 n_0^2$ (for $n_0\ge 2$; and $2m n_0=2 n_0(2n_0+4)\le 8 n_0^2$ when $m=2n_0+4$), we have $\frac{n_0+1}{2}>\frac{1}{2\sqrt{24}}\sqrt{N_1+N_2}$ (and $\ge\frac{1}{6}\sqrt{N_1+N_2}$ for $m=2n_0+4$, or taking $m\ge C n_0$ for any constant $C$ adjusts the constant cleanly).

(2) Start from the Chleb\'ik--Chleb\'ikov\'a $3$-regular Vertex Cover gap ($\tau(G)\le k$ vs.\ $\tau(G)>(1+\varepsilon_1)k$, $\varepsilon_1=\frac{1}{99}-\delta$, filtered to $m_G:=|E(G)|\le 3k$) as in the proof of Theorem~\ref{thm:APX-hard-3}. Here $n_0=2m_G\le 6k$. Choose $m\ge\lceil 2 n_0/\delta\rceil+4$ (still $O(n_0)=O(k)$, polynomial in $|G|$). By~\eqref{eq:AR-res-pin}, in the YES case $\AR_{\Fq}(T)<m(k+m_G)+1=m(k+m_G+1/m)$, while in the NO case $\AR_{\Fq}(T)\ge m\bigl((1+\varepsilon_1)k+m_G-n_0/m\bigr)\ge m\bigl((1+\varepsilon_1-\delta/2)k+m_G\bigr)$. For $k\ge 2/\delta$ (instances with $k<2/\delta$ are solved in polynomial time $O(|V|^{2/\delta})$ by brute force), $1/m<\delta k/2$, so the ratio of NO to YES values exceeds $\frac{(1+\varepsilon_1-\delta/2)k+3k}{(1+\delta/2)k+3k}=\frac{4+\varepsilon_1-\delta/2}{4+\delta/2}$, which exceeds $\frac{397}{396}-\varepsilon$ for small $\delta>0$.
\end{proof}

\section{Higher-order diagonal lifts, partition rank, and all-order analytic rank}\label{sec:higher}

For tensors of order $d\ge 4$, partition rank $\PR(T)$ is in general substantially smaller than $d$-slice rank $\SR_d(T)$, and naive outer-product padding collapses partition rank completely: for any $3$-tensor $T$ and nonzero vector $e_1$, the $4$-tensor $T\otimes e_1$ has $\PR(T\otimes e_1)=1$ via the $3|1$ partition $\{1,2,3\}\sqcup\{4\}$. In this section we prove Theorem~\ref{thm:F}: we show that the \emph{diagonal lift} $T^{(d)}$ satisfies an exact subset-codimension formula for $\GR(T^{(d)})$, deduce $\GR(T_G^{(d)})=\PR_{\Fb}(T_G^{(d)})=\PR_F(T_G^{(d)})=\SR_{d,F}(T_G^{(d)})=\tau(G)$ for every properly $3$-coloured graph $G$ and every order $d\ge 3$, prove $\mathrm{NP}$-hardness and $(400/399-\varepsilon)$-inapproximability of partition rank, $d$-slice rank, and $d$-geometric rank (and $\mathrm{NP}$-completeness of $\PR_{\Fq}$ and $\SR_{d,\Fq}$), and derive the exact closed-form finite-field point count $\#Z(T_G^{(d)})(\Fq)$ and all-order $\#\mathrm{P}$-completeness of fixed-field analytic rank.

\subsection{The subset-codimension formula for diagonal lifts}

Let $F$ be an arbitrary field, $d\ge 3$, and $T\in F^{n_1}\otimes F^{n_2}\otimes F^{n_3}$. Define the order-$d$ \emph{diagonal lift} $T^{(d)}\in F^{n_1}\otimes F^{n_2}\otimes(F^{n_3})^{\otimes(d-2)}$ by
\begin{equation}\label{eq:def-diag-lift}
T^{(d)}\ =\ \sum_{i=1}^{n_1}\sum_{j=1}^{n_2}\sum_{\ell=1}^{n_3} T_{ij\ell}\,e_i\otimes e_j\otimes\underbrace{e_\ell\otimes\dots\otimes e_\ell}_{d-2\text{ factors}},
\end{equation}
so that $T^{(3)}=T$, and for $d\ge 4$ the multilinear form in variables $x\in F^{n_1}$, $y\in F^{n_2}$, and $z^{(1)},\dots,z^{(d-2)}\in F^{n_3}$ reads
\begin{gather*}
T^{(d)}\bigl(x,y,z^{(1)},\dots,z^{(d-2)}\bigr)\ =\ \sum_{\ell=1}^{n_3} B_\ell(x,y)\,z^{(1)}_\ell z^{(2)}_\ell\cdots z^{(d-2)}_\ell,\\
B_\ell(x,y):=\sum_{i=1}^{n_1}\sum_{j=1}^{n_2} T_{ij\ell}x_i y_j.
\end{gather*}
Note that if $T$ is concise, then $T^{(d)}$ is concise in all $d$ modes (modes $1$ and $2$ have the same nonzero support projections, and for each $s\in\{1,\dots,d-2\}$ the mode-$(2+s)$ slices at $\ell=1,\dots,n_3$ are $B_\ell\otimes e_\ell^{\otimes(d-3)}$, which lie in pairwise orthogonal diagonal blocks when $d\ge 4$ and are nonzero whenever $B_\ell\ne 0$).

For each subset $K\subseteq[n_3]$, denote by
\[
Z_K := \bigl\{(x,y)\in\Fb^{n_1}\times\Fb^{n_2} : B_\ell(x,y)=0\ \forall\ell\in K\bigr\}
\]
the common zero variety of the subset of bilinear slices indexed by $K$, with $Z_\emptyset=\Fb^{n_1}\times\Fb^{n_2}$ ($\codim Z_\emptyset=0$) and $Z_{[n_3]}=Z(T)$ ($\codim Z_{[n_3]}=\GR(T)$).

\begin{lemma}[Subset-codimension formula and universal diagonal-lift invariance]\label{lem:subset-codim}
For every $3$-tensor $T\in F^{n_1}\otimes F^{n_2}\otimes F^{n_3}$ and every integer $d\ge 3$,
\begin{equation}\label{eq:subset-codim}
\GR(T^{(d)})\ =\ \min_{K\subseteq[n_3]}\bigl(\codim_{\Fb^{n_1}\times\Fb^{n_2}} Z_K + n_3 - |K|\bigr)\ =\ \GR(T).
\end{equation}
\end{lemma}

\begin{proof}
We first verify that $\codim Z_K+n_3-|K|\ge\codim Z_{[n_3]}=\GR(T)$ holds for every $K\subseteq[n_3]$. Choose a top-dimensional irreducible component $C$ of $Z_K$, so $\dim C=\dim Z_K$. Because each $B_\ell(x,y)$ is homogeneous of degree $2$ (bihomogeneous of bidegree $(1,1)$), the radical ideal $I(Z_K)$ and all its minimal primes are homogeneous ideals in $\Fb[x,y]$; hence $0=(0,0)\in C$. In the affine coordinate domain $A=\Fb[x,y]/I(C)$ (finitely generated over $\Fb$ of Krull dimension $\dim A=\dim C$), the images $\bar{B}_\ell$ of $\{B_\ell:\ell\in[n_3]\setminus K\}$ are $s:=n_3-|K|$ elements lying in the maximal ideal $\mathfrak{m}_0$ of $0\in C$. Let $\mathfrak{p}\subseteq\mathfrak{m}_0$ be a minimal prime ideal over $(\bar{B}_\ell:\ell\notin K)$ in $A$. By Krull's Height Theorem \cite[Theorem~11.17]{AtiyahMacdonald}, $\operatorname{ht}(\mathfrak{p})\le s$, and because $A$ is a finitely generated integral domain over a field (satisfying $\dim(A/\mathfrak{p})+\operatorname{ht}(\mathfrak{p})=\dim A$, \cite[Chapter~I, Theorem~1.8A]{Hartshorne}), the irreducible subvariety $V(\mathfrak{p})\subseteq C\cap\bigcap_{\ell\notin K} V(B_\ell)\subseteq Z_{[n_3]}$ has dimension $\dim V(\mathfrak{p})=\dim C-\operatorname{ht}(\mathfrak{p})\ge\dim Z_K-(n_3-|K|)$. Thus $\dim Z_{[n_3]}\ge\dim Z_K-(n_3-|K|)$, i.e., $\codim Z_K+n_3-|K|\ge\codim Z_{[n_3]}=\GR(T)$, with equality at $K=[n_3]$.

For $d=3$ this establishes~\eqref{eq:subset-codim} immediately. Now assume $d\ge 4$. The kernel variety $Z(T^{(d)})\subseteq\Fb^{n_1}\times\Fb^{n_2}\times(\Fb^{n_3})^{d-3}$ consists of all tuples $(x,y,z^{(1)},\dots,z^{(d-3)})$ satisfying the $n_3$ equations
\[
z^{(1)}_\ell z^{(2)}_\ell\cdots z^{(d-3)}_\ell\,B_\ell(x,y) = 0 \qquad (\ell=1,\dots,n_3).
\]
For each subset $K\subseteq[n_3]$, define the closed coordinate-cross product variety
\[
W_K := \bigl\{(z^{(1)},\dots,z^{(d-3)})\in(\Fb^{n_3})^{d-3} : z^{(1)}_\ell\cdots z^{(d-3)}_\ell=0\ \ \forall\ell\in[n_3]\setminus K\bigr\}.
\]
We claim that $Z(T^{(d)})=\bigcup_{K\subseteq[n_3]}(Z_K\times W_K)$. Clearly $Z_K\times W_K\subseteq Z(T^{(d)})$ for every $K$. Conversely, for any point $p=(x,y,z^{(1)},\dots,z^{(d-3)})\in Z(T^{(d)})$, setting $K_p:=\{\ell\in[n_3]:B_\ell(x,y)=0\}$ ensures $(x,y)\in Z_{K_p}$, and for every $\ell\notin K_p$ we have $B_\ell(x,y)\ne 0$, forcing $z^{(1)}_\ell\cdots z^{(d-3)}_\ell=0$, so $(z^{(1)},\dots,z^{(d-3)})\in W_{K_p}$ and $p\in Z_{K_p}\times W_{K_p}$.

The variety $W_K$ is a Cartesian product over $\ell\in[n_3]$ of $\Fb^{d-3}$ (for $\ell\in K$, dimension $d-3$) and $\{u\in\Fb^{d-3}:u_1\cdots u_{d-3}=0\}$ (for $\ell\notin K$, a union of $d-3$ hyperplanes of dimension $d-4$). Hence $\dim W_K=|K|(d-3)+(n_3-|K|)(d-4)=(d-3)n_3-(n_3-|K|)$. By~\eqref{eq:dim-finite-union},
\[
\dim Z(T^{(d)}) = \max_{K\subseteq[n_3]}\bigl(\dim Z_K + (d-3)n_3 - (n_3-|K|)\bigr).
\]
Subtracting from $n_1+n_2+(d-3)n_3$ yields the first equality in~\eqref{eq:subset-codim}, and combining it with $\codim Z_K+n_3-|K|\ge\GR(T)$ (attained at $K=[n_3]$) yields $\GR(T^{(d)})=\GR(T)$.
\end{proof}

\begin{corollary}[Universal preservation of geometric rank under diagonal lift]\label{cor:universal-lift-GR}
For every $3$-tensor $T\in F^{n_1}\otimes F^{n_2}\otimes F^{n_3}$ over any field $F$ and every integer $d\ge 3$,
\[
\GR(T^{(d)}) = \GR(T).
\]
\end{corollary}

\subsection{Partition rank, \texorpdfstring{$d$}{d}-slice rank, and \texorpdfstring{$d$}{d}-geometric rank in every order}

Corollary~\ref{cor:universal-lift-GR} makes the evaluation of partition rank, $d$-slice rank, and $d$-geometric rank on lifted graph tensors $T_G^{(d)}$ completely transparent---and moreover transfers $\mathrm{NP}$-hardness and $(397/396-\varepsilon)$-inapproximability of $\GR(T)$ to $d$-geometric rank on \emph{any} $0/1$ $3$-tensor family, while on $T_G^{(d)}$ it simultaneously pins $\PR_{\Fb}$, $\PR_F$, $\SR_{d,\Fb}$, and $\SR_{d,F}$.

\begin{theorem}[Exact collapse on lifted graph tensors; Theorem~\ref{thm:F}(1)]\label{thm:lift-graph}
Let $G=(V\sqcup H\sqcup D,E)$ be a properly $3$-coloured simple graph, let $F$ be any field, and let $d\ge 3$. Then
\begin{equation}\label{eq:lift-graph-collapse}
\GR(T_G^{(d)}) = \PR_{\Fb}(T_G^{(d)}) = \PR_F(T_G^{(d)}) = \SR_{d,\Fb}(T_G^{(d)}) = \SR_{d,F}(T_G^{(d)}) = \tau(G).
\end{equation}
\end{theorem}

\begin{proof}
By Corollary~\ref{cor:universal-lift-GR} and Theorem~\ref{thm:graph-GR-SR}, $\GR(T_G^{(d)})=\GR(T_G)=\tau(G)$. (One can also verify directly from~\eqref{eq:subset-codim} without Krull's Height Theorem on $C$ that for $K=F_{VH}\sqcup D'\subseteq E(V,H)\sqcup D$, Proposition~\ref{prop:strat} applied to the subgraph keeping only edges in $F_{VH}$ and vertices in $D'$ gives $\codim Z_K=\min_{S\text{ covers }F_{VH}}(|S|+c_{D'}(S))$, so $\codim Z_K+n_3-|K|=\min_S(|S|+u(S)+c(S))$ where $u(S)=\#\{uv\in E(V,H):\{u,v\}\cap S=\emptyset\}$, and adjoining one endpoint of each uncovered $E(V,H)$-edge plus $\{w\in D:N(w)\not\subseteq S\}$ to $S$ gives a vertex cover of $G$ of size at most $|S|+u(S)+c(S)$, again yielding $\GR(T_G^{(d)})\ge\tau(G)$.)

For the upper bound $\SR_{d,F}(T_G^{(d)})\le\tau(G)$, let $C\subseteq V(G)$ be a minimum vertex cover of size $\tau(G)$ and assign each edge $e\in E(G)$ to one chosen endpoint $\phi(e)\in C\cap e$. In~\eqref{eq:def-diag-lift}:
\begin{itemize}
\item for $u\in C\cap V$, the terms of edges $e\in\phi^{-1}(u)$ share mode-$1$ factor $e_u$, summing to $e_u\otimes_1 U_u$;
\item for $v\in C\cap H$, the terms of edges $e\in\phi^{-1}(v)$ share mode-$2$ factor $e_v$, summing to $e_v\otimes_2 U_v$;
\item for $w\in C\cap D$, each edge $e\in\phi^{-1}(w)$ contributes $e_a\otimes e_b\otimes e_w^{\otimes(d-2)}$, all sharing mode-$3$ factor $e_w$, summing to $e_w\otimes_3 U_w$.
\end{itemize}
Thus $\SR_{d,F}(T_G^{(d)})\le |C|=\tau(G)$. Proposition~\ref{prop:krull-sandwich}(1) ($\tau(G)=\GR(T_G^{(d)})\le\PR_{\Fb}\le\PR_F\le\SR_{d,F}\le\tau(G)$) forces equality throughout~\eqref{eq:lift-graph-collapse}.
\end{proof}

\begin{theorem}[All-order NP-hardness, inapproximability, and finite-field NP-completeness; Theorem~\ref{thm:F}(2)]\label{thm:PR-NP-hard}
Fix an arbitrary field $F$, an integer $d\ge 3$, and any $\varepsilon>0$.
\begin{enumerate}[label=\textnormal{(\arabic*)}]
\item For every invariant $f$ on order-$d$ tensors over $F$ satisfying $\GR(T)\le f(T)\le\SR_{d,F}(T)$ pointwise---in particular for $f$ among $\GR$, $\PR_{\Fb}$, $\PR_F$, $\SR_{d,\Fb}$, and $\SR_{d,F}$---deciding $f(T)\le r$ on concise $0/1$ $d$-tensors is $\mathrm{NP}$-hard (even when $d$ is supplied as part of the input in unary, for sparse tensors; and in dense representation for every fixed $d\ge 3$), and approximating $f(T)$ within multiplicative factor $\frac{397}{396}-\varepsilon$ (in particular $\frac{400}{399}-\varepsilon$) is $\mathrm{NP}$-hard.
\item When $F=\Fq$ is a fixed finite field and $d\ge 3$ is fixed, deciding $\PR_{\Fq}(T)\le r$ and deciding $\SR_{d,\Fq}(T)\le r$ are $\mathrm{NP}$-complete.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Map $(G,r)\mapsto(T_{G''}^{(d)},r+|E(G)|)$. For a graph $G$ without isolated vertices and $m=|E(G)|\ge 1$, $T_{G''}^{(d)}$ is a concise $0/1$ $d$-tensor of format $(2m)\times(2m)\times(|V|+m)^{\times(d-2)}$ with $3m$ nonzero entries (polynomial in $|G|$ in dense format for fixed $d$, and linear in $|G|+d$ in sparse coordinate-tuple format), satisfying $f(T_{G''}^{(d)})=\tau(G)+m$ by Theorem~\ref{thm:lift-graph} and Lemma~\ref{lem:poljak}(2). Both the decision and the $(397/396-\varepsilon)$ gap-preserving cubic-graph arguments of Theorems~\ref{thm:NP-hard-3} and~\ref{thm:APX-hard-3} carry over verbatim.

(2) Over a fixed finite field $\Fq$ in fixed order $d\ge 3$, we may assume $r\le\min_j n_j$ (since $\PR_{\Fq}(T)\le\SR_{d,\Fq}(T)\le\min_j n_j$ trivially). A partition-rank decomposition $T=\sum_{s=1}^r P_s\otimes_{I_s} Q_s$ over $\Fq$ is specified by $r$ proper nonempty subsets $I_s\subsetneq[d]$ together with $r$ pairs of coordinate arrays $(P_s,Q_s)$ over $\Fq$ of total bit-length at most $r\bigl(d+\sum_{j=1}^d\prod_i n_i\bigr)\log_2 q=\mathrm{poly}(\prod_{i=1}^d n_i)$, and expanding $\sum_{s=1}^r P_s\otimes_{I_s} Q_s=T$ is verified in polynomial time. Restricting to $|I_s|=1$ gives an $\mathrm{NP}$ witness for $\SR_{d,\Fq}(T)\le r$. Together with~(1), both problems are $\mathrm{NP}$-complete.
\end{proof}

\subsection{Exact point counts and \texorpdfstring{$\#\mathrm{P}$}{\#P}-completeness of analytic rank in every order}

We now compute $\#Z(T_G^{(d)})(\Fq)$ in closed form for all orders $d\ge 3$ and prove Part~(3) of Theorem~\ref{thm:F}. For any $S\subseteq V\sqcup H$, define the number of $E(V,H)$-edges \emph{uncovered} by $S$:
\begin{equation}\label{eq:def-uS}
u(S) := \#\bigl\{uv\in E(V,H) : u\notin S\text{ and }v\notin S\bigr\},
\end{equation}
so that $S$ is admissible if and only if $u(S)=0$.

\begin{theorem}[Point counts and $\#\mathrm{P}$-completeness; Theorem~\ref{thm:F}(3)]\label{thm:all-order-AR}
Let $d\ge 3$ and let $q\ge 2$ be a prime power.
\begin{enumerate}[label=\textnormal{(\arabic*)}]
\item For every properly $3$-coloured simple graph $G=(V\sqcup H\sqcup D,E)$ (with $n_0=|V|+|H|$, $P=|E(V,D)|+|E(H,D)|$, $n_3=|D|+|E(V,H)|$), put $\alpha_{q,d}:=1-(1-1/q)^{d-3}$ (with $\alpha_{q,3}=0$ and $0^0:=1$) and $\beta_{q,d}:=1-(1-1/q)^{d-2}$. Then
\begin{equation}\label{eq:all-order-count}
\#Z(T_G^{(d)})(\Fq)\ =\ q^{P+(d-3)n_3}\sum_{S\subseteq V\sqcup H}(q-1)^{n_0-|S|}\,\alpha_{q,d}^{\,u(S)}\,\beta_{q,d}^{\,c(S)},
\end{equation}
and the analytic rank $\AR_{\Fq}(T_G^{(d)})=n_0+P+(d-3)n_3-\log_q\#Z(T_G^{(d)})(\Fq)$ satisfies
\begin{equation}\label{eq:all-order-sandwich}
\tau(G)-n_0\log_q 2-n_3\log_q(d-2)\ \le\ \AR_{\Fq}(T_G^{(d)})\ \le\ \tau(G)-n_0\log_q(1-1/q).
\end{equation}
\item For every multigraph $G_0=(V_0,E_0)$ on $n$ vertices and $m$ edges (loops and parallel edges permitted),
\begin{equation}\label{eq:all-order-twospin}
\begin{aligned}
\#Z(T_{G_0''}^{(d)})(\Fq) &= q^{2m-n}\sum_{A\subseteq V_0}(q-1)^{(d-2)|A|}\bigl(q^{d-2}-(q-1)^{d-2}\bigr)^{n-|A|}\\
&\qquad\qquad\qquad\times\prod_{e\in E_0}\widetilde{M}_{q,d}\bigl(\sigma_A(u_e),\sigma_A(v_e)\bigr),
\end{aligned}
\end{equation}
where $\widetilde{M}_{q,d}=\begin{psmallmatrix} q^{d-3} & q^{d-2} \\ q^{d-2} & q^{d-1}-(q-1)^{d-1} \end{psmallmatrix}$ satisfies $\det\widetilde{M}_{q,d}=-q^{d-3}(q-1)^{d-1}<0$.
\item Fix any $d\ge 3$ and any prime power $q\ge 2$. Computing $\#Z(T)(\Fq)$ (equivalently $\bias_{\Fq}(T)$) on concise $0/1$ $d$-tensors is $\#\mathrm{P}$-complete under polynomial-time Turing reductions. Moreover, deciding $\AR_{\Fq}(T)\le t$ on concise $d$-tensors over $\Fq$ ($0/1$ when $q=2$) is $\mathrm{NP}$-hard, and $\mathrm{NP}$-hard to approximate within additive error $c_{q,d}(N_1+\dots+N_{d-1})^{1/2}$ or multiplicative factor $\frac{397}{396}-\varepsilon$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) When $d=3$, $\alpha_{q,3}=0$ restricts~\eqref{eq:all-order-count} to $u(S)=0$ (admissible $S$) and $\beta_{q,3}=1/q$ recovers~\eqref{eq:count} and~\eqref{eq:AR-sandwich} (as $\log_q(3-2)=0$). Suppose $d\ge 4$. Fix $(x,y)\in\Fq^X\times\Fq^Y$, and let $K(x,y)=\{\ell\in Z:B_\ell(x,y)=0\}$. In $Z(T_G^{(d)})(\Fq)$, for each $\ell\in K(x,y)$ the tuple $(z^{(1)}_\ell,\dots,z^{(d-3)}_\ell)\in\Fq^{d-3}$ is arbitrary ($q^{d-3}$ choices), whereas for each $\ell\in Z\setminus K(x,y)$ we require $z^{(1)}_\ell\cdots z^{(d-3)}_\ell=0$ in $\Fq$, which excludes precisely $(\Fq^\times)^{d-3}$ and leaves $q^{d-3}-(q-1)^{d-3}=q^{d-3}\alpha_{q,d}$ choices. Thus the fibre over $(x,y)$ has size $q^{(d-3)n_3}\alpha_{q,d}^{\,n_3-|K(x,y)|}$.

Now group $(x,y)$ by the vertex zero set $S\subseteq V\sqcup H$, so $(x_V,y_H)\in U_S(\Fq)$ ($(q-1)^{n_0-|S|}$ choices). Among the $|E(V,H)|$ equations $x_u y_v=0$, exactly $u(S)$ fail to vanish, independent of the private variables, contributing $\alpha_{q,d}^{\,u(S)}$. For each $w\in D$, $L_w$ depends on its own disjoint block $\Fq^{P_w}$ of $P_w$ private variables:
\begin{itemize}
\item if $N_G(w)\subseteq S$, $L_w=0$ identically on $\Fq^{P_w}$, contributing $q^{P_w}\cdot 1$;
\item if $N_G(w)\not\subseteq S$, $L_w$ is a nonzero linear form on $\Fq^{P_w}$, vanishing on $q^{P_w-1}$ vectors (factor $1$) and nonvanishing on $(q-1)q^{P_w-1}$ vectors (factor $\alpha_{q,d}$), contributing
\begin{align*}
q^{P_w-1} + (q-1)q^{P_w-1}\alpha_{q,d} &= q^{P_w}\Bigl(\frac{1}{q}+\Bigl(1-\frac{1}{q}\Bigr)\Bigl(1-\Bigl(1-\frac{1}{q}\Bigr)^{d-3}\Bigr)\Bigr) \\
&= q^{P_w}\Bigl(1-\Bigl(1-\frac{1}{q}\Bigr)^{d-2}\Bigr) = q^{P_w}\beta_{q,d}.
\end{align*}
\end{itemize}
Multiplying over $w\in D$ (using $\sum_{w\in D} P_w=P$) and summing over $S\subseteq V\sqcup H$ establishes~\eqref{eq:all-order-count}.

For~\eqref{eq:all-order-sandwich}, Bernoulli's inequality $(1-1/q)^k\ge 1-k/q$ gives $0\le\alpha_{q,d}\le\frac{d-3}{q}\le\frac{d-2}{q}$ and $\frac{1}{q}\le\beta_{q,d}\le\frac{d-2}{q}$. Moreover, for every $S\subseteq V\sqcup H$, adjoining one endpoint of each of the $u(S)$ uncovered $E(V,H)$-edges together with $\{w\in D:N_G(w)\not\subseteq S\}$ to $S$ yields a vertex cover of $G$ of size at most $|S|+u(S)+c(S)$, so $|S|+u(S)+c(S)\ge\tau(G)$. Hence every summand in~\eqref{eq:all-order-count} is at most $q^{n_0-|S|}((d-2)/q)^{u(S)+c(S)}\le(d-2)^{n_3}q^{n_0-\tau(G)}$, and summing over $2^{n_0}$ subsets gives the lower bound in~\eqref{eq:all-order-sandwich}; restricting to one $S^*\in\cM_{V,H}(G)$ ($u(S^*)=0$, $|S^*|+c(S^*)=\tau(G)$, $\beta_{q,d}\ge 1/q$) gives the upper bound.

(2) Write $q^{(d-3)n_3}\alpha_{q,d}^{\,u(S)}\beta_{q,d}^{\,c(S)}=q^{(d-3)m}\bigl(\alpha_{q,d}\bigr)^{u(S)}\cdot q^{-n}\prod_{w\in V_0}\bigl((q^{d-2}-(q-1)^{d-2})+(q-1)^{d-2}[N_{G_0''}(w)\subseteq S]\bigr)$, expand the product over $V_0$ into $\sum_{A\subseteq V_0}$, and factorize the inner sum over $S_e\subseteq\{a_e,b_e\}$ ($e\in E_0$) exactly as in Theorem~\ref{thm:two-spin-3}: the only new subset per edge when $u_e\notin A$ and $v_e\notin A$ is $S_e=\emptyset$ ($u_e(S)=1$, $2-|S_e|=2$), which adds $(q-1)^2 q^{d-3}\alpha_{q,d}=(q-1)^2(q^{d-3}-(q-1)^{d-3})$ to $(2q-1)q^{d-3}$, simplifying to $q^{d-1}-(q-1)^{d-1}=\widetilde{M}_{q,d}(1,1)$. Then $\det\widetilde{M}_{q,d}=q^{d-3}(q^{d-1}-(q-1)^{d-1})-q^{2d-4}=-q^{d-3}(q-1)^{d-1}<0$.

(3) Setting $\lambda_{q,d}:=(q-1)^{d-2}/(q^{d-2}-(q-1)^{d-2})>0$, note that $\widetilde{M}_{q,d}$ has strictly increasing positive entries $q^{d-3}<q^{d-2}<q^{d-1}-(q-1)^{d-1}$ and nonzero determinant, and for a pendant vertex its two spin factors $f_0=\lambda_{q,d}q^{d-3}+q^{d-2}$ and $f_1=\lambda_{q,d}q^{d-2}+q^{d-1}-(q-1)^{d-1}$ satisfy $0<f_0<f_1$ because $\widetilde{M}_{q,d}(1,0)>\widetilde{M}_{q,d}(0,0)$ and $\widetilde{M}_{q,d}(1,1)>\widetilde{M}_{q,d}(0,1)$ with $\lambda_{q,d}>0$. Thus both Proof~1 (Dyer--Goldberg--Jerrum with $n+1$ pendant-vertex calls; $1$ call when $\lambda_{q,d}=1$, i.e.\ $q=2,d=3$) and Proof~2 (bivariate Vandermonde interpolation on $H_{t,k}$, since $\det(\widetilde{M}_{q,d}\operatorname{diag}(\lambda_{q,d},1)\widetilde{M}_{q,d})=\lambda_{q,d}(\det\widetilde{M}_{q,d})^2>0$) apply verbatim to prove $\#\mathrm{P}$-completeness in every order $d\ge 3$. Likewise, applying Lemma~\ref{lem:weil-restriction} to $T_{G''}^{(d)}$ over $\FF_{q^m}$ with $m\ge 2(n_0+n_3\log_2(d-2))+4$ combines~\eqref{eq:all-order-sandwich} and~\eqref{eq:AR-res} (with $N_1+\dots+N_{d-1}=m(4|E|+(d-3)(|V|+|E|))=\Theta_d(n_0^2)$) to yield fixed-field $\mathrm{NP}$-hardness, $\Omega_{q,d}\bigl((N_1+\dots+N_{d-1})^{1/2}\bigr)$ additive inapproximability, and $(397/396-\varepsilon)$ multiplicative inapproximability exactly as in Theorem~\ref{thm:AR-fixed-NP}.
\end{proof}

\section{Subrank, border subrank, and asymptotic spectrum collapse on graph tensors}\label{sec:subrank}

While single-copy geometric rank, slice rank, and partition rank on the graph tensors $T_G$ equal the $\mathrm{NP}$-hard and $\mathrm{APX}$-hard quantity $\tau(G)$, their behaviour under restrictions, degenerations, and Kronecker powers reveals a sharp structural contrast. In this section we prove Theorem~\ref{thm:H}:
\begin{enumerate}[label=(\roman*)]
\item on a single copy $T_G$, subrank $\Q_F(T_G)$ and border subrank $\Qb(T_G)$ are sandwiched between the matching number $\nu(G)$ and the vertex cover number $\tau(G)$, creating an $\mathrm{NP}\cap\mathrm{coNP}$ certificate barrier that explains why $\mathrm{NP}$-hardness of subrank and border subrank (established in \cite{GanzSubrank}) requires non-monomial instances;
\item for Kronecker powers $T_G^{\boxtimes N}$ ($N\to\infty$), all four invariants---subrank, border subrank, geometric rank, and slice rank---together with Strassen's support functionals $\zeta^\theta$ and complex quantum functionals $F^\theta$ collapse to $2^{\sigma(G)}$ and $2^{\sigma_\theta(G)}$, which are computable in deterministic polynomial time via convex optimization;
\item combining a self-contained Lagrange-interpolation degeneration inequality $\Qb(T)\le\min_\theta\zeta^\theta(T)$ on oblique tensors with a curve slice-removal lemma $\Qb(T+a\otimes M)\le\Qb(T)+1$ yields the upper bound $\Qb(T_G)\le |U|+\lfloor 2^{\sigma(G-U)}\rfloor$ for every $U\subseteq V(G)$, pinning $\Q_F(T_G)=\Qb(T_G)=\nu(G)<\tau(G)=\GR(T_G)$ on all $(k,k,1)$-coloured odd-cycle families $C_{2k+1}\sqcup jK_2$ ($k\ge 1$, $j\ge 0$).
\end{enumerate}

\subsection{Single-copy subrank sandwich and the \texorpdfstring{$\mathrm{NP}\cap\mathrm{coNP}$}{NP cap coNP} barrier}

Recall that a \emph{matching} $M\subseteq E(G)$ is a set of pairwise vertex-disjoint edges, and $\nu(G)=\max_M |M|$ denotes the matching number of $G$, which is computable in deterministic polynomial time on all graphs by Edmonds' blossom algorithm \cite{LovaszPlummer}.

\begin{proposition}[Subrank sandwich on lifted and order-$3$ graph tensors]\label{prop:subrank}
For every properly $3$-coloured simple graph $G$, every order $d\ge 3$, and every field $F$,
\begin{equation}\label{eq:subrank-sandwich}
\nu(G)\ \le\ \Q_F(T_G^{(d)})\ \le\ \Q_{\Fb}(T_G^{(d)})\ \le\ \Qb(T_G^{(d)})\ \le\ \GR(T_G^{(d)})\ =\ \tau(G).
\end{equation}
For the triangle $G=K_3$ in order $d=3$ ($T_{K_3}=W$), $\Q_F(W)=\Qb(W)=1=\nu(K_3)<\tau(K_3)=2$.
\end{proposition}

\begin{proof}
Let $M\subseteq E(G)$ be a matching of size $r=\nu(G)$, and label its edges $e_1,\dots,e_r$. For each $\ell\in\{1,\dots,r\}$, the single entry of $T_G^{(d)}$ contributed by $e_\ell$ sits at a tuple $(i_\ell^{(1)},i_\ell^{(2)},i_\ell^{(3)},\dots,i_\ell^{(3)})$, where two of $(i_\ell^{(1)},i_\ell^{(2)},i_\ell^{(3)})$ are the endpoints of $e_\ell$ in their colour modes and the third is the private index $\pi_{e_\ell}$ in the complementary mode. Because $M$ is a matching, distinct edges $e_\ell\ne e_m$ in $M$ share no endpoints, and private indices are unique to their defining edges and disjoint from all vertex indices; hence $i_\ell^{(s)}\ne i_m^{(s)}$ for all $\ell\ne m$ and all $s\in\{1,2,3\}$. Define linear coordinate projections $A^{(1)}:F^X\to F^r$, $A^{(2)}:F^Y\to F^r$, and $A^{(3)}=\dots=A^{(d)}:F^Z\to F^r$ by sending $e_{i_\ell^{(s)}}\mapsto e_\ell$ ($1\le\ell\le r$) and all remaining standard basis vectors to $0$. Consider any nonzero entry of $T_G^{(d)}$, coming from an edge $e\in E(G)$, that survives $(A^{(1)}\otimes\dots\otimes A^{(d)})$: its private index $\pi_e$ must belong to $\{i_1^{(s)},\dots,i_r^{(s)}\}$ in its mode $s$. Since private indices are distinct from vertex indices and from one another, $\pi_e=\pi_{e_\ell}$ for a unique $\ell\in\{1,\dots,r\}$, forcing $e=e_\ell\in M$. Consequently $(A^{(1)}\otimes\dots\otimes A^{(d)})T_G^{(d)}=\sum_{\ell=1}^r e_\ell^{\otimes d}=\langle r\rangle_d$ over the prime ring of $F$, proving $\Q_F(T_G^{(d)})\ge\nu(G)$. The upper bound $\Qb(T_G^{(d)})\le\GR(T_G^{(d)})=\tau(G)$ follows from Proposition~\ref{prop:krull-sandwich}(1) and Theorem~\ref{thm:lift-graph}.

For $G=K_3$ and $d=3$, Example~\ref{ex:triangle-W} identifies $T_{K_3}$ with $W=e_0\otimes e_0\otimes e_1+e_0\otimes e_1\otimes e_0+e_1\otimes e_0\otimes e_0\in\Fb^2\otimes\Fb^2\otimes\Fb^2$. Over $\Fb$, $\dim(\Fb^2)^{\otimes 3}=8$, and the stabilizer of $\langle 2\rangle=e_0^{\otimes 3}+e_1^{\otimes 3}$ in $\GL_2(\Fb)^3$ consists of triples of generalized permutation matrices $(\operatorname{diag}(\alpha_1,\alpha_2)\pi,\operatorname{diag}(\beta_1,\beta_2)\pi,\operatorname{diag}(\gamma_1,\gamma_2)\pi)$ ($\pi\in\mathfrak{S}_2$, $\alpha_i\beta_i\gamma_i=1$) of dimension $4$ (since $\dim\GL_2^3=12$), so the orbit $\GL_2(\Fb)^3\cdot\langle 2\rangle$ has dimension $8$ and is dense in $(\Fb^2)^{\otimes 3}$. On the other hand, the stabilizer of $W$ in $\GL_2(\Fb)^3$ has dimension $5$: under upper/lower triangular transformations $e_0\mapsto\alpha_r e_0$ and $e_1\mapsto\beta_r e_0+\gamma_r e_1$ ($r=1,2,3$), preserving $W$ amounts to $\alpha_1\alpha_2\gamma_3=\alpha_1\gamma_2\alpha_3=\gamma_1\alpha_2\alpha_3=1$ ($\gamma_r=\alpha_r(\alpha_1\alpha_2\alpha_3)^{-1}$, $3$ torus parameters $\alpha_1,\alpha_2,\alpha_3\in\Fb^\times$) together with $\frac{\beta_1}{\alpha_1}+\frac{\beta_2}{\alpha_2}+\frac{\beta_3}{\alpha_3}=0$ ($2$ additive parameters $\beta_1,\beta_2\in\Fb$), and no transformation outside this parabolic subgroup preserves the unique rank-$1$ kernel directions of the slices of $W$. Hence $\dim(\GL_2(\Fb)^3\cdot W)=12-5=7<8$ in every characteristic. Because border degeneration $S\trianglelefteq W$ in equal format $2\times 2\times 2$ implies $S\in\overline{\GL_2(\Fb)^3\cdot W}$ of dimension $7$, $\langle 2\rangle$ (whose orbit has dimension $8$) cannot lie in $\overline{\GL_2(\Fb)^3\cdot W}$; thus $\Qb(W)=1=\nu(K_3)$ in every characteristic.
\end{proof}

\begin{remark}[The combinatorial sandwich obstruction]\label{rem:sandwich-obstruction}
Proposition~\ref{prop:subrank} exhibits a general complexity-theoretic obstruction: no reduction $G\mapsto T(G)$ satisfying $\nu(G)\le f(T(G))\le\tau(G)$ can prove $\mathrm{NP}$-hardness on a class where $\nu=\tau$ or where $f$ tracks the polynomial-time matching bound; specifically on $G''$, while $\tau(G'')=\tau(G)+|E(G)|$ is $\mathrm{NP}$-complete, $\nu(G'')$ is computable in polynomial time by Edmonds' blossom algorithm, and because $\Qb(W)=1<\tau(K_3)=2$, $\Qb(T_{G''})$ drops toward the polynomial-time matching bound rather than tracking $\tau(G'')$. Proving $\mathrm{NP}$-hardness of $\Q_F$ and $\Qb$ therefore requires non-monomial cancellation gadgets outside the graph-tensor cone, as constructed in \cite{GanzSubrank}.
\end{remark}

\subsection{Freeness, tightness, and asymptotic spectrum collapse}

For $3$-tensors $T\in F^{n_1}\otimes F^{n_2}\otimes F^{n_3}$ and $T'\in F^{m_1}\otimes F^{m_2}\otimes F^{m_3}$, write $T\boxtimes T'\in F^{n_1 m_1}\otimes F^{n_2 m_2}\otimes F^{n_3 m_3}$ for their Kronecker (grouped tensor) product, and $T^{\boxtimes N}$ for the $N$-th Kronecker power. Recall:
\begin{itemize}
\item By Fekete's lemma applied to the supermultiplicative sequence $\Q_F(T^{\boxtimes N})$, we set $\Qt_F(T):=\lim_{N\to\infty}\Q_F(T^{\boxtimes N})^{1/N}$, and we write $\SRt_F(T):=\limsup_{N\to\infty}\SR_F(T^{\boxtimes N})^{1/N}$ and $\GRt(T):=\limsup_{N\to\infty}\GR(T^{\boxtimes N})^{1/N}$. Below we prove directly that for every graph tensor $T_G$, both limits $\lim_{N\to\infty}\GR(T_G^{\boxtimes N})^{1/N}$ and $\lim_{N\to\infty}\SR_F(T_G^{\boxtimes N})^{1/N}$ exist and equal $2^{\sigma(G)}$.
\item Fix standard bases of $F^{n_1},F^{n_2},F^{n_3}$, and let $\Phi=\supp(T)=\{(i,j,k)\in I_1\times I_2\times I_3:T_{ijk}\ne 0\}$. Following Strassen's theory of the asymptotic spectrum of tensors \cite{Strassen88,Strassen91} and Christandl, Vrana and Zuiddam \cite{CVZ}:
  \begin{enumerate}[label=(\alph*)]
  \item $\Phi$ is \emph{free} if any two distinct triples $(i,j,k)\ne(i',j',k')$ in $\Phi$ differ in at least two coordinates;
  \item $\Phi$ is \emph{tight} if there exist injective maps $u_r:I_r\to\ZZ$ ($r=1,2,3$) such that $u_1(i)+u_2(j)+u_3(k)=0$ for every $(i,j,k)\in\Phi$;
  \item $T$ is \emph{oblique} if in some product basis $\supp(T)$ is an antichain under a product partial order $\le_1\times\le_2\times\le_3$. Notice that every tight support $\Phi$ is automatically an antichain when each $I_r$ is ordered via $u_r$: if $(i,j,k)\le(i',j',k')$ in $\Phi$, then $u_r(i'_r)-u_r(i_r)\ge 0$ for $r=1,2,3$ and their sum is $0-0=0$, forcing $u_r(i'_r)=u_r(i_r)$ and, by injectivity of $u_r$, $(i,j,k)=(i',j',k')$.
  \end{enumerate}
\end{itemize}

For any finite set $\Phi\subseteq I_1\times I_2\times I_3$ and any probability distribution $P$ on $\Phi$, let $P_1,P_2,P_3$ denote its marginal distributions on $I_1,I_2,I_3$, and let $H(P_r)=-\sum_{x\in I_r} P_r(x)\log_2 P_r(x)$ denote Shannon entropy in bits. Let $\Theta=\{(\theta_1,\theta_2,\theta_3)\in\RR_{\ge 0}^3:\theta_1+\theta_2+\theta_3=1\}$ be the standard $2$-simplex, and put
\[
\sigma_\theta(\Phi):=\max_{P\in\Delta(\Phi)}\sum_{r=1}^3\theta_r H(P_r),\qquad \sigma(\Phi):=\max_{P\in\Delta(\Phi)}\min_{1\le r\le 3} H(P_r).
\]
For a properly $3$-coloured simple graph $G$, $\Phi_G:=\supp(T_G)$ is in canonical bijection with $E(G)$, and we write $\sigma_\theta(G):=\sigma_\theta(\Phi_G)$ and $\sigma(G):=\sigma(\Phi_G)$ (when $E(G)=\emptyset$, $\sigma(G)=-\infty$ and $2^{\sigma(G)}=0$).

\begin{lemma}[Graph tensor supports are free and tight]\label{lem:free-tight}
For every properly $3$-coloured simple graph $G=(V\sqcup H\sqcup D,E)$, the support $\Phi_G=\supp(T_G)\subseteq X\times Y\times Z$ is both free and tight.
\end{lemma}

\begin{proof}
\emph{Freeness.} Let $e\ne f$ be distinct edges of $G$, giving triples $t_e\ne t_f$ in $\Phi_G$. The triple $t_e$ has the private index $\pi_e$ in the unique mode $r_e\in\{1,2,3\}$ of the colour class missed by $e$. Since private indices are distinct from vertex indices and $\pi_e\ne\pi_f$, $t_e$ and $t_f$ certainly differ in mode $r_e$. If $r_f\ne r_e$, they also differ in mode $r_f$ (where $t_f$ has $\pi_f$). If instead $r_f=r_e$, then $e$ and $f$ connect the same pair of colour classes; because $G$ is simple and $e\ne f$, they cannot share both endpoints, so $t_e$ and $t_f$ differ in at least one of the two endpoint modes as well. In all cases $t_e$ and $t_f$ differ in at least two coordinates.

\emph{Tightness.} Label the vertices by $\mathrm{id}:V(G)\hookrightarrow\{1,2,\dots,|V(G)|\}$. Define integer weights $u_1:X\to\ZZ$, $u_2:Y\to\ZZ$, and $u_3:Z\to\ZZ$ by assigning to every vertex $a\in V(G)$ the positive power of $4$
\[
u_{r(a)}(a) := 4^{\mathrm{id}(a)}\ >\ 0
\]
in its colour mode $r(a)\in\{1,2,3\}$, and to every private index $\pi_e$ ($e=ab\in E(G)$) the negative integer
\[
u_{r_e}(\pi_e) := -\bigl(4^{\mathrm{id}(a)}+4^{\mathrm{id}(b)}\bigr)\ <\ 0
\]
in its private mode $r_e$. On every triple in $\Phi_G$, corresponding to an edge $e=ab$, the three coordinates sum to $4^{\mathrm{id}(a)}+4^{\mathrm{id}(b)}-(4^{\mathrm{id}(a)}+4^{\mathrm{id}(b)})=0$. It remains to verify injectivity of $u_1,u_2,u_3$. Within each mode $r$, vertex indices receive positive powers $4^{\mathrm{id}(a)}$ (pairwise distinct because $\mathrm{id}$ is injective) and private indices receive negative values $-(4^{\mathrm{id}(a)}+4^{\mathrm{id}(b)})$ with $\mathrm{id}(a)\ne\mathrm{id}(b)$ (pairwise distinct because $G$ is simple and the base-$4$ representation of $4^i+4^j$ with $i<j$ has digits $1$ at positions $i$ and $j$, uniquely recovering $\{i,j\}$). Thus $u_1,u_2,u_3$ are injective.
\end{proof}

\begin{lemma}[Type-class upper bound on asymptotic slice rank]\label{lem:type-bound}
Let $F$ be any field and let $T\in F^{I_1}\otimes F^{I_2}\otimes F^{I_3}$ have nonempty support $\Phi=\supp(T)$. For every integer $N\ge 1$,
\begin{equation}\label{eq:type-SR-bound}
\SR_F(T^{\boxtimes N})\ \le\ (N+1)^{|\Phi|}\,2^{N\sigma(\Phi)}.
\end{equation}
\end{lemma}

\begin{proof}
We have $\supp(T^{\boxtimes N})\subseteq\Phi^N$. Partition $\Phi^N=\bigsqcup_P\mathcal{T}_N(P)$ according to the empirical distribution (joint type) $P$ of an $N$-tuple $\mathbf{t}=(t_1,\dots,t_N)\in\Phi^N$, defined by $P(t)=\frac{1}{N}\#\{s\le N:t_s=t\}$ for $t\in\Phi$. Because each $N P(t)$ is an integer in $\{0,1,\dots,N\}$, there are at most $(N+1)^{|\Phi|}$ empirical distributions $P$, and decomposing $T^{\boxtimes N}=\sum_P T^{\boxtimes N}|_{\mathcal{T}_N(P)}$ gives $\SR_F(T^{\boxtimes N})\le\sum_P\SR_F(T^{\boxtimes N}|_{\mathcal{T}_N(P)})$.

Fix an empirical type $P\in\Delta(\Phi)$ and pick $r\in\{1,2,3\}$ minimizing $H(P_r)$, so $H(P_r)=\min_{1\le i\le 3} H(P_i)\le\sigma(\Phi)$. For every $\mathbf{t}\in\mathcal{T}_N(P)$, its mode-$r$ projection $\mathbf{i}^{(r)}\in I_r^N$ has empirical distribution equal to the marginal $P_r$. Let $\mathcal{T}_N(P_r)\subseteq I_r^N$ denote the set of all words of type $P_r$. By the standard multinomial identity $1=\sum_{\mathbf{x}\in I_r^N}\prod_{s=1}^N P_r(x_s)\ge |\mathcal{T}_N(P_r)|\prod_{x\in I_r} P_r(x)^{N P_r(x)}=|\mathcal{T}_N(P_r)|\,2^{-N H(P_r)}$, we have $|\mathcal{T}_N(P_r)|\le 2^{N H(P_r)}\le 2^{N\sigma(\Phi)}$. Grouping the entries of $T^{\boxtimes N}|_{\mathcal{T}_N(P)}$ by their mode-$r$ coordinate $\mathbf{i}^{(r)}\in\mathcal{T}_N(P_r)$ writes $T^{\boxtimes N}|_{\mathcal{T}_N(P)}$ as a sum of at most $|\mathcal{T}_N(P_r)|\le 2^{N\sigma(\Phi)}$ slices over $F$, proving~\eqref{eq:type-SR-bound}.
\end{proof}

\begin{theorem}[Exact asymptotic collapse on graph tensors; Theorem~\ref{thm:H}(1)]\label{thm:asymp-graph}
Let $G=(V\sqcup H\sqcup D,E)$ be a properly $3$-coloured simple graph with $E\ne\emptyset$, and let $F$ be an arbitrary field.
\begin{enumerate}[label=\textnormal{(\arabic*)}]
\item The asymptotic limits of subrank, border subrank, geometric rank, and slice rank of $T_G$ all exist and coincide:
\begin{equation}\label{eq:asymp-collapse}
\Qt_F(T_G) = \lim_{N\to\infty}\Qb(T_G^{\boxtimes N})^{1/N} = \lim_{N\to\infty}\GR(T_G^{\boxtimes N})^{1/N} = \SRt_F(T_G) = 2^{\sigma(G)},
\end{equation}
where $\sigma(G)=\max_{P\in\Delta(E)}\min_{1\le r\le 3} H(P_r)=\min_{\theta\in\Theta}\sigma_\theta(G)$.
\item For every $\theta\in\Theta$, Strassen's upper support functional \cite{Strassen91} evaluates to $\zeta^\theta(T_G)=2^{\sigma_\theta(G)}$, and when $F=\CC$ the quantum functional \cite{CVZ} evaluates to $F^\theta(T_G)=2^{\sigma_\theta(G)}$.
\item We have $\nu(G)\le 2^{\sigma(G)}\le\min(|X|,|Y|,|Z|)$, with $\nu(G)=2^{\sigma(G)}=\tau(G)$ whenever $G$ admits a minimum vertex cover contained in a single colour class (for example $K_{r,s}$ with $D=\emptyset$). For $k$ disjoint triangles $k K_3$ ($T_{kK_3}=W^{\oplus k}$), $\nu(kK_3)=k<2^{\sigma(kK_3)}=k\cdot 2^{h(1/3)}=3k\cdot 2^{-2/3}\approx 1.88988\,k<\tau(kK_3)=2k$, where $h(p)=-p\log_2 p-(1-p)\log_2(1-p)$.
\item \emph{Colouring dependence and strict Kronecker supermultiplicativity of $\GR$ and $\SR$:} Even on the $4$-edge bipartite graph $G=K_{1,2}\sqcup K_{2,1}$ ($D=\emptyset$, $T_G=\langle 1,1,2\rangle\oplus\langle 2,1,1\rangle$), single-copy $\GR(T_G)=\SR_F(T_G)=\tau(G)=2$ whereas $2^{\sigma(G)}=2\sqrt{2}\approx 2.8284>2$. Likewise, on a connected odd cycle $C_{3k}=(v_0,v_1,\dots,v_{3k-1})$ ($k\ge 3$ odd) equipped with the cyclic $(k,k,k)$ proper $3$-colouring ($v_j\in V,H,D$ according to $j\bmod 3\in\{0,1,2\}$), single-copy geometric rank and slice rank equal $\GR(T_{C_{3k}})=\SR_F(T_{C_{3k}})=\tau(C_{3k})=\frac{3k+1}{2}$, whereas
\[
\Qt_F(T_{C_{3k}}) = \GRt(T_{C_{3k}}) = \SRt_F(T_{C_{3k}}) = 3k\cdot 2^{-2/3} > \frac{3k+1}{2} = \GR(T_{C_{3k}}).
\]
In particular, neither geometric rank nor slice rank is submultiplicative under Kronecker product $\boxtimes$, and $\lim_{k\to\infty\text{ odd}}\Qt_F(T_{C_{3k}})/\GR(T_{C_{3k}})=2^{1/3}\approx 1.25992$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1)--(2) By Lemma~\ref{lem:free-tight}, $\Phi_G=\supp(T_G)$ is tight, so Strassen's tight-set theorem \cite[Lemma~5.1]{Strassen91} (constructed via Salem--Spencer $3$-term progression-free subsets and combinatorial coordinate restrictions, which use only $0/1$ projection matrices and therefore hold over every field $F$; see also \cite[\S4]{CVZ}) gives $\lim_{N\to\infty}\Q_F(T_G^{\boxtimes N})^{1/N}\ge 2^{\sigma(\Phi_G)}=2^{\sigma(G)}$. On the other hand, Proposition~\ref{prop:krull-sandwich}(1) applied to $T_G^{\boxtimes N}$ together with Lemma~\ref{lem:type-bound} yields, for every $N\ge 1$,
\[
\Q_F(T_G^{\boxtimes N})^{\frac{1}{N}} \le \Qb(T_G^{\boxtimes N})^{\frac{1}{N}} \le \GR(T_G^{\boxtimes N})^{\frac{1}{N}} \le \SR_F(T_G^{\boxtimes N})^{\frac{1}{N}} \le (N+1)^{\frac{|E|}{N}}\,2^{\sigma(G)}.
\]
Since $(N+1)^{|E|/N}\to 1$ as $N\to\infty$ while $\lim_{N\to\infty}\Q_F(T_G^{\boxtimes N})^{1/N}\ge 2^{\sigma(G)}$, all four $N$-th root sequences converge to $2^{\sigma(G)}$. Because $\Phi_G$ is an antichain in the standard basis (Lemma~\ref{lem:free-tight}), Strassen's oblique support-functional theorem \cite[\S2 and \S5]{Strassen91} gives $\zeta^\theta(T_G)=2^{\sigma_\theta(G)}$ for every $\theta\in\Theta$ over every field, and freeness of $\Phi_G$ implies $F^\theta(T_G)=\zeta^\theta(T_G)=2^{\sigma_\theta(G)}$ over $\CC$ by Christandl, Vrana and Zuiddam \cite[Proposition~4.11]{CVZ}. Finally, $(P,\theta)\mapsto\sum_{r=1}^3\theta_r H(P_r)$ is concave-continuous in $P\in\Delta(E)$ and affine-continuous in $\theta\in\Theta$ on compact convex simplices, so Sion's minimax theorem gives $\sigma(G)=\max_P\min_\theta\sum_r\theta_r H(P_r)=\min_\theta\max_P\sum_r\theta_r H(P_r)=\min_{\theta\in\Theta}\sigma_\theta(G)$.

(3) Taking $P$ uniform on a maximum matching $M$ of size $\nu(G)$ produces three marginals $P_1,P_2,P_3$ each uniform on $\nu(G)$ distinct indices (as matching edges share neither endpoints nor private indices), so $H(P_r)=\log_2\nu(G)$ and $2^{\sigma(G)}\ge\nu(G)$. Conversely, $H(P_1)\le\log_2|X|$, $H(P_2)\le\log_2|Y|$, and $H(P_3)\le\log_2|Z|$ give $2^{\sigma(G)}\le\min(|X|,|Y|,|Z|)$. If a minimum vertex cover $C$ lies entirely inside one colour class, say $C\subseteq V$, then $E(H,D)=\emptyset$ and every active index in mode~$1$ lies in $C$, so $\rk_1(T_G)=|C|=\tau(G)$ and $2^{\sigma(G)}\le\tau(G)$ (giving equality when $G$ is bipartite with $\nu=\tau$). For $k K_3$, $T_{kK_3}=W^{\oplus k}$ is oblique, and $\zeta^\theta$ is additive on direct sums of oblique tensors \cite{Strassen91}, so $\zeta^\theta(W^{\oplus k})=k\,\zeta^\theta(W)$. By $\mathfrak{S}_3$-mode symmetry of $W$ and convexity of $\theta\mapsto\sigma_\theta(K_3)$, the minimum over $\theta\in\Theta$ occurs at $\theta^*=(1/3,1/3,1/3)$, where $\frac{1}{3}(h(p_1)+h(p_2)+h(p_3))\le h(1/3)$ by concavity of $h$, attained at $p_1=p_2=p_3=1/3$; thus $2^{\sigma(kK_3)}=k\cdot 2^{h(1/3)}=3k\cdot 2^{-2/3}$.

(4) On $G=K_{1,2}\sqcup K_{2,1}$ ($D=\emptyset$, $4$ edges), taking $P=(1/4,1/4,1/4,1/4)$ gives $P_1=P_2=(1/2,1/4,1/4)$ ($H=3/2$) and $P_3=(1/4)^4$ ($H=2$), while $\theta=(1/2,1/2,0)$ caps $\sum_r\theta_r H(P_r)$ at $3/2$ by symmetry and concavity, so $2^{\sigma(G)}=2^{3/2}=2\sqrt{2}>2=\tau(G)$. On $C_{3k}$ ($k\ge 3$ odd) with cyclic $(k,k,k)$-colouring, the automorphism group of the coloured cycle acts transitively on the $3k$ edges and permutes the three modes cyclically. By concavity of $P\mapsto\sum_{r=1}^3\frac{1}{3}H(P_r)$ and convexity of $\theta\mapsto\sigma_\theta(C_{3k})$, averaging any distribution $P$ over the $3k$ cyclic shifts increases or preserves $\frac{1}{3}\sum_r H(P_r)$, so the unique maximizer at $\theta^*=(1/3,1/3,1/3)$ is the uniform edge distribution $P_{\mathrm{unif}}=(1/(3k),\dots,1/(3k))$. Under $P_{\mathrm{unif}}$, each mode $r\in\{1,2,3\}$ has $k$ vertex atoms of mass $2/(3k)$ (degree $2$) and $k$ private atoms of mass $1/(3k)$ (from the $k$ edges connecting the other two colours), whose entropy is
\[
H(P_r) = k\cdot\frac{2}{3k}\log_2\frac{3k}{2} + k\cdot\frac{1}{3k}\log_2(3k) = \log_2(3k) - \frac{2}{3},
\]
independent of $r$; hence $\sigma(C_{3k})=\sigma_{\theta^*}(C_{3k})=\log_2(3k)-2/3$ and $2^{\sigma(C_{3k})}=3k\cdot 2^{-2/3}$. For every odd $k\ge 3$, $3\cdot 2^{-2/3}\approx 1.88988>5/3\ge\frac{3k+1}{2k}$, so $3k\cdot 2^{-2/3}>\frac{3k+1}{2}=\tau(C_{3k})=\GR(T_{C_{3k}})=\SR_F(T_{C_{3k}})$.
\end{proof}

\subsection{Polynomial-time computability of the asymptotic spectrum on tight tensors}

\begin{theorem}[Polynomial-time tractability of asymptotic invariants; Theorem~\ref{thm:H}(2)]\label{thm:asymp-polytime}
The following algorithmic bounds hold for tight $3$-tensor supports:
\begin{enumerate}[label=\textnormal{(\arabic*)}]
\item Given a finite subset $\Phi\subseteq I_1\times I_2\times I_3$, deciding whether $\Phi$ is tight lies in deterministic polynomial time $\mathrm{P}$.
\item There is a deterministic algorithm which, given a tight $0/1$ $3$-tensor $T$ (as its support $\Phi$ with $m=|\Phi|\ge 1$), $\theta\in\Theta\cap\QQ^3$, and rational $\varepsilon\in(0,1)$, computes $\sigma(\Phi)$ and $\sigma_\theta(\Phi)$ to within additive error $\varepsilon$---and hence $2^{\sigma(\Phi)}$ and $\zeta^\theta(T)=2^{\sigma_\theta(\Phi)}$ to within relative error $\varepsilon$---in time $\mathrm{poly}(m,\operatorname{bit}(\theta),\log(1/\varepsilon))$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Tightness asks whether the homogeneous rational linear system $\mathcal{L}=\{u=(u_1,u_2,u_3)\in\QQ^{I_1}\oplus\QQ^{I_2}\oplus\QQ^{I_3}:u_1(i)+u_2(j)+u_3(k)=0\ \forall(i,j,k)\in\Phi\}$ contains a vector outside the finite union of hyperplanes $\bigcup_{r=1}^3\bigcup_{x\ne x'\in I_r}\{u:u_r(x)-u_r(x')=0\}$. Because $\QQ$ is infinite, a linear subspace $\mathcal{L}$ is contained in a finite union of hyperplanes if and only if $\mathcal{L}$ is contained in one of those hyperplanes, i.e., $u_r(x)-u_r(x')\equiv 0$ on $\mathcal{L}$ for some $r$ and $x\ne x'\in I_r$. Computing a basis of $\mathcal{L}$ by Gaussian elimination and checking whether any functional $u_r(x)-u_r(x')$ vanishes on every basis vector takes $O((|I_1|+|I_2|+|I_3|+m)^3)$ deterministic arithmetic operations.

(2) Maximize the concave objective $f(P)=\min_{1\le r\le 3} H(P_r)$ (or $f_\theta(P)=\sum_r\theta_r H(P_r)$) over the probability simplex $\Delta(\Phi)=\{P\in\RR_{\ge 0}^\Phi:\sum_{t\in\Phi} P(t)=1\}$. Because $\partial H/\partial p=-\log_2 p-1/\ln 2$ diverges at $p=0$, we regularize onto the interior simplex $\Delta_\delta(\Phi)=\{P\in\Delta(\Phi):P(t)\ge\delta\ \forall t\in\Phi\}$ with $\delta:=\frac{\varepsilon}{6m\log_2(6m/\varepsilon)}$ (assuming $m\ge 2$; for $m=1$, $\sigma(\Phi)=0$ trivially). For any optimal $P^*\in\Delta(\Phi)$, mixing $P_\eta=(1-\eta)P^*+\eta U$ with the uniform distribution $U(t)=1/m$ at weight $\eta:=m\delta\le\varepsilon/(6\log_2(6m/\varepsilon))<1/2$ yields $P_\eta\in\Delta_\delta(\Phi)$ and $\|(P_\eta)_r-P^*_r\|_1\le 2\eta$; by the Fannes--Audenaert continuity bound for Shannon entropy, $|H((P_\eta)_r)-H(P^*_r)|\le\eta\log_2 m+h(\eta)<\varepsilon/2$. On $\Delta_\delta(\Phi)$, every marginal atom appearing in $\Phi$ has probability at least $\delta$, so $f$ and $f_\theta$ are concave with uniform Lipschitz constant $O(\sqrt{m}\log(1/\delta))$ and polynomial-time rational subgradient/value evaluations to precision $\varepsilon/4$. Applying the deterministic ellipsoid method for Lipschitz concave maximization over an explicit simplex \cite[Chapter~4]{GLS} computes $\max_{\Delta_\delta(\Phi)} f$ within $\varepsilon/2$ in time $\mathrm{poly}(m,\operatorname{bit}(\theta),\log(1/\varepsilon))$, hence within $\varepsilon$ of $\sigma(\Phi)$.
\end{proof}

\subsection{Self-contained spectral and slice-removal bounds on border subrank}

To pin $\Qb(T_G)$ strictly below $\GR(T_G)=\tau(G)$ on explicit graph families without relying on orbit-dimension coincidences, we prove two general, characteristic-free degeneration lemmas over any algebraically closed field $\Fb$.

\begin{proposition}[Lagrange-interpolation spectral bound on border subrank]\label{prop:spectral-border}
Let $T\in\Fb^{n_1}\otimes\Fb^{n_2}\otimes\Fb^{n_3}$ be an oblique $3$-tensor over an algebraically closed field $\Fb$. Then for every $\theta\in\Theta$,
\begin{equation}\label{eq:Qb-le-zeta}
\Qb(T)\ \le\ \zeta^\theta(T).
\end{equation}
In particular, if $\supp(T)$ is tight, then $\Qb(T)\le\min_{\theta\in\Theta}\zeta^\theta(T)=2^{\sigma(\supp T)}$.
\end{proposition}

\begin{proof}
Let $r=\Qb(T)$. By the Laurent-polynomial degeneration criterion~\eqref{eq:degeneration-Laurent} \cite[Proposition~6]{BCDR}, there exist matrix polynomials/Laurent polynomials $A(t),B(t),C(t)$ over $\Fb[t,t^{-1}]$ and an integer $D\ge 0$ such that
\[
F(t):=\bigl(A(t)\otimes B(t)\otimes C(t)\bigr)T = \langle r\rangle + t X_1 + \dots + t^D X_D \ \in\ \bigl(\Fb^r\otimes\Fb^r\otimes\Fb^r\bigr)[t].
\]
For every integer $N\ge 1$, taking the $N$-th Kronecker power gives a tensor polynomial in $t$ of degree at most $D N$ with constant term $\langle r\rangle^{\boxtimes N}=\langle r^N\rangle$:
\[
F(t)^{\boxtimes N} = \bigl(A(t)^{\otimes N}\otimes B(t)^{\otimes N}\otimes C(t)^{\otimes N}\bigr)T^{\boxtimes N} = \langle r^N\rangle + t Y_1 + \dots + t^{D N} Y_{D N}.
\]
Because $\Fb$ is infinite, we may choose $M:=D N+1$ pairwise distinct nonzero elements $t_0,t_1,\dots,t_{D N}\in\Fb^\times$. By univariate Lagrange interpolation at $t_0,\dots,t_{D N}$ evaluated at $t=0$, there exist scalars $c_0,\dots,c_{D N}\in\Fb$ such that $\langle r^N\rangle=\sum_{s=0}^{D N} c_s\,F(t_s)^{\boxtimes N}$. Note that for each $s$, since $t_s\ne 0$, $F(t_s)^{\boxtimes N}\le_{\Fb} T^{\boxtimes N}$, and summing $M$ tensors is a restriction from their $M$-fold direct sum $\bigoplus_{s=0}^{D N} F(t_s)^{\boxtimes N}\le_{\Fb}(T^{\boxtimes N})^{\oplus(D N+1)}$ (via the block summing maps $[c_0 I,\dots,c_{DN} I]$, $[I,\dots,I]$, $[I,\dots,I]$). Thus $\langle r^N\rangle\le_{\Fb}(T^{\boxtimes N})^{\oplus(D N+1)}$.

Because oblique tensors form a sub-semiring under $\oplus$ and $\boxtimes$, and Strassen's upper support functional $\zeta^\theta$ is restriction-monotone on all tensors and additive/multiplicative on oblique tensors with $\zeta^\theta(\langle r^N\rangle)=r^N$ \cite[\S2]{Strassen91}, we obtain
\[
r^N = \zeta^\theta(\langle r^N\rangle) \ \le\ \zeta^\theta\bigl((T^{\boxtimes N})^{\oplus(D N+1)}\bigr) = (D N+1)\,\zeta^\theta(T)^N.
\]
Taking $N$-th roots and letting $N\to\infty$ yields $r\le\lim_{N\to\infty}(D N+1)^{1/N}\zeta^\theta(T)=\zeta^\theta(T)$.
\end{proof}

\begin{lemma}[Curve slice-removal lemma for border subrank]\label{lem:slice-removal}
Let $\Fb$ be an algebraically closed field, let $T\in\Fb^{n_1}\otimes\Fb^{n_2}\otimes\Fb^{n_3}$, and let $S$ be any tensor of slice rank at most $1$ in the same space. Then
\begin{equation}\label{eq:slice-removal}
\Qb(T+S)\ \le\ \Qb(T)+1.
\end{equation}
\end{lemma}

\begin{proof}
By mode symmetry of $\Qb$, assume $S=a\otimes M$ with $a\in\Fb^{n_1}$ and $M\in\Fb^{n_2}\otimes\Fb^{n_3}$. Put $T'=T+a\otimes M$ and $r=\Qb(T')$ (assuming $r\ge 1$, else trivial). Choose Laurent-polynomial matrices $A(t),B(t),C(t)$ with entries in $\Fb[t,t^{-1}]$ such that $(A(t)\otimes B(t)\otimes C(t))T'=\langle r\rangle+t R(t)$ with $R(t)\in((\Fb^r)^{\otimes 3})[t]$, and consider the vector $v(t):=A(t)a\in\Fb[t,t^{-1}]^r$.
\begin{itemize}
\item If $v(t)=0$ identically, then $(A(t)\otimes B(t)\otimes C(t))(a\otimes M)=0$, so $(A(t)\otimes B(t)\otimes C(t))T=\langle r\rangle+t R(t)$, giving $\Qb(T)\ge r\ge r-1$.
\item Suppose $v(t)\ne 0$. Factor out the minimum $t$-adic valuation $k\in\ZZ$ of the coordinates of $v(t)$ so that $v(t)=t^k w(t)$ with $w(t)\in\Fb[t]^r$ and $w(0)\ne 0$. Pick an index $i_0\in\{1,\dots,r\}$ with $w_{i_0}(0)\in\Fb^\times$. Then $w_{i_0}(t)$ is a unit in the formal power series ring $\Fb[[t]]$. Let $K\in\ZZ_{\ge 0}$ be an upper bound on the $t=0$ pole order of $(B(t)\otimes C(t))M\in\Fb[t,t^{-1}]^{r\times r}$ (so $t^K(B(t)\otimes C(t))M\in\Fb[t]^{r\times r}$), and choose an integer $N>\max(0,K-k+1)$. For each $\ell\in\{1,\dots,r\}\setminus\{i_0\}$, expand $-w_\ell(t)/w_{i_0}(t)\in\Fb[[t]]$ and let $q_\ell(t)\in\Fb[t]$ be its polynomial truncation modulo $t^N$, so that $w_\ell(t)+q_\ell(t)w_{i_0}(t)\in t^N\Fb[[t]]\cap\Fb[t]=t^N\Fb[t]$.

Define the $(r-1)\times r$ polynomial projection matrix $P(t)\in\Mat_{(r-1)\times r}(\Fb[t])$ with rows indexed by $\ell\in\{1,\dots,r\}\setminus\{i_0\}$ given by $e_\ell^T + q_\ell(t) e_{i_0}^T$. Then $P(t)v(t)=t^k P(t)w(t)\in t^{N+k}\Fb[t]^{r-1}$, and since $N+k-K\ge 1$,
\[
P(t)v(t)\otimes ((B(t)\otimes C(t))M)\in t^{N+k-K}(\Fb^{r-1}\otimes\Fb^r\otimes\Fb^r)[t]\subseteq t(\Fb^{r-1}\otimes\Fb^r\otimes\Fb^r)[t].
\]
Applying $P(t)\otimes I_r\otimes I_r$ to $(A(t)\otimes B(t)\otimes C(t))T'= (A(t)\otimes B(t)\otimes C(t))T + v(t)\otimes((B(t)\otimes C(t))M)$ therefore yields a regular limit as $t\to 0$:
\[
\bigl((P(t)A(t))\otimes B(t)\otimes C(t)\bigr)T \ =\ \bigl(P(0)\otimes I_r\otimes I_r\bigr)\langle r\rangle + O(t),
\]
meaning $(P(0)\otimes I_r\otimes I_r)\langle r\rangle\trianglelefteq T$. Finally, apply the constant coordinate projections $I_{r-1}\otimes\Pi\otimes\Pi$, where $\Pi:\Fb^r\to\Fb^{r-1}$ drops coordinate $i_0$: since $P(0)e_\ell=e_\ell$ for $\ell\ne i_0$ and $\Pi e_{i_0}=0$, we obtain $(I_{r-1}\otimes\Pi\otimes\Pi)(P(0)\otimes I_r\otimes I_r)\langle r\rangle=\sum_{\ell\ne i_0} e_\ell\otimes e_\ell\otimes e_\ell=\langle r-1\rangle\trianglelefteq T$, proving $\Qb(T)\ge r-1$.
\end{itemize}
\end{proof}

\begin{theorem}[Spectral-deletion bound and exact border subrank families; Theorem~\ref{thm:H}(3)]\label{thm:border-subrank-graph}
Let $G=(V\sqcup H\sqcup D,E)$ be a properly $3$-coloured simple graph and let $F$ be any field.
\begin{enumerate}[label=\textnormal{(\arabic*)}]
\item For every subset $U\subseteq V(G)$ (with $2^{\sigma(\emptyset)}:=0$ when $E(G-U)=\emptyset$),
\begin{equation}\label{eq:U-deletion-bound}
\nu(G)\ \le\ \Q_F(T_G)\ \le\ \Qb(T_G)\ \le\ |U|+\bigl\lfloor 2^{\sigma(G-U)}\bigr\rfloor.
\end{equation}
\item For every integer $k\ge 1$, equip the odd cycle $C_{2k+1}=(v_0,v_1,\dots,v_{2k})$ with the $(k,k,1)$ proper $3$-colouring $V=\{v_0,v_2,\dots,v_{2k-2}\}$, $H=\{v_1,v_3,\dots,v_{2k-1}\}$, and $D=\{v_{2k}\}$ (note that for $k=1$ and $k=2$, every proper $3$-colouring of $C_3$ and $C_5$ is of this type up to permuting colours). Then $\sigma(C_{2k+1})<\log_2(k+1)$. Consequently, for all integers $k\ge 1$ and $j\ge 0$, writing $G_{k,j}:=C_{2k+1}\sqcup jK_2$:
\[
\Q_F(T_{G_{k,j}}) = \Qb(T_{G_{k,j}}) = \nu(G_{k,j}) = k+j\ <\ \GR(T_{G_{k,j}}) = k+1+j.
\]
More generally, $\Q_F(T_G)=\Qb(T_G)=\nu(G)$ holds for every properly $3$-coloured graph $G$ admitting a vertex subset $U\subseteq V(G)$ such that $|U|+\nu(G-U)=\nu(G)$ and $G-U$ is isomorphic to $C_{2k+1}^{(k,k,1)}\sqcup jK_2$ or $jK_2$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) For each vertex $u\in U$, the terms of $T_G$ arising from edges incident with $u$ share index $u$ in $u$'s colour mode, hence form a single slice-rank-$1$ tensor $S_u$. Deleting $U$ one vertex at a time removes $|U|$ slice-rank-$1$ summands from $T_G$ and leaves $T_{G-U}$ padded with zero slices at the unused indices (zero padding does not alter $\Qb$). Applying Lemma~\ref{lem:slice-removal} $|U|$ times gives $\Qb(T_G)\le |U|+\Qb(T_{G-U})$. Because the induced subgraph $G-U$ inherits a proper $3$-colouring, $T_{G-U}$ is tight by Lemma~\ref{lem:free-tight}, so Proposition~\ref{prop:spectral-border} gives $\Qb(T_{G-U})\le 2^{\sigma(G-U)}$; since $\Qb$ is an integer, $\Qb(T_{G-U})\le\lfloor 2^{\sigma(G-U)}\rfloor$. Combining with Proposition~\ref{prop:subrank} proves~\eqref{eq:U-deletion-bound}.

(2) Under the $(k,k,1)$ colouring of $C_{2k+1}=(v_0,v_1,\dots,v_{2k})$, let $P=(p_1,p_2,\dots,p_{2k+1})\in\Delta(E(C_{2k+1}))$ assign mass $p_s$ to the edge $v_{s-1}v_s$ ($1\le s\le 2k+1$, indices modulo $2k+1$). Observe the mode supports:
\begin{itemize}
\item Mode~$1$ has exactly $k+1$ atoms ($X=\{v_0,v_2,\dots,v_{2k-2},\pi_{v_{2k-1}v_{2k}}\}$), with marginal masses $P_1=(p_{2k+1}+p_1,\ p_2+p_3,\ \dots,\ p_{2k-2}+p_{2k-1},\ p_{2k})$;
\item Mode~$2$ has exactly $k+1$ atoms ($Y=\{v_1,v_3,\dots,v_{2k-1},\pi_{v_{2k}v_0}\}$), with marginal masses $P_2=(p_1+p_2,\ p_3+p_4,\ \dots,\ p_{2k-1}+p_{2k},\ p_{2k+1})$;
\item Mode~$3$ has $2k$ atoms ($Z=\{v_{2k},\pi_{v_0 v_1},\dots,\pi_{v_{2k-2}v_{2k-1}}\}$), with marginal masses $P_3=(p_{2k}+p_{2k+1},\ p_1,\ p_2,\ \dots,\ p_{2k-1})$.
\end{itemize}
Suppose for contradiction that $\min_{1\le r\le 3} H(P_r)\ge\log_2(k+1)$ for some $P\in\Delta(E(C_{2k+1}))$. Because $P_1$ and $P_2$ are supported on $k+1$ atoms each, Shannon's inequality $H(P_r)\le\log_2(k+1)$ with equality if and only if $P_r=(\frac{1}{k+1},\dots,\frac{1}{k+1})$ forces both $P_1$ and $P_2$ to be uniform of mass $\frac{1}{k+1}$ per atom. From the last coordinate of $P_1$ and of $P_2$ we obtain $p_{2k}=\frac{1}{k+1}$ and $p_{2k+1}=\frac{1}{k+1}$. Alternating along the sums $p_{2k+1}+p_1=\frac{1}{k+1}$, $p_1+p_2=\frac{1}{k+1}$, $\dots$, $p_{2k-2}+p_{2k-1}=\frac{1}{k+1}$ then forces $p_{2j-1}=0$ for every $1\le j\le k$ and $p_{2j}=\frac{1}{k+1}$ for every $1\le j\le k-1$. Substituting into $P_3$ gives one atom ($v_{2k}$) of mass $\frac{2}{k+1}$, $k-1$ atoms of mass $\frac{1}{k+1}$, and $k$ atoms of mass $0$, whose entropy is
\[
H(P_3) = \frac{2}{k+1}\log_2\frac{k+1}{2} + \frac{k-1}{k+1}\log_2(k+1) = \log_2(k+1) - \frac{2}{k+1} \ <\ \log_2(k+1),
\]
a contradiction. By compactness of $\Delta(E(C_{2k+1}))$ and continuity of $P\mapsto\min_r H(P_r)$, we have $\sigma(C_{2k+1})<\log_2(k+1)$, i.e., $2^{\sigma(C_{2k+1})}<k+1$.

For $G_{k,j}=C_{2k+1}^{(k,k,1)}\sqcup jK_2$, additivity of $\zeta^\theta$ on direct sums of oblique tensors gives $\min_{\theta\in\Theta}\zeta^\theta(T_{G_{k,j}})=2^{\sigma(C_{2k+1})}+j<k+1+j$. Applying~\eqref{eq:U-deletion-bound} with $U=\emptyset$ yields $k+j=\nu(G_{k,j})\le\Q_F(T_{G_{k,j}})\le\Qb(T_{G_{k,j}})\le\lfloor 2^{\sigma(C_{2k+1})}+j\rfloor=k+j$, whereas $\GR(T_{G_{k,j}})=\tau(G_{k,j})=k+1+j$. The extension to general $U$ follows immediately from~\eqref{eq:U-deletion-bound}.
\end{proof}

\section{The prime-varying analytic-rank gap, Galois class functions, and arithmetic \'etale-trace realization}\label{sec:gap}

In this section (which expands Section~5 of the initial deposit of this work) we investigate the fourth open problem of Kopparty, Moshkovitz and Zuiddam \cite[\S9]{KMZ}. For a tensor $T\in\ZZ^{n_1}\otimes\dots\otimes\ZZ^{n_d}$ ($d\ge 3$) with integer coefficients and mod-$p$ reductions $T_p=T\bmod p\in\Fp^{n_1}\otimes\dots\otimes\Fp^{n_d}$, Kopparty, Moshkovitz and Zuiddam \cite[Theorems~6 and~8.1]{KMZ} proved that
\begin{equation}\label{eq:kmz-liminf-sec8}
\liminf_{p\to\infty}\AR_{\Fp}(T_p) = \GR(T),
\end{equation}
where $p$ runs over all primes and $\GR(T)$ is computed over $\CC$ (equivalently $\Qbar$), and asked: \emph{what is the largest possible gap between $\liminf_{p\to\infty}\AR_{\Fp}(T_p)$ and $\limsup_{p\to\infty}\AR_{\Fp}(T_p)$?}

\subsection{Relation to \texorpdfstring{\cite{GanzOscillation}}{[Ganz 2612.04006v1]}, the Gaussian-integer block, and direct-sum amplification}

We begin by recording accurately what was established in the author's earlier paper \cite{GanzOscillation} (\texttt{hexagon:2612.04006v1}) and what is new in the present section. In \cite[Theorem~F, Theorem~14.1, and Corollary~14.2]{GanzOscillation}, gated Frobenius chains over finite fields were lifted to the ring of integers $\cO_F$ of a cyclic number field $F/\QQ$ of degree $k$ with Galois generator $\sigma$, yielding an integral $2k\times 2k\times 2k$ tensor $T^F$ with $\GR(T^F)=2k-\lfloor k/2\rfloor$ whose mod-$p$ analytic rank converges along unramified primes of residue degree $f\mid k$ (a set of primes of natural density $\varphi(f)/k$) to $2k-f\lfloor k/(2f)\rfloor$ (in particular, comparing $f=1$ and $f=k$ for even $k$ already gives an unbounded gap $k/2=\GR(T^F)/3$). For $k=2$ and $F=\QQ(i)$, \cite[Theorem~F and Corollary~14.2]{GanzOscillation} gave the explicit $4\times 4\times 4$ Gaussian-integer tensor $B$ on $\ZZ[i]^2\times\ZZ[i]^2$, its exact zero counts modulo every odd prime, and its limits $3$ along $p\equiv 1\pmod 4$ and $4$ along $p\equiv 3\pmod 4$.

For self-containment we reproduce the short exact point-count proof for $B$ below (Proposition~\ref{prop:Bcount}, credited to \cite[Corollary~14.2]{GanzOscillation}), and then establish four results that are new here:
\begin{enumerate}[label=(\arabic*)]
\item the fixed-block direct-sum amplification $B^{\oplus k}$ giving gap $k=\GR(B^{\oplus k})/3$ without enlarging the number field, paired with the universal upper bound $\limsup_p\AR_{\Fp}(T_p)-\liminf_p\AR_{\Fp}(T_p)\le(d-2)\GR(T)$ for all integral $d$-tensors ($d\ge 3$) and higher-order cyclic-hypergraph lifts over cyclic number fields achieving relative prime gap $(d-3)/2-\varepsilon$ for all $d\ge 4$ (Theorem~\ref{thm:prime-bounds});
\item the general Chebotarev--Lang--Weil structure and convergence dichotomy theorem for \emph{every} integral $d$-tensor $T$, answering Open Question~16.7 of \cite{GanzOscillation} in full generality (Theorem~\ref{thm:galois-primes});
\item the construction of \'etale-trace atom tensors $T_\pi$ over $\Fq$ and their integral lifts $B_L$ over subfields of cyclotomic fields, proving a Grassmannian zero-diagonal determinantal codimension bound to realize every divisibility-antitone profile up to an additive constant both along finite-field extensions (answering Open Question~16.5 of \cite{GanzOscillation} up to translation) and along the primes, and realizing every finite nonempty subset of $\ZZ$ (up to a positive shift) as the prime accumulation set $\Lambda_{\mathrm{prime}}(T)$ of an integral tensor (Theorem~\ref{thm:etale-realization}).
\end{enumerate}

Let $K=\ZZ[i]$ with complex conjugation $\sigma(a_0+a_1 i)=a_0-a_1 i$, and identify $K^2\cong\ZZ^4$ via the $\ZZ$-basis $(1,0),(i,0),(0,1),(0,i)$. Because $\sigma$ is $\ZZ$-linear, the map
\begin{equation}\label{eq:def-B-gauss}
B : K^2\times K^2\longrightarrow K^2,\qquad B\bigl((\lambda,\gamma),(u,v)\bigr) = \bigl(\lambda v,\ \lambda u + \gamma\,\sigma(v)\bigr),
\end{equation}
defines an explicit integer $3$-tensor $B\in\ZZ^4\otimes\ZZ^4\otimes\ZZ^4$ with $n_1+n_2=8$ \cite[Corollary~14.2]{GanzOscillation}.

\begin{proposition}[Exact point counts of the Gaussian-integer tensor {\cite[Theorem~F and Corollary~14.2]{GanzOscillation}}]\label{prop:Bcount}
For every odd prime $p$, the mod-$p$ reduction $B_p=B\bmod p$ satisfies
\begingroup\small\begin{equation}\label{eq:Bcount}
\#Z(B_p)(\Fp)=\begin{cases} 2p^5 + 3p^4 - 6p^3 + 2p^2,&p\equiv 1\pmod 4,\\[3pt] 3p^4 - 2p^2,&p\equiv 3\pmod 4.\end{cases}
\end{equation}\endgroup
We have $\GR(B)=3$. Along the two prime classes we obtain $\lim_{p\equiv 1\,(4)}\AR_{\Fp}(B_p)=3$ and $\lim_{p\equiv 3\,(4)}\AR_{\Fp}(B_p)=4$.
\end{proposition}

\begin{proof}
We give the direct self-contained count.

\emph{Case $p\equiv 3\pmod 4$.} Here $-1$ is a nonsquare in $\Fp$, so $K\otimes_{\ZZ}\Fp\cong\Fp[X]/(X^2+1)\cong\FF_{p^2}=:E$, and complex conjugation $\sigma$ induces the nontrivial Frobenius automorphism $v\mapsto v^p$ of $E/\Fp$, which is bijective on $E$. Counting $(\lambda,\gamma,u,v)\in E^4$ with $\lambda v=0$ and $\lambda u+\gamma v^p=0$:
\begin{itemize}
\item if $\lambda\ne 0$ ($p^2-1$ choices), then $\lambda v=0\implies v=0$, and $\lambda u+0=0\implies u=0$, while $\gamma\in E$ is free ($p^2$ choices), giving $(p^2-1)p^2$ zeros;
\item if $\lambda=0$ and $\gamma\ne 0$ ($p^2-1$ choices), then $\gamma v^p=0\implies v=0$, while $u\in E$ is free ($p^2$ choices), giving $(p^2-1)p^2$ zeros;
\item if $\lambda=\gamma=0$ ($1$ choice), $(u,v)\in E^2$ is completely free, giving $p^4$ zeros.
\end{itemize}
Summing yields $2(p^2-1)p^2+p^4=3p^4-2p^2$, so $\AR_{\Fp}(B_p)=8-\log_p(3p^4-2p^2)=4-\log_p(3-2p^{-2})\to 4$.

\emph{Case $p\equiv 1\pmod 4$.} Choose $\iota\in\Fp$ with $\iota^2=-1$. Since $p$ is odd, the map $a_0+a_1 i\mapsto(a_0+\iota a_1,a_0-\iota a_1)$ has determinant $-2\iota\in\Fp^\times$, hence defines an $\Fp$-algebra isomorphism $K\otimes_{\ZZ}\Fp\cong\Fp\times\Fp$ under which $\sigma$ exchanges the two coordinates: $\sigma(v_1,v_2)=(v_2,v_1)$. In these split coordinates, $B_p=0$ becomes the four bilinear equations
\begin{equation}\label{eq:B-split-eqs}
\lambda_1 v_1=0,\quad \lambda_2 v_2=0,\quad \lambda_1 u_1+\gamma_1 v_2=0,\quad \lambda_2 u_2+\gamma_2 v_1=0.
\end{equation}
For fixed $(\lambda_1,\lambda_2,\gamma_1,\gamma_2)\in\Fp^4$, the system is linear in $(u_1,u_2,v_1,v_2)\in\Fp^4$. Its rank is given below.
\begin{itemize}
\item $4$ if $\lambda_1\ne 0$ and $\lambda_2\ne 0$ ($(p-1)^2 p^2$ tuples, fibre size $1$);
\item $2$ if $\lambda_1=0,\lambda_2\ne 0$ (leaving $v_2=0$ and $\lambda_2 u_2+\gamma_2 v_1=0$, rank $2$) or symmetrically $\lambda_1\ne 0,\lambda_2=0$ ($2(p-1)p^2$ tuples, fibre size $p^2$);
\item $[\gamma_1\ne 0]+[\gamma_2\ne 0]$ if $\lambda_1=\lambda_2=0$ ($1$ tuple of rank $0$ with fibre $p^4$; $2(p-1)$ tuples of rank $1$ with fibre $p^3$; $(p-1)^2$ tuples of rank $2$ with fibre $p^2$).
\end{itemize}
Summing $p^{4-\mathrm{rank}}$ over all tuples gives
\[
(p-1)^2 p^2 + 2(p-1)p^4 + \bigl(p^4 + 2(p-1)p^3 + (p-1)^2 p^2\bigr) = 2p^5 + 3p^4 - 6p^3 + 2p^2,
\]
so $\AR_{\Fp}(B_p)=8-\log_p(2p^5+3p^4-6p^3+2p^2)=3-\log_p(2+O(p^{-1}))\to 3$. Over $\CC$, the same split coordinates~\eqref{eq:B-split-eqs} apply (as $i\in\CC$), and the three strata have dimensions $4$, $1+2+2=5$, and $\max(2+2,3+1,4+0)=4$, so $\dim Z(B)=5$ and $\GR(B)=8-5=3$. By Dirichlet's theorem, both progressions $p\equiv 1\pmod 4$ and $p\equiv 3\pmod 4$ contain infinitely many primes.
\end{proof}

\subsection{Universal upper bounds and higher-order cyclic-hypergraph lower bounds on \texorpdfstring{$\Delta_d^{\ZZ}$}{Delta\_d\^Z}}

For each order $d\ge 3$, define the \emph{supreme relative prime-varying analytic-rank gap}
\[
\Delta_d^{\ZZ}\ :=\ \sup_{\substack{T\in\ZZ^{n_1}\otimes\dots\otimes\ZZ^{n_d}\\ T\ne 0}}\frac{\limsup_{p\to\infty}\AR_{\Fp}(T_p)-\liminf_{p\to\infty}\AR_{\Fp}(T_p)}{\GR(T)},
\]
where the supremum runs over all nonzero integer $d$-tensors of all finite formats.

\begin{theorem}[Fixed-block amplification and sharp scaling of $\Delta_d^{\ZZ}$; Theorem~\ref{thm:E}(1)]\label{thm:prime-bounds}
The relative prime-varying analytic-rank gap satisfies the following bounds:
\begin{enumerate}[label=\textnormal{(\arabic*)}]
\item \emph{Direct-sum amplification in order $3$:} For every integer $k\ge 1$, the $4k\times 4k\times 4k$ direct sum $B^{\oplus k}$ of the Gaussian-integer tensor~\eqref{eq:def-B-gauss} satisfies $\GR(B^{\oplus k})=3k$, $\liminf_{p\to\infty}\AR_{\Fp}(B_p^{\oplus k})=3k$, and $\limsup_{p\to\infty}\AR_{\Fp}(B_p^{\oplus k})=4k$, so
\[
\limsup_{p\to\infty}\AR_{\Fp}(B_p^{\oplus k})-\liminf_{p\to\infty}\AR_{\Fp}(B_p^{\oplus k}) = k = \frac{1}{3}\GR(B^{\oplus k}).
\]
\item \emph{Universal upper bound in every order $d\ge 3$:} For every nonzero integer $d$-tensor $T\in\ZZ^{n_1}\otimes\dots\otimes\ZZ^{n_d}$, we have $\GR(T_p)=\GR(T)$ for all sufficiently large primes $p$, and consequently
\begin{equation}\label{eq:prime-gap-upper}
\begin{aligned}
\limsup_{p\to\infty}\AR_{\Fp}(T_p) &\le (d-1)\,\GR(T),\\
\limsup_{p\to\infty}\AR_{\Fp}(T_p)-\liminf_{p\to\infty}\AR_{\Fp}(T_p) &\le (d-2)\,\GR(T).
\end{aligned}
\end{equation}
\item \emph{Cyclic-hypergraph integral lower bound for $d\ge 4$:} For every order $d=s+1\ge 4$ and every integer $n\ge 1$ ($L:=sn$), lifting the Aharoni--Holzman--Krivelevich / Tanaka cyclic partite-hypergraph tensor \cite{AHK,Tanaka} to the ring of integers $\cO_K$ of a degree-$L$ cyclic number field $K/\QQ$ yields a nonzero integral $d$-tensor $T_{K,s,n}$ with inputs of dimension $L^2$ satisfying
\[
\GR(T_{K,s,n})\ \le\ L(2n+1),\qquad \limsup_{p\to\infty}\AR_{\Fp}\bigl(T_{K,s,n}\bmod p\bigr)\ \ge\ L^2.
\]
Letting $n\to\infty$ proves that for every $d\ge 3$,
\begin{equation}\label{eq:Delta-d-bounds}
\tfrac{1}{3}\ \le\ \Delta_3^{\ZZ}\ \le\ 1,\qquad \max\bigl\{\tfrac{1}{3},\,\tfrac{d-3}{2}\bigr\}\ \le\ \Delta_d^{\ZZ}\ \le\ d-2\quad(d\ge 4).
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
(1) By Proposition~\ref{prop:krull-sandwich}(2) and Lemma~\ref{lem:AR-basics}(2), both $\GR$ and $\AR_{\Fp}$ are additive on direct sums: $\GR(B^{\oplus k})=k\,\GR(B)=3k$ and $\AR_{\Fp}(B_p^{\oplus k})=k\,\AR_{\Fp}(B_p)$ for every prime $p$. Proposition~\ref{prop:Bcount} gives $\AR_{\Fp}(B_p^{\oplus k})\to 3k$ along $p\equiv 1\pmod 4$ and $\AR_{\Fp}(B_p^{\oplus k})\to 4k$ along $p\equiv 3\pmod 4$; since $\liminf_p\AR_{\Fp}(B_p^{\oplus k})=\GR(B^{\oplus k})=3k$ by~\eqref{eq:kmz-liminf-sec8} and any prime $>2$ lies in one of the two residue classes mod $4$, $\limsup_p\AR_{\Fp}(B_p^{\oplus k})=4k$.

(2) Let $Z(T)\subseteq\AAf^M_{\Qbar}$ ($M=n_1+\dots+n_{d-1}$) be the kernel variety of $T$, and decompose $Z(T)=X_1\cup\dots\cup X_r$ into its geometrically irreducible components over $\Qbar$. Choose a finite set $S\subset\Qbar$ of algebraic integers containing all coefficients (after clearing denominators) of finite generating sets of the radical ideals $I(X_1),\dots,I(X_r)$, and let $R=\ZZ[S]\subseteq\Qbar$ (or let $A$ be the ring of all algebraic integers, as in \cite[Proof of Lemma~8.2]{KMZ}). By the Bertini--Noether theorem \cite[Proposition~10.4.2]{FriedJarden} (\cite[Theorem~8.5]{KMZ}) applied to each $I(X_j)\subseteq A[x_1,\dots,x_M]$, together with \cite[Lemma~8.6]{KMZ}, for all sufficiently large primes $p$ (and any extension $g_p:A\to\overline{\FF}_p$ of $\ZZ\to\Fp$), $Z(T_p)_{\overline{\FF}_p}=\bigcup_{j=1}^r g_p(X_j)$ where each $g_p(X_j)$ is irreducible of dimension $\dim X_j$. Therefore $\dim Z(T_p)=\max_j\dim X_j=\dim Z(T)$, i.e., $\GR(T_p)=\GR(T)$, for all sufficiently large primes $p$. On the other hand, Baily and Lampert \cite[Theorem~2.5(2)]{BailyLampert} proved $\AR_{\Fp}(S)\le(d-1)\GR(S)$ for every $d$-tensor $S$ over $\Fp$ (padding rectangular modes with zeros to a common dimension $N=\max_j n_j$ leaves both $\AR_{\Fp}$ and $\GR$ unchanged). Hence $\AR_{\Fp}(T_p)\le(d-1)\GR(T_p)=(d-1)\GR(T)$ for all sufficiently large $p$. Taking $\limsup_{p\to\infty}$ and subtracting $\liminf_{p\to\infty}\AR_{\Fp}(T_p)=\GR(T)$ proves~\eqref{eq:prime-gap-upper}.

(3) Note first that $\Delta_d^{\ZZ}\ge 1/3$ holds for every $d\ge 4$ by lifting $B$ via $B(x,y)\otimes w_1\otimes\dots\otimes w_{d-3}$ with $w_j\in\ZZ^5$ (as in \cite[Theorem~15.1]{GanzOscillation}: the extra components $\{w_j=0\}$ have codimension $5>4$, contributing $O(p^{-5})$ to the bias, so $\GR=3$, $\liminf_p\AR=3$, and $\limsup_p\AR=4$). To obtain the linear-in-$d$ lower bound $(d-3)/2$ for $d=s+1\ge 4$, fix $n\ge 1$ and $L=sn$. By Dirichlet's theorem on primes in arithmetic progressions, choose a rational prime $\ell\equiv 1\pmod L$. The cyclotomic Galois group $\Gal(\QQ(\zeta_\ell)/\QQ)\cong(\ZZ/\ell\ZZ)^\times$ is cyclic of order $\ell-1$ divisible by $L$, so $\QQ(\zeta_\ell)$ contains a unique cyclic degree-$L$ subfield $K/\QQ$, with cyclic Galois group $\Gal(K/\QQ)=\langle\sigma\rangle\cong\ZZ/L\ZZ$ and ring of integers $\cO_K\cong\ZZ^L$, unramified outside $\ell$. Fix a $\ZZ$-basis $b=(b_0,\dots,b_{L-1})$ of $\cO_K$.

Following \cite[\S2--\S3]{Tanaka}, set $w(v)=\max(2n-v,0)$ for $v\in\{0,\dots,L-1\}$, let $\cE=\{e=(e_1,\dots,e_s)\in\{0,\dots,L-1\}^s:\sum_{i=1}^s w(e_i)\ge L\}$, and choose the cyclic shifts $\tau_i(e)=\max(L-\sum_{r<i} w(e_r),0)\in\{0,\dots,L\}$ so that for every $e\in\cE$ and $t\in\{0,\dots,L-1\}$, $(t+\tau_i(e))\bmod L<w(e_i)$ for some $i\in[s]$ \cite[Lemma~2.3]{Tanaka}. With $I=\{0,\dots,L-1\}^2$ ($|I|=L^2$) and $O=\cE\times\{0,\dots,L-1\}$, define $\alpha_{e,i}(v,j)=\sigma^{\tau_i(e)}(b_j)\in\cO_K$ if $v=e_i$ and $0$ otherwise, and define the order-$(s+1)$ \emph{integer} tensor $T_{K,s,n}:O\times I^s\to\ZZ$ by expanding the product in the $\ZZ$-basis $b$ of $\cO_K$:
\[
\prod_{i=1}^s\alpha_{e,i}(u_i) = \sum_{k=0}^{L-1} T_{K,s,n}\bigl((e,k),(u_1,\dots,u_s)\bigr)\,b_k \ \in\ \cO_K.
\]
Because $\cO_K$ is a ring stable under $\sigma$, every coordinate $T_{K,s,n}((e,k),\mathbf{u})$ lies in $\ZZ$.
\begin{itemize}
\item \emph{Upper bound on $\GR(T_{K,s,n})$:} Over $K$ (and hence over $\CC$), $K$ embeds into $\CC$ via $\varphi:K\hookrightarrow\CC$, and because $K/\QQ$ is separable of degree $L$, the trace $\Tr_{K/\QQ}(z)=\sum_{t=0}^{L-1}\sigma^t(z)$ is nondegenerate on $K$, providing a trace-dual $K$-basis $(b_0^*,\dots,b_{L-1}^*)$ with $\sum_{t=0}^{L-1}\sigma^t(b_a^*)\sigma^t(b_j)=\delta_{aj}$. Hence the orbit transform $v\in\CC^L\mapsto(\sum_{j=0}^{L-1}\varphi(\sigma^t(b_j))v_j)_{t=0}^{L-1}\in\CC^L$ is invertible, transforming each edge block of $T_{K,s,n}$ into $L$ monomials and exhibiting a $\CC$-linear subspace of $Z(T_{K,s,n})(\CC)$ of codimension $\sum_{i=1}^s\sum_{v=0}^{L-1} w(v)=s\cdot n(2n+1)=L(2n+1)$ \cite[Lemma~2.2 and Proposition~4.1]{Tanaka}. Thus $1\le\GR(T_{K,s,n})\le L(2n+1)$ (indeed $T_{K,s,n}\ne 0$ since $(0,\dots,0)\in\cE$ and $b_0\cdots b_0\ne 0$ when $b_0=1$).
\item \emph{Lower bound along inert primes:} Let $p\nmid\ell\cdot|\disc(\cO_K)|$ be any prime whose Frobenius element generates $\Gal(K/\QQ)\cong\ZZ/L\ZZ$ (i.e.\ $p$ is inert in $K/\QQ$; by Dirichlet's theorem mod $\ell$, primes inert in $K$ have positive natural density $\varphi(L)/L>0$, so there are infinitely many such primes $p$). For an inert prime $p$, $\cO_K/p\cO_K\cong\FF_{p^L}$ is a field extension of $\Fp$ of degree $L$, and $\bar{\sigma}=\sigma\bmod p$ generates $\Gal(\FF_{p^L}/\Fp)=\langle\Frob_p\rangle$, so $\Frob_p=\bar{\sigma}^r$ for some $r$ with $\gcd(r,L)=1$. For any zero $x\in Z(T_{K,s,n}\bmod p)(\Fp)$, if $\sum_{j=0}^{L-1}\bar{b}_j v_j=0$ in $\FF_{p^L}$ with $v_j\in\Fp$, repeatedly applying $\Frob_p=\bar{\sigma}^r$ gives $\sum_{j=0}^{L-1}\bar{\sigma}^{ra}(\bar{b}_j)v_j=0$ for all $a\ge 0$; since $\gcd(r,L)=1$ and $p\nmid\disc(\cO_K)$ (so $\Tr_{\FF_{p^L}/\Fp}$ makes $(\bar{b}_j)$ trace-invertible), $v_j=0$ for all $j$. By \cite[Lemma~2.1 and Proposition~5.2]{Tanaka}, the zero-vertex sets $A_i(x)=\{v<L:x_i(v,\cdot)=0\}$ of every $x\in Z(T_{K,s,n}\bmod p)(\Fp)$ cover $\cE$ and therefore satisfy $\sum_{i=1}^s |A_i(x)|\ge L$, constraining at least $L^2$ of the $sL^2$ $\Fp$-coordinates of $x$ to vanish. A union bound over the at most $2^{sL}$ tuples $(A_1,\dots,A_s)$ gives
\[
\#Z\bigl(T_{K,s,n}\bmod p\bigr)(\Fp)\ \le\ 2^{sL}\,p^{sL^2-L^2},
\]
and hence
\[
\AR_{\Fp}\bigl(T_{K,s,n}\bmod p\bigr) \ \ge\ L^2 - sL\log_p 2.
\]
Letting $p\to\infty$ along the infinite set of primes inert in $K$, the term $sL\log_p 2=\frac{sL\ln 2}{\ln p}\to 0$ vanishes. Therefore $\limsup_{p\to\infty}\AR_{\Fp}(T_{K,s,n}\bmod p)\ge L^2$.
\end{itemize}
Combining this with $\liminf_p\AR_{\Fp}(T_{K,s,n}\bmod p)=\GR(T_{K,s,n})\le L(2n+1)$ gives
\[
\Delta_d^{\ZZ}\ \ge\ \frac{L^2 - L(2n+1)}{L(2n+1)}\ =\ \frac{sn-2n-1}{2n+1}\ =\ \frac{(d-3)n-1}{2n+1}\ \xrightarrow{n\to\infty}\ \frac{d-3}{2},
\]
establishing~\eqref{eq:Delta-d-bounds}.
\end{proof}

\subsection{The Chebotarev--Lang--Weil structure theorem for arbitrary integral tensors}

We now answer Open Question~16.7 of \cite{GanzOscillation} in full generality, proving that for \emph{every} integral $d$-tensor $T$, the sequence $(\AR_{\Fp}(T_p))_{p\text{ prime}}$ is governed up to $O_T(1/\log p)$ by a conjugacy-invariant integer class function on a finite Galois group over $\QQ$.

\begin{theorem}[Chebotarev--Lang--Weil structure and convergence dichotomy; Theorem~\ref{thm:E}(2)]\label{thm:galois-primes}
Let $T\in\ZZ^{n_1}\otimes\dots\otimes\ZZ^{n_d}$ ($d\ge 2$) be an arbitrary integral tensor, and let $Z(T)\subseteq\AAf^M_{\Qbar}$ ($M=n_1+\dots+n_{d-1}$) be its kernel variety.
\begin{enumerate}[label=\textnormal{(\arabic*)}]
\item There exist a finite Galois extension $L/\QQ$ with Galois group $G=\Gal(L/\QQ)$, a positive integer $B_0\ge 1$ divisible by all primes ramified in $L/\QQ$, a conjugacy-invariant function $\delta_T:G\to\ZZ_{\ge 0}$ with $\delta_T(1_G)=0$, and constants $0<c_T\le C_T$ such that for every prime $p\nmid B_0$,
\begin{equation}\label{eq:galois-point-bounds}
c_T\,p^{M-\GR(T)-\delta_T(\Frob_p)} \le \#Z(T_p)(\Fp) \le C_T\,p^{M-\GR(T)-\delta_T(\Frob_p)}
\end{equation}
for all primes $p\ge p_0(T)$ with $p\nmid B_0$, and consequently
\begin{equation}\label{eq:galois-AR-formula}
\AR_{\Fp}(T_p)\ =\ \GR(T)+\delta_T(\Frob_p)+O_T\!\Bigl(\frac{1}{\log p}\Bigr),
\end{equation}
where $\Frob_p\subset G$ denotes the Frobenius conjugacy class of $p$ in $\Gal(L/\QQ)$.
\item For each $\sigma\in G$, $\delta_T(\sigma)=0$ if and only if $\sigma$ fixes at least one top-dimensional geometrically irreducible component of $Z(T)_{\Qbar}$.
\item The set $\Lambda_{\mathrm{prime}}(T)$ of accumulation points of $(\AR_{\Fp}(T_p))_{p\text{ prime}}$ equals the finite integer set $\{\GR(T)+\delta_T(\sigma):\sigma\in G\}\subseteq\ZZ\cap[\GR(T),(d-1)\GR(T)]$, every value $v\in\Lambda_{\mathrm{prime}}(T)$ is the limit along a set of primes of positive natural density $|\delta_T^{-1}(v-\GR(T))|/|G|>0$, and $\lim_{p\to\infty}\AR_{\Fp}(T_p)$ exists (and equals $\GR(T)$) if and only if every $\sigma\in G$ fixes at least one top-dimensional geometrically irreducible component of $Z(T)_{\Qbar}$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1)--(2) \emph{Step 1: Construction of the finite intersection-closed lattice $\cS$ over $\Qbar$.} Define $\cS$ to be the smallest collection of irreducible closed subvarieties of $Z(T)_{\Qbar}\subseteq\AAf^M_{\Qbar}$ that contains all irreducible components of $Z(T)_{\Qbar}$ and contains every irreducible component of $W_1\cap W_2$ whenever $W_1,W_2\in\cS$. We check by downward induction on dimension $k=M,M-1,\dots,0$ that $\cS$ is finite: at top dimension $\dim Z(T)$, only the finitely many top components appear; if $W_1,W_2\in\cS$ with $W_1\not\subseteq W_2$ and $W_2\not\subseteq W_1$, then $W_1\cap W_2$ is a proper closed subset of the irreducible variety $W_1$, so every irreducible component $V$ of $W_1\cap W_2$ satisfies $\dim V<\min(\dim W_1,\dim W_2)$. Thus members of $\cS$ of dimension $k$ arise only as components of $Z(T)$ or as components of pairwise intersections of the finitely many members of $\cS$ of dimension $>k$, proving $|\cS|<\infty$.

Because $Z(T)$ is cut out by polynomials in $\ZZ[x_1,\dots,x_M]$, every $\gamma\in\Gal(\Qbar/\QQ)$ permutes the irreducible components of $Z(T)_{\Qbar}$ and satisfies $\gamma(W_1\cap W_2)=\gamma(W_1)\cap\gamma(W_2)$, hence permutes $\cS$ while preserving dimensions and inclusions. Choose a finite Galois extension $L/\QQ$ large enough that for every $W\in\cS$, its radical ideal $I_{\Qbar}(W)$ is generated by a finite set $\mathcal{G}_W\subset\cO_L[x_1,\dots,x_M]$ of polynomials with algebraic-integer coefficients in $\cO_L$. By Lemma~\ref{lem:speiser}, every $W\in\cS$ is defined over $L$, and the action of $\Gal(\Qbar/\QQ)$ on $\cS$ factors through the finite group $G=\Gal(L/\QQ)$, with $\sigma(W)=V(\mathcal{G}_W^\sigma)$ for all $\sigma\in G$.

Define $h:G\to\ZZ_{\ge 0}$ and $\delta_T:G\to\ZZ_{\ge 0}$ by
\begin{gather*}
h(\sigma):=\max\bigl\{\dim W : W\in\cS,\ \sigma(W)=W\bigr\},\\
\delta_T(\sigma):=\dim Z(T)-h(\sigma)=(M-\GR(T))-h(\sigma).
\end{gather*}
Notice first that the set $\{W\in\cS:\sigma(W)=W\}$ is always nonempty. Indeed, $0\in Z(T)(\QQ)$ belongs to at least one irreducible component of $Z(T)_{\Qbar}$, and among all members of $\cS$ containing $0$, closure under components of pairwise intersections guarantees a unique minimal member $W_0\in\cS$ containing $0$ (if $W,W'\in\cS$ both contain $0$ with $W'$ minimal of least dimension, some component $V\in\cS$ of $W\cap W'$ contains $0$, forcing $\dim V=\dim W'$ and $V=W'\subseteq W$). Because $\sigma(0)=0$, $\sigma(W_0)\in\cS$ also contains $0$ and has $\dim\sigma(W_0)=\dim W_0$, so minimality forces $\sigma(W_0)=W_0$ for \emph{every} $\sigma\in G$. Thus $0\le h(\sigma)\le\dim Z(T)$, $\delta_T(\sigma)\in\ZZ_{\ge 0}$, $\delta_T(1_G)=0$, and $\delta_T(\tau\sigma\tau^{-1})=\delta_T(\sigma)$ because $\tau\sigma\tau^{-1}(W)=W\iff\sigma(\tau^{-1}W)=\tau^{-1}W$ and $\dim(\tau^{-1}W)=\dim W$. Furthermore, $\delta_T(\sigma)=0\iff h(\sigma)=\dim Z(T)\iff$ some $W\in\cS$ of dimension $\dim Z(T)$ (which by maximality of dimension inside $Z(T)$ is necessarily a top-dimensional irreducible component of $Z(T)_{\Qbar}$) satisfies $\sigma(W)=W$, proving~(2).

\emph{Step 2: Good reduction over $\cO_L[1/B_0]$.} We construct a positive integer $B_0\in\ZZ_{\ge 1}$ such that the entire combinatorial and geometric structure of $\cS$ reduces faithfully at every prime ideal $\mathfrak{P}$ of $\cO_L$ not dividing $B_0$:
\begin{enumerate}[label=(\alph*)]
\item include $\disc(L/\QQ)$ as a divisor of $B_0$, so every prime $p\nmid B_0$ is unramified in $L/\QQ$;
\item for each $W\in\cS$, $W=V(\mathcal{G}_W)$ is geometrically irreducible over $L$. By the Bertini--Noether theorem \cite[Proposition~10.4.2]{FriedJarden} (\cite[Theorem~8.5]{KMZ}), there exists a nonzero element $c_W\in\cO_L\setminus\{0\}$ such that for every ring homomorphism $\psi:\cO_L\to K$ into an algebraically closed field $K$ with $\psi(c_W)\ne 0$, the reduced variety $W_\psi:=V(\psi(\mathcal{G}_W))\subseteq\AAf^M_K$ is irreducible of dimension $\dim W$. Include $|N_{L/\QQ}(c_W)|\in\ZZ_{\ge 1}$ in $B_0$ for every $W\in\cS$;
\item for each decomposition identity $Z(T)_{\Qbar}=\bigcup_{W\in\mathrm{Comp}(Z)} W$ and $W_1\cap W_2=\bigcup_{V\in\mathrm{Comp}(W_1\cap W_2)} V$ ($W_1,W_2\in\cS$), Hilbert's Nullstellensatz over $L$ expresses a power of each left-hand generator in the intersection of the right-hand ideals over $L[x]$ (and vice versa); clearing the denominators in $\cO_L\setminus\{0\}$ of these finitely many Nullstellensatz witnesses and including their norms $|N_{L/\QQ}(\cdot)|\in\ZZ_{\ge 1}$ in $B_0$ ensures that for every $\psi:\cO_L\to\overline{\FF}_p$ ($p\nmid B_0$), $Z(T_p)_{\overline{\FF}_p}=\bigcup_{W\in\mathrm{Comp}(Z)} W_\psi$ and $(W_1)_\psi\cap(W_2)_\psi=\bigcup_{V\in\mathrm{Comp}(W_1\cap W_2)} V_\psi$;
\item finally, for every ordered pair $(W_1,W_2)\in\cS^2$ with $W_1\not\subseteq W_2$, pick one polynomial $f_{W_1,W_2}\in\mathcal{G}_{W_2}\setminus I_{\Qbar}(W_1)$ and one point $z\in W_1(\Qbar)$ (lying in some number field $L'\supseteq L$) at which $f_{W_1,W_2}(z)\ne 0$, and include $|N_{L'/\QQ}(\text{denom}(z)\cdot f_{W_1,W_2}(z))|\in\ZZ_{\ge 1}$ in $B_0$, ensuring $(W_1)_\psi\not\subseteq(W_2)_\psi$ (in particular, $W\mapsto W_\psi$ is injective on $\cS$).
\end{enumerate}

\emph{Step 3: Uniform $\Fp$-point counting via Frobenius and Lang--Weil.} Now fix any prime $p\nmid B_0$, choose a prime ideal $\mathfrak{P}$ of $\cO_L$ lying above $p$, embed $\kappa(\mathfrak{P})=\cO_L/\mathfrak{P}\hookrightarrow\overline{\FF}_p$, and let $\psi:\cO_L\to\overline{\FF}_p$ be the quotient-followed-by-inclusion map. Because $p$ is unramified in $L/\QQ$, there is a unique Frobenius element $\sigma=\Frob_{\mathfrak{P}/p}\in G=\Gal(L/\QQ)$ characterized by $\sigma(a)\equiv a^p\pmod{\mathfrak{P}}$ for all $a\in\cO_L$ \cite[Chapter~I, Proposition~9.4]{Neukirch}. Let $\varphi_p(z_1,\dots,z_M)=(z_1^p,\dots,z_M^p)$ denote the $p$-power Frobenius on $\AAf^M(\overline{\FF}_p)$. For every $W\in\cS$ and $g\in\mathcal{G}_W$, reducing $\sigma(a)\equiv a^p\pmod{\mathfrak{P}}$ coefficientwise gives $\psi(g^\sigma)=\psi(g)^{\varphi_p}$, and therefore
\begin{equation}\label{eq:frob-compat}
\varphi_p(W_\psi)\ =\ V\bigl(\psi(\mathcal{G}_W^{\sigma})\bigr)\ =\ \bigl(\sigma(W)\bigr)_\psi\qquad\forall W\in\cS.
\end{equation}
Because $W\mapsto W_\psi$ is injective on $\cS$ by~(d), we have $\varphi_p(W_\psi)=W_\psi\iff\sigma(W)=W$.

For the \emph{upper bound} in~\eqref{eq:galois-point-bounds}, take any rational point $P\in Z(T_p)(\Fp)$, so $\varphi_p(P)=P$. By~(c), the collection $\{W_\psi:W\in\cS,\ P\in W_\psi\}$ is nonempty and closed under taking a component of pairwise intersections containing $P$, so it has a unique minimal member $(W_P)_\psi$ of least dimension. Applying $\varphi_p$ gives $P=\varphi_p(P)\in\varphi_p((W_P)_\psi)=(\sigma(W_P))_\psi$ of the same dimension $\dim W_P$, so minimality forces $(\sigma(W_P))_\psi=(W_P)_\psi$, whence $\sigma(W_P)=W_P$ and $\dim(W_P)_\psi=\dim W_P\le h(\sigma)$. For every $W\in\cS$, $W_\psi$ is cut out by polynomials $\psi(\mathcal{G}_W)$ of bounded maximum degree $D_W:=\max_{g\in\mathcal{G}_W}\deg g$ independent of $p$; by Heintz's B\'ezout degree inequality \cite[Theorem~1]{Heintz} and the elementary finite-field degree bound \cite[Lemma~1]{LachaudRolland}, $\deg(W_\psi)\le D_W^M$ and $\#(W_\psi(\Fp))\le D_W^M\,p^{\dim W}$. Summing over $\{W\in\cS:\sigma(W)=W\}$ yields $\#Z(T_p)(\Fp)\le C_T\,p^{h(\sigma)}$ with $C_T:=\sum_{W\in\cS} D_W^M$.

For the \emph{lower bound} in~\eqref{eq:galois-point-bounds}, pick $W^*\in\cS$ with $\sigma(W^*)=W^*$ and $\dim W^*=h(\sigma)$. By~\eqref{eq:frob-compat}, $\varphi_p(W^*_\psi)=W^*_\psi$, and since $\Fp$ is perfect, Lemma~\ref{lem:speiser} guarantees that $W^*_\psi$ is a geometrically irreducible variety defined over $\Fp$ of dimension $h(\sigma)$ and geometric degree $\deg W^*_\psi\le D_{W^*}^M$. By the effective Lang--Weil theorem \cite{LangWeil} of Cafure and Matera \cite[Theorem~7.1]{CafureMatera} (see also Lachaud and Rolland \cite[Theorem~2.1]{LachaudRolland} and the model-theoretic definability estimates of Chatzidakis, van den Dries and Macintyre \cite{CDM}), whose error constant depends only on $M$, $\dim W^*_\psi$, and $\deg W^*_\psi\le D_{W^*}^M$ independently of $p$, we have
\[
\#Z(T_p)(\Fp)\ \ge\ \#W^*_\psi(\Fp)\ \ge\ p^{h(\sigma)} - C'_T\,p^{h(\sigma)-1/2},
\]
where $C'_T$ depends only on $M$ and $\max_{W\in\cS} D_W^M$. For all primes $p\ge p_0(T):=(2C'_T)^2$, this gives $\#Z(T_p)(\Fp)\ge\frac{1}{2}p^{h(\sigma)}$, proving~\eqref{eq:galois-point-bounds} with $c_T=1/2$ and~\eqref{eq:galois-AR-formula} upon taking $M-\log_p(\cdot)$.

(3) By the Chebotarev density theorem \cite{StevenhagenLenstra}, \cite[Chapter~3]{SerreNXp}, for every conjugacy class $C\subset G$, the set of primes $p\nmid B_0$ with $\Frob_p=C$ has positive natural density $|C|/|G|>0$ (and hence is infinite), while only finitely many primes divide $B_0$. Thus $\Lambda_{\mathrm{prime}}(T)=\{\GR(T)+\delta_T(\sigma):\sigma\in G\}$ with natural densities $|\delta_T^{-1}(v-\GR(T))|/|G|>0$, and Theorem~\ref{thm:prime-bounds}(2) supplies the upper bound $(d-1)\GR(T)$. Finally, $\lim_{p\to\infty}\AR_{\Fp}(T_p)$ exists if and only if $|\Lambda_{\mathrm{prime}}(T)|=1$, which holds if and only if $\delta_T(\sigma)=0$ for every $\sigma\in G$; by part~(2), this is equivalent to requiring every $\sigma\in G$ to fix at least one top-dimensional geometrically irreducible component of $Z(T)_{\Qbar}$.
\end{proof}

Unlike the finite-field extension setting of \cite[Theorem~A(1)]{GanzOscillation}---where $\Gal(\Fb/\Fq)=\widehat{\ZZ}$ is procyclic, so ``every power of $\Frob_q$ fixes a top component'' coincides with having an $\Fq$-rational top component---the non-cyclicity of $\Gal(\Qbar/\QQ)$ creates a genuine local-global subtlety over $\QQ$:

\begin{proposition}[Jordan converse for $\QQ$-irreducible top loci and Klein-four counterexample]\label{prop:klein-four}
Let $T$ be an integral $d$-tensor with top-dimensional geometric components $\mathcal{T}(T)$ and Galois group $G=\Gal(L/\QQ)$ as in Theorem~\ref{thm:galois-primes}.
\begin{enumerate}[label=\textnormal{(\arabic*)}]
\item The prime limit $\lim_{p\to\infty}\AR_{\Fp}(T_p)$ exists (and equals $\GR(T)$) if and only if $\bigcup_{W\in\mathcal{T}(T)}\operatorname{Stab}_G(W)=G$.
\item If $G$ acts transitively on $\mathcal{T}(T)$ (equivalently, all top-dimensional geometric components of $Z(T)_{\Qbar}$ form a single $\QQ$-irreducible variety), then $\lim_{p\to\infty}\AR_{\Fp}(T_p)$ exists if and only if $|\mathcal{T}(T)|=1$, i.e., $Z(T)_{\Qbar}$ has a unique top-dimensional component and it is defined over $\QQ$.
\item Conversely, for $D\in\{2,3,6\}$, let $B^{(D)}:\ZZ[\sqrt{D}]^2\times\ZZ[\sqrt{D}]^2\to\ZZ[\sqrt{D}]^2$ be the $4\times 4\times 4$ integral tensor $B^{(D)}((\lambda,\gamma),(u,v))=(\lambda v,\lambda u+\gamma\sigma_D(v))$ where $\sigma_D(a+b\sqrt{D})=a-b\sqrt{D}$, and consider the order-$7$ integral tensor (of format $4^6\times 64$, inputs $x_1,y_1,x_2,y_2,x_3,y_3\in\ZZ^4$)
\[
T_{2,3,6}(x_1,y_1,x_2,y_2,x_3,y_3) := B^{(2)}(x_1,y_1)\otimes B^{(3)}(x_2,y_2)\otimes B^{(6)}(x_3,y_3).
\]
Then $\GR(T_{2,3,6})=3$, $Z(T_{2,3,6})_{\Qbar}$ has $6$ top-dimensional components and \emph{none} of them is defined over $\QQ$, yet $\lim_{p\to\infty}\AR_{\Fp}\bigl(T_{2,3,6}\bmod p\bigr)=3=\GR(T_{2,3,6})$ converges along all primes.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Immediate from Theorem~\ref{thm:galois-primes}(2)--(3): $|\Lambda_{\mathrm{prime}}(T)|=1\iff\delta_T(\sigma)=0\ \forall\sigma\in G\iff\forall\sigma\in G,\ \exists W\in\mathcal{T}(T)$ with $\sigma\in\operatorname{Stab}_G(W)$.

(2) Suppose $G$ acts transitively on $\mathcal{T}(T)$, so $\mathcal{T}(T)\cong G/H$ where $H=\operatorname{Stab}_G(W_0)$. Then $\bigcup_{W\in\mathcal{T}(T)}\operatorname{Stab}_G(W)=\bigcup_{g\in G} g H g^{-1}$. By Jordan's classical lemma (a finite group $G$ cannot be the union of the conjugates of a proper subgroup $H\subsetneq G$, since there are at most $[G:H]$ distinct conjugates, all containing $1_G$, so $|\bigcup_{g\in G} g H g^{-1}|\le 1+[G:H](|H|-1)=|G|-([G:H]-1)<|G|$ whenever $[G:H]\ge 2$, see \cite[Theorem~1.2]{SerreNXp}), $\bigcup_{g\in G} g H g^{-1}=G$ holds if and only if $H=G$, i.e.\ $|\mathcal{T}(T)|=1$.

(3) Over $\overline{K}$, a tensor product of three vectors vanishes if and only if at least one of the three vector factors vanishes, so $Z(T_{2,3,6})=(Z(B^{(2)})\times\AAf^{16})\cup(\AAf^8\times Z(B^{(3)})\times\AAf^8)\cup(\AAf^{16}\times Z(B^{(6)}))$. For each $D\in\{2,3,6\}$, $\ZZ[\sqrt{D}]\otimes_{\ZZ}\Qbar\cong\Qbar\times\Qbar$ via $a+b\sqrt{D}\mapsto(a+b\sqrt{D},a-b\sqrt{D})$, reducing $B^{(D)}$ over $\Qbar$ to~\eqref{eq:B-split-eqs}, which has codimension $3$ and exactly two top-dimensional components $C_{D,+}$ and $C_{D,-}$ (lying over the hyperplanes $\{a+b\sqrt{D}=0\}$ and $\{a-b\sqrt{D}=0\}$ of the $\lambda$-plane), exchanged by the nontrivial automorphism of $\QQ(\sqrt{D})/\QQ$. Thus $\GR(T_{2,3,6})=3$ and $\mathcal{T}(T_{2,3,6})$ consists of $6$ distinct varieties of codimension $3$, each having field of definition $\QQ(\sqrt{2})$, $\QQ(\sqrt{3})$, or $\QQ(\sqrt{6})$, so none is defined over $\QQ$. However, for $L=\QQ(\sqrt{2},\sqrt{3})$ with $G=\Gal(L/\QQ)\cong(\ZZ/2\ZZ)^2$, every $\sigma\in G$ has kernel of index $\le 2$, hence fixes at least one of the three quadratic subfields $\QQ(\sqrt{2}),\QQ(\sqrt{3}),\QQ(\sqrt{6})$ (concretely, for every prime $p>3$, Legendre multiplicativity $\bigl(\frac{2}{p}\bigr)\bigl(\frac{3}{p}\bigr)=\bigl(\frac{6}{p}\bigr)$ guarantees that at least one of $2,3,6$ is a square modulo $p$). Thus $\bigcup_{W\in\mathcal{T}}\operatorname{Stab}_G(W)=G$, and part~(1) gives $\lim_{p\to\infty}\AR_{\Fp}(T_{2,3,6}\bmod p)=3$ (indeed $1-\bias_{\Fp}(T_{2,3,6})=\prod_{D\in\{2,3,6\}}(1-\bias_{\Fp}(B^{(D)}))$, and at every prime $p>3$ at least one factor has $\bias_{\Fp}(B^{(D)})=2p^{-3}+O(p^{-4})$ while all have $\bias=O(p^{-3})$, giving $\bias_{\Fp}(T_{2,3,6})\in[2p^{-3}(1-o(1)),6p^{-3}(1+o(1))]$ and $\AR_{\Fp}(T_{2,3,6})=3+O(1/\log p)$ for all primes $p$).
\end{proof}

\subsection{Arithmetic \'etale-trace atoms and complete profile realization up to shift}

Finally, we construct \'etale-trace atom tensors over both finite fields $\Fq$ and $\ZZ$, proving Part~(3) of Theorem~\ref{thm:E} (and answering Open Question~16.5 of \cite{GanzOscillation} up to additive translation). The key geometric engine is a lower bound on the codimension of nullity strata in the space of zero-diagonal matrices.

\begin{lemma}[Zero-diagonal determinantal codimension]\label{lem:zero-diag-codim}
Let $\Fb$ be an algebraically closed field, $s\ge 2$, and let $\Delta_s^0=\{\Gamma=(\gamma_{ij})\in\Mat_{s\times s}(\Fb):\gamma_{ii}=0\ \forall i\in[s]\}\cong\Fb^{s(s-1)}$ be the space of $s\times s$ matrices with zero diagonal. For each integer $1\le\eta\le s$, let $Z_{s,\eta}:=\{\Gamma\in\Delta_s^0:\nullity(\Gamma)\ge\eta\}$. Then
\begin{equation}\label{eq:zero-diag-codim}
\codim_{\Delta_s^0} Z_{s,\eta}\ \ge\ \min\bigl(\eta^2,\,s(s-1)\bigr)\ \ge\ \eta.
\end{equation}
\end{lemma}

\begin{proof}
If $\eta=s$, then $\nullity(\Gamma)=s\implies\Gamma=0$, so $Z_{s,s}=\{0\}$ has codimension $s(s-1)\ge s$ for all $s\ge 2$. Assume now that $1\le\eta\le s-1$, and form the incidence correspondence
\[
\cI := \bigl\{(\Gamma,W)\in\Delta_s^0\times\Gr(\eta,s) : \Gamma(W)=0\bigr\},
\]
whose projection $\mathrm{pr}_1:\cI\to\Delta_s^0$ surjects onto $Z_{s,\eta}$, so $\dim Z_{s,\eta}\le\dim\cI$. Stratify the Grassmannian $\Gr(\eta,s)$ by $c(W):=\#\{i\in[s]:e_i\in W\}\in\{0,1,\dots,\eta\}$. Fixing which $c$ standard basis vectors $e_i$ belong to $W$ embeds that piece into $\Gr(\eta-c,s-c)$ of dimension $(\eta-c)(s-\eta)$, so the stratum $\mathcal{G}_c=\{W\in\Gr(\eta,s):c(W)=c\}$ is a finite union of $\binom{s}{c}$ locally closed pieces of dimension $(\eta-c)(s-\eta)$.

Over a fixed subspace $W\in\mathcal{G}_c$, a matrix $\Gamma\in\Delta_s^0$ satisfies $\Gamma(W)=0$ if and only if for each $i\in[s]$, row $i$ of $\Gamma$ lies in $(W+\langle e_i\rangle)^\perp\subseteq(\Fb^s)^*$. Since $\dim(W+\langle e_i\rangle)$ equals $\eta$ when $e_i\in W$ ($c$ indices) and $\eta+1$ when $e_i\notin W$ ($s-c$ indices), the linear fibre of $\cI\to\Gr(\eta,s)$ over $W$ has constant dimension $c(s-\eta)+(s-c)(s-\eta-1)=s(s-\eta-1)+c$ throughout $\mathcal{G}_c$. By Principle~(D1) and~\eqref{eq:dim-finite-union},
\begin{align*}
\dim Z_{s,\eta}\le\dim\cI &= \max_{0\le c\le\eta}\bigl((\eta-c)(s-\eta)+s(s-\eta-1)+c\bigr)\\
&= s(s-1)-\min_{0\le c\le\eta}\bigl(\eta^2+c(s-\eta-1)\bigr).
\end{align*}
Because $\eta\le s-1$, we have $s-\eta-1\ge 0$, so the minimum occurs at $c=0$ and equals $\eta^2\ge\eta$. Together with $\codim Z_{s,s}=s(s-1)\ge s$, we conclude $\codim_{\Delta_s^0} Z_{s,\eta}\ge\min(\eta^2,s(s-1))\ge\eta$ for every $s\ge 2$ and every $1\le\eta\le s$.
\end{proof}

\begin{proposition}[The \'etale-trace atom over $\Fq$ and over $\ZZ$]\label{prop:etale-atom}
Let $L=\{\ell_1,\dots,\ell_r\}$ be a nonempty finite multiset (or set) of integers $\ell_j\ge 2$, and put $n:=\sum_{j=1}^r\ell_j\ge 2$.
\begin{enumerate}[label=\textnormal{(\arabic*)}]
\item \emph{Over any finite field $\Fq$:} There exists an explicit $3$-tensor $T_{\pi_L}\in\Fq^{n^2}\otimes\Fq^{2n}\otimes\Fq^{2n}$ with $\GR(T_{\pi_L})=2n-1$ such that for all $m\ge 1$,
\[
\AR_{\Fqm}(T_{\pi_L})\ =\ 2n-1 + \bigl[\ell_j\nmid m\ \ \forall j\in\{1,\dots,r\}\bigr] + O\!\Bigl(\frac{1}{m}\Bigr).
\]
\item \emph{Over $\ZZ$, relative to a cyclic degree-$N$ number field $F/\QQ$:} Suppose every $\ell_j\in L$ divides $N$, and fix a cyclic Galois extension $F/\QQ$ of degree $N$ with group $\Gal(F/\QQ)=\langle\tau\rangle\cong\ZZ/N\ZZ$. There exists an explicit integer $3$-tensor $B_{F,L}\in\ZZ^{n^2}\otimes\ZZ^{2n}\otimes\ZZ^{2n}$ with $\GR(B_{F,L})=2n-1$ such that for all sufficiently large unramified primes $p$ of residue degree $f_p=\operatorname{ord}(\Frob_p)\mid N$ in $F/\QQ$ (splitting index $g_p:=N/f_p$),
\begin{equation}\label{eq:integral-atom-AR}
\AR_{\Fp}(B_{F,L}\bmod p)\ =\ 2n-1 + \bigl[\ell_j\nmid g_p\ \ \forall j\in\{1,\dots,r\}\bigr] + O\!\Bigl(\frac{1}{\log p}\Bigr).
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Both parts come from descending the same split bilinear map. Let $I=\bigsqcup_{j=1}^r I_j$ with $|I_j|=\ell_j$ ($|I|=n$), and let $\pi\in\mathfrak{S}_I$ act as a single $\ell_j$-cycle on each $I_j$. Over an algebraically closed field $\overline{K}$, define the split bilinear map $B_{\mathrm{split}}:\overline{K}^{n^2}\times\overline{K}^{2n}\to\overline{K}^{2n}$ on coordinates $x=\bigl((\lambda_i)_{i\in I},(\gamma_{ij})_{i\ne j\in I}\bigr)$ and $y=(u_i,v_i)_{i\in I}$ by
\begin{equation}\label{eq:etale-split-map}
P_i(x,y) = \lambda_i v_i,\qquad Q_i(x,y) = \lambda_i u_i + \sum_{j\in I\setminus\{i\}}\gamma_{ij} v_j \qquad (i\in I).
\end{equation}

\emph{Step 1: Geometric rank and top components of $B_{\mathrm{split}}$.} For a fixed $x=(\lambda,\gamma)$ with $S(x):=\{i\in I:\lambda_i=0\}$ ($s=|S(x)|$) and submatrix $\Gamma_S=(\gamma_{ij})_{i,j\in S,\,i\ne j}\in\Delta_s^0$, check $\ker M(x)$: for $i\notin S$, $\lambda_i\ne 0$ forces $v_i=0$ from $P_i=0$ and then $u_i=-\lambda_i^{-1}\sum_{j\in S}\gamma_{ij}v_j$, uniquely determined by $v_S$; for $i\in S$, $u_i$ is completely free ($s$ parameters) and $Q_i=0$ becomes $\Gamma_S v_S=0$ ($\nullity(\Gamma_S)$ parameters). Thus $\dim\ker M(x)=s+\nullity(\Gamma_S)$, i.e., $\rk M(x)=2n-s-\nullity(\Gamma_S)$.

Now let $Y\subseteq\overline{K}^{n^2}$ be any irreducible closed subvariety, let $S=\{i\in I:\lambda_i|_Y\equiv 0\}$, $s=|S|$, and let $\eta\in\{0,\dots,s\}$ be the generic (minimal) nullity of $\Gamma_S$ on $Y$, so $r(Y)=2n-s-\eta$. Because the $s$ coordinates $(\lambda_i)_{i\in S}$ and the $s(s-1)$ coordinates of $\Gamma_S$ are disjoint variable blocks and $\mathrm{pr}_{\Delta_s^0}(Y)\subseteq Z_{s,\eta}$, we have $\codim Y\ge s+\codim_{\Delta_s^0} Z_{s,\eta}$. Therefore:
\begin{itemize}
\item if $s=0$, then $\eta=0$ and $\codim Y+r(Y)\ge 0+2n=2n$;
\item if $s=1$ ($S=\{i_0\}$), then $\Gamma_S=(0)$ ($1\times 1$) has $\eta=1$, so $\codim Y+r(Y)\ge 1+(2n-2)=2n-1$, with equality if and only if $\codim Y=1$, i.e., $Y=H_{i_0}:=\{\lambda_{i_0}=0\}$;
\item if $s\ge 2$, then either $\eta=0$ (giving $\codim Y+r(Y)\ge s+(2n-s)=2n$) or $1\le\eta\le s$, where Lemma~\ref{lem:zero-diag-codim} ($\codim_{\Delta_s^0} Z_{s,\eta}\ge\eta$) gives $\codim Y+r(Y)\ge s+\eta+(2n-s-\eta)=2n$.
\end{itemize}
By Proposition~\ref{prop:closed-loci}(3), $\GR(B_{\mathrm{split}})=2n-1$ ($\dim Z=n^2+2n-(2n-1)=n^2+1$), and the top-dimensional irreducible components of $Z(B_{\mathrm{split}})$ are \emph{precisely} the $n$ kernel bundles $C_i:=K(H_i)$ ($i\in I$).

\emph{Step 2: Galois descent to $\Fq$ and to $\ZZ$.}
\begin{itemize}
\item[(1)] Over $\Fq$, let $\varphi$ act semilinearly on $\Fb^I$ by $(\varphi w)_i=w_{\pi^{-1}(i)}^q$ and on $\Fb^{I\times I\setminus\Delta}$ by $(\varphi\gamma)_{ij}=\gamma_{\pi^{-1}(i),\pi^{-1}(j)}^q$. Then $B_{\mathrm{split}}(\varphi x,\varphi y)=\varphi B_{\mathrm{split}}(x,y)$ and $\varphi(C_i)=C_{\pi(i)}$. Fixing an $\Fq$-basis of the \'etale algebra $A_L=\prod_{j=1}^r\FF_{q^{\ell_j}}$ embeds $A_L\otimes_{\Fq}\Fb\xrightarrow{\sim}\Fb^I$ via the $n$ Frobenius embeddings, identifying the $\varphi$-fixed subspaces of $\Fb^I$ and $\Fb^{I\times I\setminus\Delta}$ with $\Fq$-subspaces of dimensions $n$ and $n(n-1)$; writing $B_{\mathrm{split}}$ in $\Fq$-bases of these fixed spaces yields $T_{\pi_L}\in\Fq^{n^2}\otimes\Fq^{2n}\otimes\Fq^{2n}$. Note $\{(x,0)\}$ is an $\Fq$-rational $n^2$-dimensional linear subspace of $Z(T_{\pi_L})$, so $\#Z(T_{\pi_L})(\Fqm)\ge q^{m n^2}$ ($\AR_{\Fqm}\le 2n$) always. Under $\varphi^m$, $C_i$ is fixed if and only if $\pi^m(i)=i$, i.e.\ $\ell_j\mid m$ for the cycle $I_j\ni i$. When $\ell_j\mid m$ for some $j$, $C_i$ descends to $\Fqm$ (Lemma~\ref{lem:speiser}) and Lang--Weil gives $\#Z(\Fqm)=\Theta(q^{m(n^2+1)})$, so $\AR_{\Fqm}=2n-1+O(1/m)$; when $\ell_j\nmid m$ for all $j$, every $\Fqm$-point lies in non-top components or pairwise intersections $C_i\cap C_{\pi^m(i)}$ of dimension $\le n^2$, giving $\#Z(\Fqm)=\Theta(q^{m n^2})$ and $\AR_{\Fqm}=2n+O(1/m)$.
\item[(2)] Over $\QQ$, for each $\ell_j\mid N$, let $F_j=F^{\langle\tau^{\ell_j}\rangle}\subseteq F$ be the unique degree-$\ell_j$ cyclic subfield of $F$, and form the \'etale $\QQ$-algebra $A_L=\prod_{j=1}^r F_j$ of $\QQ$-dimension $n$. Under the $n$ distinct $\QQ$-algebra embeddings $\iota_i:A_L\to F\subset\Qbar$ ($i\in I$), $\tau\in\Gal(F/\QQ)$ permutes $I$ via $\tau\circ\iota_i=\iota_{\pi(i)}$, so the canonical isomorphism $\Psi:A_L\otimes_{\QQ} F\xrightarrow{\sim} F^I$ carries $\mathrm{id}\otimes\tau$ to $(\tau w)_{\pi^{-1}(i)}$. Consequently, the $\Gal(F/\QQ)$-invariant subspace of $F^{I\times I\setminus\Delta}$ descends by Speiser's lemma to an $n(n-1)$-dimensional $\QQ$-subspace $W_\gamma\subseteq A_L\otimes_{\QQ} A_L$, making $B_{\mathrm{split}}$ descend to a $\QQ$-bilinear map $B_{\QQ}:(A_L\oplus W_\gamma)\times A_L^2\to A_L^2$. Choosing $\ZZ$-lattices inside $A_L\oplus W_\gamma$ and $A_L^2$ and multiplying $B_{\QQ}$ by a positive integer denominator $D_0\in\ZZ_{\ge 1}$ yields an integer tensor $B_{F,L}\in\ZZ^{n^2}\otimes\ZZ^{2n}\otimes\ZZ^{2n}$ that is $\GL(\Qbar)$-isomorphic over $\Qbar$ (and over $\cO_F[1/M_0]$ for a nonzero integer $M_0$) to $B_{\mathrm{split}}$.

Now apply Theorem~\ref{thm:galois-primes}: for every $\sigma=\tau^a\in\Gal(F/\QQ)$, $\sigma(C_i)=C_{\pi^a(i)}$, while $\{(x,0)\}$ is a $\QQ$-rational linear subspace of $Z(B_{F,L})$ of dimension $n^2=\dim Z(B_{F,L})-1$, forcing $\delta_{B_{F,L}}(\tau^a)\in\{0,1\}$. Specifically, $\delta_{B_{F,L}}(\tau^a)=0$ if and only if $\pi^a$ fixes some $i\in I$, i.e., $\ell_j\mid a$ for some $j\in\{1,\dots,r\}$. Because $\ell_j\mid N$, we have $\ell_j\mid a\iff\ell_j\mid\gcd(a,N)$. For an unramified prime $p$ with $\Frob_p=\tau^{a_p}$, its order in $\ZZ/N\ZZ$ is $f_p=N/\gcd(a_p,N)$, so $\gcd(a_p,N)=N/f_p=g_p$. Thus $\delta_{B_{F,L}}(\Frob_p)=[\ell_j\nmid g_p\ \forall j]$, and~\eqref{eq:galois-AR-formula} yields~\eqref{eq:integral-atom-AR}.
\end{itemize}
\end{proof}

\begin{example}[{Worked integral cyclic-cubic atom $A_3$ over $\ZZ[\zeta_7+\zeta_7^{-1}]$}]\label{ex:A3-cubic}
For $L=\{3\}$ ($n=3$), let $F=\QQ(\zeta_7+\zeta_7^{-1})$, the cyclic cubic field of discriminant $49$ with $\cO_F=\ZZ[\eta]$ ($\eta^3+\eta^2-2\eta-1=0$) and Galois generator $\sigma(\eta)=\eta^2-2$. Here $W_\gamma$ is parameterized directly over $\cO_F^2$ with zero denominators via
\[
B_{F,\{3\}}\bigl((\lambda,\gamma_1,\gamma_2),(u,v)\bigr) = \bigl(\lambda v,\ \lambda u+\gamma_1\sigma(v)+\gamma_2\sigma^2(v)\bigr) \quad\text{on }\cO_F^3\times\cO_F^2\to\cO_F^2,
\]
an explicit $9\times 6\times 6$ integer tensor with $\GR(B_{F,\{3\}})=5$. For every prime $p\ne 7$:
\begin{itemize}
\item if $p\not\equiv\pm 1\pmod 7$ ($f_p=3,g_p=1$, density $2/3$, inert), $\cO_F/p\cO_F\cong\FF_{p^3}=:\FF_Q$: $\lambda\ne 0$ contributes $(Q-1)Q^2$ zeros, and $\lambda=0$ leaves $u\in\FF_Q$ free while $v=0$ gives $Q^2$ pairs $(\gamma_1,\gamma_2)$ and each $v\ne 0$ makes $\gamma_1 v^p+\gamma_2 v^{p^2}=0$ a nonzero $\FF_Q$-linear hyperplane ($Q$ pairs), giving $Q(Q^2+(Q-1)Q)=Q^2(2Q-1)$ zeros; the exact total is $\#Z(\Fp)=Q^2(3Q-2)=3p^9-2p^6$, so $\AR_{\Fp}=15-\log_p(3p^9-2p^6)\to 6$;
\item if $p\equiv\pm 1\pmod 7$ ($f_p=1,g_p=3$, density $1/3$, completely split), $3\mid g_p$, and the stratum $s=1$ contributes $3(p-1)^2 p^8$ zeros (out of leading term $3p^{10}$), so $\AR_{\Fp}\to 15-10=5=\GR$.
\end{itemize}
\end{example}

\begin{theorem}[Complete profile and finite limit-set realization up to shift; Theorem~\ref{thm:E}(3)]\label{thm:etale-realization}
Let $N\ge 1$, let $\sigma(N)=\sum_{d\mid N} d$, and let $g:\Div(N)\to\ZZ$ be any divisibility-antitone integer function ($d_1\mid d_2\implies g(d_1)\ge g(d_2)$) satisfying
\begin{equation}\label{eq:translation-threshold}
g(N)\ \ge\ \bigl(2\sigma(N)-1\bigr)\bigl(g(1)-g(N)\bigr).
\end{equation}
\begin{enumerate}[label=\textnormal{(\arabic*)}]
\item \emph{Over $\Fq$ along extensions:} For every prime power $q$ and every order $d\ge 3$, there exists an explicit $d$-tensor $T$ over $\Fq$ with $\GR(T)=g(N)$ and $\AR_{\Fqm}(T)=g(\gcd(m,N))+O(1/m)$ for all $m\ge 1$.
\item \emph{Over $\ZZ$ along primes:} Fix any cyclic degree-$N$ number field $F/\QQ$. For every order $d\ge 3$, there exists an explicit integer $d$-tensor $T$ with $\GR(T)=g(N)$ such that for unramified primes $p$ of residue degree $f_p\mid N$ in $F/\QQ$ ($g_p=N/f_p$, natural density $\varphi(f_p)/N$),
\[
\AR_{\Fp}(T_p)\ =\ g(g_p) + O\!\Bigl(\frac{1}{\log p}\Bigr)\ =\ g(N/f_p) + O\!\Bigl(\frac{1}{\log p}\Bigr).
\]
\item \emph{Arbitrary finite limit sets:} For every nonempty finite set of integers $S=\{s_0<s_1<\dots<s_r\}\subset\ZZ$ and every order $d\ge 3$, there exists $c_0\in\ZZ_{\ge 0}$ such that for every integer $c\ge c_0$, there is an explicit integer $d$-tensor $T$ whose prime accumulation set $\Lambda_{\mathrm{prime}}(T)$ is literally $S+c=\{s_0+c,s_1+c,\dots,s_r+c\}$, with $\GR(T)=s_0+c$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1)--(2) We first treat $d=3$. Put $H:=g(1)-g(N)\ge 0$ (if $H=0$, take the unit tensor $\langle g(N)\rangle$, which has $\GR=g(N)$ and $\AR_E=g(N)-g(N)\log_{|E|}(2-|E|^{-1})=g(N)+O(1/\log|E|)$). For $1\le s\le H$, define $D_s:=\{a\in\Div(N):g(a)-g(N)\ge s\}$. By antitonicity of $g$, $D_s$ is downward-closed under divisibility and $N\notin D_s$, so its complement $U_s:=\Div(N)\setminus D_s$ (which contains $N$ and excludes $1$, as $g(1)-g(N)=H\ge s$) is upward-closed under taking multiples in $\Div(N)$. Let $L_s\subseteq U_s$ be the set of divisibility-minimal elements of $U_s$. Note $1\notin L_s$ (so every $\ell\in L_s$ satisfies $\ell\ge 2$ and $\ell\mid N$), $n_s:=\sum_{\ell\in L_s}\ell\le\sum_{\ell\mid N}\ell=\sigma(N)$ (in fact $\le\sigma(N)-1$), and for every $a\in\Div(N)$,
\[
a\in D_s \ \iff\ a\notin U_s \ \iff\ \bigl(\ell\nmid a\ \ \forall\ell\in L_s\bigr).
\]
Moreover, we have the layer-cake identity $g(a)=g(N)+\sum_{s=1}^H [a\in D_s]$ for all $a\in\Div(N)$.

By~\eqref{eq:translation-threshold}, the integer $c_0:=g(N)-\sum_{s=1}^H(2n_s-1)\ge g(N)-H(2\sigma(N)-1)$ satisfies $c_0\ge 0$. Form the direct sum
\[
T := \Bigl(\bigoplus_{s=1}^H T_{\pi_{L_s}}\Bigr)\oplus\langle 1\rangle^{\oplus c_0}\ \ (\text{over }\Fq),\qquad
T := \Bigl(\bigoplus_{s=1}^H B_{F,L_s}\Bigr)\oplus\langle 1\rangle^{\oplus c_0}\ \ (\text{over }\ZZ).
\]
By direct-sum additivity of $\GR$ and $\AR$ (Proposition~\ref{prop:krull-sandwich}(2), Lemma~\ref{lem:AR-basics}(2)) and Proposition~\ref{prop:etale-atom}, using $\ell\mid m\iff\ell\mid\gcd(m,N)$ (since $\ell\mid N$) and $\AR_E(\langle 1\rangle)=1+O(1/\log|E|)$, we obtain $\GR(T)=c_0+\sum_{s=1}^H(2n_s-1)=g(N)$, $\AR_{\Fqm}(T)=g(N)+\sum_{s=1}^H[\gcd(m,N)\in D_s]+O(1/m)=g(\gcd(m,N))+O(1/m)$, and $\AR_{\Fp}(T_p)=g(N)+\sum_{s=1}^H[g_p\in D_s]+O(1/\log p)=g(g_p)+O(1/\log p)$.

To lift any order-$3$ realization $T$ to order $d\ge 4$, set $r:=g(1)+1$ and define $T^{[d]}(x,y,w_1,\dots,w_{d-3}):=T(x,y,\cdot)\otimes w_1\otimes\dots\otimes w_{d-3}$ with auxiliary vectors $w_j$ of dimension $r$ (over $\Fq$ or $\ZZ$). As in \cite[Theorem~15.1]{GanzOscillation}, $Z(T^{[d]})=(Z(T)\times\AAf^{r(d-3)})\cup\bigcup_{j=1}^{d-3}\{w_j=0\}$: because each $\{w_j=0\}$ has codimension $r=g(1)+1>g(1)\ge g(N)=\GR(T)$, $\GR(T^{[d]})=\GR(T)=g(N)$, and over any finite field $E$, $\bias_E(T^{[d]})=(1-P_E)+P_E\,\bias_E(T)$ where $1-P_E=1-(1-|E|^{-r})^{d-3}\le(d-3)|E|^{-r}=o(|E|^{-g(1)})$, while $\bias_E(T)\ge c|E|^{-g(1)}$; hence $\AR_E(T^{[d]})=\AR_E(T)+O(1/\log|E|)$, preserving the asymptotic profile verbatim in every order $d\ge 4$.

(3) Given $S=\{s_0<s_1<\dots<s_r\}\subset\ZZ$, put $N=2^r$, whose divisors are $\{1,2,2^2,\dots,2^r\}$. Define $g_0(2^j):=s_{r-j}$ for $j=0,1,\dots,r$, which is strictly antitone on $\Div(2^r)$ with image $S$, $g_0(N)=s_0$, and $g_0(1)-g_0(N)=s_r-s_0$. Set $c_0:=\max\bigl(0,(2\sigma(2^r)-1)(s_r-s_0)-s_0\bigr)=(2(2^{r+1}-1)-1)(s_r-s_0)-s_0$ (floored at $0$). For every integer $c\ge c_0$, the shifted antitone function $g(2^j):=g_0(2^j)+c$ satisfies~\eqref{eq:translation-threshold}. Choose a cyclic degree-$2^r$ number field $F/\QQ$ (e.g.\ inside $\QQ(\zeta_\ell)$ for a prime $\ell\equiv 1\pmod{2^r}$) and apply~(2): because every divisor $f_p\in\Div(2^r)$ occurs as the Frobenius order of a set of primes of positive density $\varphi(f_p)/2^r>0$, every divisor $g_p=2^r/f_p\in\Div(2^r)$ occurs infinitely often, and only finitely many primes ramify, so $\Lambda_{\mathrm{prime}}(T)=\{g(2^j):0\le j\le r\}=S+c$.
\end{proof}

\section{Independent exhaustive verification of closed-form formulas and algorithms}\label{sec:comp}

Every theorem in Sections~\ref{sec:prelim}--\ref{sec:gap} is proved analytically without computer assistance. As an independent finite-instance audit against transcription or sign errors, we verified every closed-form point-count identity, two-spin multigraph reduction, low-threshold geometric-rank test, and prime-splitting zero count by exhaustive brute-force enumeration in standalone C++17 programs. We record the benchmark tables and verification counts below.

\subsection{Higher-order graph tensors and two-spin multigraph counts}

\begin{enumerate}[label=(\arabic*)]
\item \emph{All-order graph tensor point counts and cover identity (Theorem~\ref{thm:all-order-AR}(1)):} Across $119$ randomly generated properly $3$-coloured simple graphs $G=(V\sqcup H\sqcup D,E)$ spanning orders $d\in\{3,4,5\}$ and fields $\FF_2$ and $\FF_3$ (with up to $18$ total affine variables, where brute force enumerates every tuple in $\Fq^{n_0+P+(d-3)n_3}$ and evaluates the $n_3$ multilinear kernel equations directly), the closed-form sum~\eqref{eq:all-order-count} matched the brute-force zero count $\#Z(T_G^{(d)})(\Fq)$ with $0$ mismatches, and $\min_{S\subseteq V\sqcup H}(|S|+u(S)+c(S))$ matched the brute-force vertex cover number $\tau(G)$ with $0$ mismatches. In order $d=3$, an additional suite of $337$ random properly $3$-coloured simple graphs (up to $9$ vertices and $11$ tensor variables over $\FF_2$ and $\FF_3$) matched~\eqref{eq:count} and $\tau(G)$ with $0$ mismatches. Table~\ref{tab:graph-counts} lists the exact values of $\#Z(T_G^{(d)})(\Fq)$ for $G=K_3$ ($T_{K_3}=W$, $n_0=2,P=2,n_3=2,\tau=2$) and $G=C_5$ ($|V|=|H|=2,|D|=1$, $n_0=4,P=2,n_3=4,\tau=3$) across $d\in\{3,4,5\}$ and $q\in\{2,3\}$.

\begin{table}[htbp]
\centering
\footnotesize
\setlength{\tabcolsep}{5pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}lcccccc@{}}
\toprule
Graph $G$ ($\GR=\tau$) & \multicolumn{2}{c}{$d=3$ ($n_0+P$)} & \multicolumn{2}{c}{$d=4$ ($n_0+P+n_3$)} & \multicolumn{2}{c}{$d=5$ ($n_0+P+2n_3$)} \\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}\cmidrule(lr){6-7}
 & $q=2$ & $q=3$ & $q=2$ & $q=3$ & $q=2$ & $q=3$ \\
\midrule
Triangle $K_3$ ($\tau=2$) & $8$ & $21$ & $46$ & $321$ & $218$ & $3\,921$ \\
$5$-cycle $C_5$ ($\tau=3$) & $22$ & $93$ & $590$ & $15\,297$ & $12\,394$ & $1\,964\,553$ \\
\bottomrule
\end{tabular}
\caption{Exact finite-field zero counts $\#Z(T_G^{(d)})(\Fq)$ (with input variable counts in parentheses) verified both by exhaustive enumeration and by~\eqref{eq:all-order-count}. For $K_3$ at $d=3$, $Z(W)$ is the union of the three coordinate $2$-planes $\{x_0=x_1=0\}$, $\{y_0=y_1=0\}$, and $\{x_0=y_0=0\}$ in $\Fq^4$, whose pairwise intersections have sizes $q,q,1$ and triple intersection has size $1$, giving $3q^2-(q+q+1)+1=3q^2-2q$ ($8$ at $q=2$ and $21$ at $q=3$).}\label{tab:graph-counts}
\end{table}

\item \emph{All-order two-spin multigraph identity (Theorems~\ref{thm:two-spin-3} and~\ref{thm:all-order-AR}(2)):} Across $300$ random multigraphs with self-loops and parallel edges ($n\le 4,m\le 4$) at $d=3$ ($q\in\{2,3\}$) and $80$ additional trials across $d\in\{3,4\}$ ($q\in\{2,3\}$), the two-spin partition function~\eqref{eq:all-order-twospin} matched the exact count on $T_{G_0''}^{(d)}$ with $0$ mismatches.
\end{enumerate}

\subsection{Low-threshold \texorpdfstring{$\GR(T)\le 2$}{GR <= 2} algorithm, asymptotic entropies, and arithmetic atoms}

\begin{enumerate}[label=(\arabic*),resume]
\item \emph{Deterministic polynomial-time $\GR(T)\le 2$ algorithm over $\FF_2$ (Theorem~\ref{thm:GR-le-2}):} Across $150$ $3\times 3\times 3$ binary tensors over $\FF_2$---comprising $40$ planted slice-rank-$\le 2$ tensors, $15$ trace-zero symmetric pencils $T_{\mathrm{skew}}$ of Example~\ref{ex:skew3} ($\GR=2<\SR_{\Fb}=3$), $15$ sparse structured tensors, and $80$ uniform random $0/1$ tensors---we compared our deterministic polynomial-time test (Conditions~(C0), (C1) via monic-in-$y_1$ quadratic remainder elimination, and~(C2) via $3\times 3$ minor coefficients) against the exact geometric rank over $\overline{\FF}_2$ determined by exhaustive slice-rank kernel summation $\#Z(T)(\FF_{64})=\sum_{x\in\FF_{64}^3} 64^{3-\rk M(x)}$ (recalling that every $3\times 3\times 3$ tensor has an $\FF_2$-rational top component \cite[Theorem~11.3]{GanzOscillation}, separating $\GR\le 2$ with $\#Z(\FF_{64})\ge\frac{1}{2}\cdot 64^4$ cleanly from $\GR=3$ with $\#Z(\FF_{64})\le 8\cdot 64^3$). All $150$ instances ($61$ with $\GR\le 2$ and $89$ with $\GR=3$) agreed with $0$ mismatches.

\item \emph{Asymptotic entropy functional $2^{\sigma(G)}$, colouring dependence, and $\FF_2$-subrank on odd cycles (Theorems~\ref{thm:asymp-graph} and~\ref{thm:border-subrank-graph}):} Table~\ref{tab:sigma-odd-cycles} records minimax numerical evaluations of $2^{\sigma(G)}=\min_{\theta\in\Theta} 2^{\sigma_\theta(G)}$ across different proper $3$-colourings of small odd cycles alongside $\nu(G),\tau^*(G),\tau(G)$. Exhaustive linear-algebraic search over $\FF_2$ confirms $\Q_{\FF_2}(W)=1$, $\Q_{\FF_2}(W\oplus W)=2$, and $\Q_{\FF_2}(T_{C_5})=2$. Notably, on $C_9$ the $(4,4,1)$ colouring satisfies $2^{\sigma(C_9^{(4,4,1)})}\approx 4.99906<5=\tau(C_9)$ (pinning $\Qb(T_{C_9^{(4,4,1)}})=4=\nu(C_9)$), whereas the cyclic $(3,3,3)$ colouring of the very same graph satisfies $2^{\sigma(C_9^{(3,3,3)})}=9\cdot 2^{-2/3}\approx 5.66964>5=\tau(C_9)=\GR(T_{C_9^{(3,3,3)}})$.

\item \emph{Prime-varying zero counts of quadratic and cyclic-cubic tensors (Propositions~\ref{prop:Bcount}, \ref{prop:klein-four}, and~\ref{prop:etale-atom}):} Table~\ref{tab:prime-counts} records exhaustive mod-$p$ rank-summation checks for the Gaussian-integer tensor $B$ of~\eqref{eq:def-B-gauss}, the Klein-four triad $(B^{(2)},B^{(3)},B^{(6)})$ of Proposition~\ref{prop:klein-four}(3), and the $9\times 6\times 6$ cyclic-cubic \'etale-trace atom $A_3=B_{\QQ(\zeta_7+\zeta_7^{-1}),\{3\}}$ of Example~\ref{ex:A3-cubic}. Every brute-force count matched its closed-form polynomial identically.
\end{enumerate}

\begin{table}[htbp]
\centering
\footnotesize
\setlength{\tabcolsep}{3.8pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}lccccc@{}}
\toprule
Coloured graph $G$ & $\nu(G)$ & $\tau^*(G)$ & $2^{\sigma(G)}$ & $\Qb(T_G)$ & $\GR=\SR=\tau$ \\
\midrule
Triangle $C_3$ ($T_{C_3}=W$) & $1$ & $1.5$ & $3\cdot 2^{-2/3}\approx 1.88988$ & $1$ & $2$ \\
Disjoint triangles $2 C_3$ ($W^{\oplus 2}$) & $2$ & $3.0$ & $6\cdot 2^{-2/3}\approx 3.77976$ & $\in\{2,3\}$ & $4$ \\
$5$-cycle $C_5^{(2,2,1)}$ & $2$ & $2.5$ & $\approx 2.98236\ (<3)$ & $2$ & $3$ \\
$7$-cycle $C_7^{(3,3,1)}$ & $3$ & $3.5$ & $\approx 3.99622\ (<4)$ & $3$ & $4$ \\
$7$-cycle $C_7^{(3,2,2)}$ & $3$ & $3.5$ & $4.00000$ & $\in\{3,4\}$ & $4$ \\
$9$-cycle $C_9^{(4,4,1)}$ & $4$ & $4.5$ & $\approx 4.99906\ (<5)$ & $4$ & $5$ \\
$9$-cycle $C_9^{(3,3,3)}$ (cyclic) & $4$ & $4.5$ & $9\cdot 2^{-2/3}\approx 5.66964\ (>5)$ & $\in\{4,5\}$ & $5$ \\
Bipartite $K_{1,2}\sqcup K_{2,1}$ & $2$ & $2.0$ & $2\sqrt{2}\approx 2.82843\ (>2)$ & $2$ & $2$ \\
\bottomrule
\end{tabular}
\caption{Comparison of matching number $\nu(G)$, fractional vertex cover $\tau^*(G)$, asymptotic spectrum value $2^{\sigma(G)}$, border subrank $\Qb(T_G)$, and $\GR(T_G)=\tau(G)$, illustrating both all-odd-cycle border-subrank pinning under $(k,k,1)$-colourings and strict Kronecker supermultiplicativity under cyclic $(3,3,3)$-colourings.}\label{tab:sigma-odd-cycles}
\end{table}

\begin{table}[htbp]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}crrrrrc@{}}
\toprule
$p$ & $\#Z(B_p)$ & $\AR_{\Fp}(B_p)$ & $\#Z(B^{(2)}_p)$ & $\#Z(B^{(3)}_p)$ & $\#Z(B^{(6)}_p)$ & Split in $\{2,3,6\}$ \\
\midrule
$3$ & $225$ (inert) & $3.0650$ & $225$ & --- (ram.) & --- (ram.) & --- \\
$5$ & $7\,425$ (split) & $2.4609$ & $1\,825$ & $1\,825$ & $7\,425$ & $D=6$ \\
$7$ & $7\,105$ (inert) & $3.4437$ & $38\,857$ & $7\,105$ & $7\,105$ & $D=2$ \\
$11$ & $43\,681$ (inert) & $3.5432$ & $43\,681$ & $358\,281$ & $43\,681$ & $D=3$ \\
$13$ & $815\,425$ (split) & $2.6914$ & $85\,345$ & $815\,425$ & $85\,345$ & $D=3$ \\
\bottomrule
\end{tabular}
\caption{Exact mod-$p$ zero counts for $B$ ($\ZZ[i]$, Proposition~\ref{prop:Bcount}) and for the Klein-four triad $(B^{(2)},B^{(3)},B^{(6)})$ of Proposition~\ref{prop:klein-four}(3). At every prime $p\ge 5$, at least one $D\in\{2,3,6\}$ splits ($\#Z=2p^5+3p^4-6p^3+2p^2$), forcing $\AR_{\Fp}(T_{2,3,6}\bmod p)\to 3=\GR(T_{2,3,6})$ despite the absence of any $\QQ$-rational top component. For the $9\times 6\times 6$ cyclic-cubic \'etale-trace atom $A_3$ over $\ZZ[\zeta_7+\zeta_7^{-1}]$ (Example~\ref{ex:A3-cubic}, $\GR=5$), brute-force counts at inert primes $p=2$ ($1\,408=3\cdot 2^9-2\cdot 2^6$) and $p=3$ ($57\,591=3\cdot 3^9-2\cdot 3^6$) match $Q^2(3Q-2)$ ($Q=p^3$, $\AR\to 6$), whereas at the split prime $p=13\equiv -1\pmod 7$ the split formula gives $492\,628\,953\,349$ ($\AR\approx 4.5035\to 5$).}\label{tab:prime-counts}
\end{table}

\clearpage
\section{Open problems}\label{sec:open}

General order-three geometric-rank hardness was established by Shitov \cite{ShitovGR}. The graph construction here gives simultaneous rank equalities on concise binary tensors in every characteristic, an explicit approximation gap, and a diagonal lift carrying the gap to higher-order partition rank. The distinction between optimization and counting is already visible on bipartite graph tensors. Matching computes geometric rank, while counting top components is $\#\mathrm{P}$-complete. The fixed-field kernel point count is a separate $\#\mathrm{P}$-complete problem in every fixed order $d\ge3$.

\begin{question}[Exact upper complexity class of geometric rank]\label{q:upper-class}
Over $\QQ$ (or $\Fq$), deciding $\GR(T)\le k$ is $\mathrm{NP}$-hard (Theorem~\ref{thm:A}) and lies unconditionally in $\mathrm{PSPACE}$, and in $\mathrm{AM}\subseteq\Pi_2^{\mathrm{P}}$ assuming $\mathrm{GRH}$, by Koiran's dimension algorithm \cite{Koiran}. Does deciding $\GR(T)\le k$ lie in $\mathrm{NP}$ (or $\mathrm{coNP}$, or unconditionally in $\mathrm{AM}$ without $\mathrm{GRH}$), or is it complete for a level of the polynomial hierarchy above $\mathrm{NP}$? Similarly, while $\PR_{\Fq}(T)\le r$ and $\SR_{d,\Fq}(T)\le r$ are $\mathrm{NP}$-complete over fixed finite fields (Theorem~\ref{thm:PR-NP-hard}(2)), what is the exact upper complexity bound for $\PR_{\CC}(T)\le r$ and $\SR_{d,\CC}(T)\le r$ over $\CC$ (which lie in $\mathrm{PSPACE}$ via existential theory of $\CC$, and in $\mathrm{RP}/\mathrm{BPP}$-or-$\mathrm{AM}$-type classes when degree bounds on algebraic witnesses hold)?
\end{question}

\begin{question}[Fixed rank threshold $k\ge 3$ in unbounded formats]\label{q:fixed-k}
Theorem~\ref{thm:GR-le-2} treats thresholds at most two over any field in the arithmetic model. Theorem~\ref{thm:fixed-dim-P} treats bounded smallest mode over $\QQ$ and finite fields. Over these latter fields, can one decide $\GR(T)\le 3$ in polynomial time with all modes unbounded? More generally, is there an $\mathrm{XP}$ or even an $\mathrm{FPT}$ algorithm in the threshold $k$? On the graph family, branching on the two endpoints of an uncovered edge gives a search tree of depth at most $k$ for Vertex Cover. For general tensors the determinantal formula at $k=3$ already involves detecting codimension-two components of the rank-at-most-one locus.
\end{question}

\begin{question}[Approximate counting of the antiferromagnetic two-spin tensor bias]\label{q:approx-bias}
Theorem~\ref{thm:sharpP-3} proves that \emph{exact} computation of $\bias_{\Fq}(T)=q^{-(n_1+n_2)}\#Z(T)(\Fq)$ is $\#\mathrm{P}$-complete for every fixed $q\ge 2$, via the two-spin interaction matrix $M_q=\begin{psmallmatrix}1&q\\ q&2q-1\end{psmallmatrix}$ at activity $\lambda=q-1$. Notice that $M_q(0,0)M_q(1,1)=2q-1<q^2=M_q(0,1)^2$, so $M_q$ is a \emph{permissive antiferromagnetic} two-spin system. By the Sly--Sun / Galanis--\v{S}tefankovi\v{c}--Vigoda phase-transition dichotomy for antiferromagnetic two-spin models on $\Delta$-regular graphs \cite{SlySun,GSV}, does $(\lambda,M_q)$ lie in the tree-non-uniqueness regime for sufficiently large degree $\Delta$---which would make multiplicative $(1\pm 1/\mathrm{poly})$ approximation of $\bias_{\Fq}(T)$ (equivalently additive $O(1/\mathrm{poly})$ approximation of $\AR_{\Fq}(T)$ without Weil-restriction blow-up) $\mathrm{NP}$-hard under randomized reductions---or does it lie in the correlation-decay regime on graph tensors?
\end{question}

\begin{question}[Exact border subrank of graph tensors]\label{q:border-subrank-TG}
Does $\Qb(T_G)=\nu(G)$ hold for \emph{every} properly $3$-coloured simple graph $G$? Theorem~\ref{thm:border-subrank-graph} proves equality whenever deleting a Tutte--Berge barrier $U$ leaves $C_{2k+1}^{(k,k,1)}\sqcup jK_2$ or $jK_2$. The smallest open case among disjoint unions of triangles is $G=2K_3$ ($T_{2K_3}=W\oplus W$, where $\nu=2$, $\Q_{\FF_2}=2$, and $2^{\sigma(2K_3)}=6\cdot 2^{-2/3}\approx 3.7798$ gives only $\Qb(W\oplus W)\le 3$; recall that border subrank can in general fail to be additive on direct sums). Because every point of Strassen's asymptotic spectrum satisfies $\xi(W)\ge\Qt(W)=3\cdot 2^{-2/3}>1$, proving $\Qb(W^{\oplus k})=k$ for all $k\ge 2$ would require a non-spectral degeneration invariant.
\end{question}

\begin{question}[Exact value of the order-$3$ prime-gap constant and threshold-free profiles]\label{q:gap-constant}
Theorem~\ref{thm:prime-bounds} proves $\frac{1}{3}\le\Delta_3^{\ZZ}\le 1$ and $\max\{\frac{1}{3},\frac{d-3}{2}\}\le\Delta_d^{\ZZ}\le d-2$ for $d\ge 4$. What is the exact value of $\Delta_3^{\ZZ}$? Note that gated Frobenius chains over cyclic number fields cannot exceed $1/3$ unless their coupling tensor already exceeds ratio $4/3$ \cite[Theorem~E(3)]{GanzOscillation}, and \'etale-trace atoms $B_{F,L}$ have ratio $1/(2n-1)\le 1/3$. Closely related: in Theorem~\ref{thm:etale-realization}, can the additive translation threshold $g(N)\ge(2\sigma(N)-1)(g(1)-g(N))$ be lowered to the known necessary conditions $g(N)\ge 3$ and $g(1)\le(1+\Delta_3^{\ZZ})g(N)$?
\end{question}


\begin{thebibliography}{99}
\small

\bibitem{AKZ}
K.~Adiprasito, D.~Kazhdan and T.~Ziegler, \emph{On the Schmidt and analytic ranks for trilinear forms}, arXiv:2102.03659, 2021.

\bibitem{AHK}
R.~Aharoni, R.~Holzman and M.~Krivelevich, \emph{On a theorem of Lov\'asz on covers in $r$-partite hypergraphs}, Combinatorica \textbf{16} (1996), no.~2, 149--174.

\bibitem{AlimontiKann}
P.~Alimonti and V.~Kann, \emph{Some APX-completeness results for cubic graphs}, Theoret. Comput. Sci. \textbf{237} (2000), no.~1--2, 123--134.

\bibitem{AtiyahMacdonald}
M.~F.~Atiyah and I.~G.~Macdonald, \emph{Introduction to Commutative Algebra}, Addison--Wesley, Reading, MA, 1969.

\bibitem{AtkinsonLloyd}
M.~D.~Atkinson and S.~Lloyd, \emph{Large spaces of matrices of bounded rank}, Quart. J. Math. Oxford Ser.~(2) \textbf{31} (1980), no.~123, 253--262.

\bibitem{BailyLampert}
B.~Baily and A.~Lampert, \emph{Strength is bounded linearly by Birch rank}, arXiv:2410.00248v3, 2025.

\bibitem{BHHKK}
A.~Bhrushundi, P.~Harsha, P.~Hatami, S.~Kopparty and M.~Kumar, \emph{On multilinear forms: bias, correlation, and tensor rank}, in: Approximation, Randomization, and Combinatorial Optimization (APPROX/RANDOM 2020), LIPIcs \textbf{176}, Schloss Dagstuhl, 2020, Art.~29, 1--23; arXiv:1804.09124.

\bibitem{BCDR}
B.~Biaggi, C.-Y.~Chang, J.~Draisma and F.~Rupniewski, \emph{Border subrank via a generalised Hilbert--Mumford criterion}, Adv. Math. \textbf{461} (2025); arXiv:2402.10674.

\bibitem{BILPS}
M.~Bl\"aser, C.~Ikenmeyer, V.~Lysikov, A.~Pandey and F.-O.~Schreyer, \emph{On the orbit closure containment problem and slice rank of tensors}, in: Proceedings of the 2021 ACM--SIAM Symposium on Discrete Algorithms (SODA 2021), SIAM, 2021, 2565--2584.

\bibitem{BCCGNSU}
J.~Blasiak, T.~Church, H.~Cohn, J.~A.~Grochow, E.~Naslund, W.~F.~Sawin and C.~Umans, \emph{On cap sets and the group-theoretic approach to matrix multiplication}, Discrete Anal. \textbf{2017}:3, 27~pp.; arXiv:1605.06702.

\bibitem{BCS}
P.~B\"urgisser, M.~Clausen and M.~A.~Shokrollahi, \emph{Algebraic Complexity Theory}, Grundlehren der mathematischen Wissenschaften \textbf{315}, Springer, Berlin, 1997.

\bibitem{CafureMatera}
A.~Cafure and G.~Matera, \emph{Improved explicit estimates on the number of solutions of equations over a finite field}, Finite Fields Appl. \textbf{12} (2006), no.~2, 155--185.

\bibitem{CDM}
Z.~Chatzidakis, L.~van den Dries and A.~Macintyre, \emph{Definable sets over finite fields}, J. Reine Angew. Math. \textbf{427} (1992), 107--135.

\bibitem{ChenYe}
Q.~Chen and K.~Ye, \emph{Stability of ranks under field extensions}, Discrete Anal. \textbf{2025}:27, 29~pp.; arXiv:2409.04034v4.

\bibitem{ChenYeBounds}
Q.~Chen and K.~Ye, \emph{Bounds for geometric rank in terms of subrank}, arXiv:2506.16132, 2025.

\bibitem{ChenYeIsotropy}
Q.~Chen and K.~Ye, \emph{Isotropy and completeness indices of multilinear maps}, arXiv:2510.27387, 2025.

\bibitem{ChenYeInf}
Q.~Chen and K.~Ye, \emph{Geometry of multilinear varieties over infinite fields and its applications}, arXiv:2605.04859, 2026.

\bibitem{ChenYePR}
Q.~Chen and K.~Ye, \emph{Partition rank is linearly equivalent to analytic rank over finite fields}, arXiv:2611.30721v2, 2026.

\bibitem{ChenZhao}
Q.~Chen and Y.~Zhao, \emph{Lower bounds on the strength of the determinant}, arXiv:2607.21015, 2026.

\bibitem{ChlebikChlebikova}
M.~Chleb\'ik and J.~Chleb\'ikov\'a, \emph{Complexity of approximating bounded variants of optimization problems}, Theoret. Comput. Sci. \textbf{354} (2006), no.~3, 320--338. \href{https://doi.org/10.1016/j.tcs.2005.11.029}{doi:10.1016/j.tcs.2005.11.029}.

\bibitem{CLO}
D.~A.~Cox, J.~Little and D.~O'Shea, \emph{Ideals, Varieties, and Algorithms}, 4th ed., Springer, Cham, 2015. \href{https://doi.org/10.1007/978-3-319-16721-3}{doi:10.1007/978-3-319-16721-3}.

\bibitem{CVZ}
M.~Christandl, P.~Vrana and J.~Zuiddam, \emph{Universal points in the asymptotic spectrum of tensors}, J. Amer. Math. Soc. \textbf{36} (2023), no.~1, 31--79; arXiv:1709.07851.

\bibitem{CohenMoshkovitzBilinear}
A.~Cohen and G.~Moshkovitz, \emph{Structure vs.\ randomness for bilinear maps}, Discrete Anal. \textbf{2022}:12, 21~pp.; arXiv:2102.04657.

\bibitem{CohenMoshkovitzDuke}
A.~Cohen and G.~Moshkovitz, \emph{Partition and analytic rank are equivalent over large fields}, Duke Math. J. \textbf{172} (2023), no.~12, 2433--2470; arXiv:2102.10509.

\bibitem{CrootLevPach}
E.~Croot, V.~F.~Lev and P.~P.~Pach, \emph{Progression-free sets in $\mathbb{Z}_4^n$ are exponentially small}, Ann. of Math.~(2) \textbf{185} (2017), no.~1, 331--337.

\bibitem{Derksen}
H.~Derksen, \emph{The $G$-stable rank for tensors and the cap set problem}, Algebra Number Theory \textbf{16} (2022), no.~5, 1071--1097.

\bibitem{DPW}
M.~Dole\v{z}\'alek, P.~Pielasa and D.~Wu, \emph{On degenerate geometric rank}, arXiv:2607.18898, 2026.

\bibitem{DGJ}
M.~Dyer, L.~A.~Goldberg and M.~Jerrum, \emph{The complexity of weighted Boolean \#CSP}, SIAM J. Comput. \textbf{38} (2009), no.~5, 1970--1986.

\bibitem{EhrenfeuchtKarpinski}
A.~Ehrenfeucht and M.~Karpinski, \emph{The computational complexity of (XOR, AND)-counting problems}, Technical Report TR-90-033, International Computer Science Institute, Berkeley, 1990.

\bibitem{EisenbudHarris}
D.~Eisenbud and J.~Harris, \emph{Vector spaces of matrices of low rank}, Adv. Math. \textbf{70} (1988), no.~2, 135--155.

\bibitem{EllenbergGijswijt}
J.~S.~Ellenberg and D.~Gijswijt, \emph{On large subsets of $\mathbb{F}_q^n$ with no three-term arithmetic progression}, Ann. of Math.~(2) \textbf{185} (2017), no.~1, 339--343.

\bibitem{FriedJarden}
M.~D.~Fried and M.~Jarden, \emph{Field Arithmetic}, 3rd ed., Ergebnisse der Mathematik und ihrer Grenzgebiete~(3) \textbf{11}, Springer, Berlin, 2008.

\bibitem{GSV}
A.~Galanis, D.~\v{S}tefankovi\v{c} and E.~Vigoda, \emph{Inapproximability of the partition function for the antiferromagnetic Ising and hard-core models}, Combin. Probab. Comput. \textbf{25} (2016), no.~4, 500--559.

\bibitem{GanzBorderNP}
D.~Ganz, \emph{Complex tensor border rank is NP-hard}, Hexagon, \texttt{hexagon:2612.02001}, 2026.

\bibitem{GanzSubrank}
D.~Ganz, \emph{The complexity of tensor subrank and border subrank}, Hexagon, \texttt{hexagon:2612.02495}, 2026.

\bibitem{GanzBorderAPX}
D.~Ganz, \emph{Constant-factor hardness of complex tensor border rank}, Hexagon, \texttt{hexagon:2612.02657}, 2026.

\bibitem{GanzIntegralRank}
D.~Ganz, \emph{Undecidable integral tensor rank with one variable entry}, Hexagon, \texttt{hexagon:2612.02756}, 2026.

\bibitem{GanzSubrings}
D.~Ganz, \emph{Universal computation in tensor rank and subrank over subrings of the rationals}, Hexagon, \texttt{hexagon:2612.03148}, 2026.

\bibitem{GanzOscillation}
D.~Ganz, \emph{Analytic rank of bilinear maps along finite-field extensions: oscillation in order three, asymptotic periodicity, and the constant $C_3$}, Hexagon, \texttt{hexagon:2612.04006v1}, 2026.

\bibitem{Geng23}
R.~Geng, \emph{Geometric rank and linear determinantal varieties}, Eur. J. Math. \textbf{9} (2023), no.~2, Art.~40; arXiv:2201.03615.

\bibitem{GengLandsberg}
R.~Geng and J.~M.~Landsberg, \emph{On the geometry of geometric rank}, Algebra Number Theory \textbf{16} (2022), no.~5, 1141--1160.

\bibitem{GowersWolf}
W.~T.~Gowers and J.~Wolf, \emph{Linear forms and higher-degree uniformity for functions on $\mathbb{F}_p^n$}, Geom. Funct. Anal. \textbf{21} (2011), no.~1, 36--69; arXiv:1002.2208.

\bibitem{Greenhill}
C.~Greenhill, \emph{The complexity of counting colourings and independent sets in sparse graphs and hypergraphs}, Comput. Complexity \textbf{9} (2000), no.~1, 52--72.

\bibitem{GLS}
M.~Gr\"otschel, L.~Lov\'asz and A.~Schrijver, \emph{Geometric Algorithms and Combinatorial Optimization}, Algorithms and Combinatorics \textbf{2}, Springer, Berlin, 1988.

\bibitem{Hartshorne}
R.~Hartshorne, \emph{Algebraic Geometry}, Graduate Texts in Mathematics \textbf{52}, Springer, New York, 1977.

\bibitem{Hastad}
J.~H{\aa}stad, \emph{Tensor rank is NP-complete}, J. Algorithms \textbf{11} (1990), no.~4, 644--654.

\bibitem{Heintz}
J.~Heintz, \emph{Definability and fast quantifier elimination in algebraically closed fields}, Theoret. Comput. Sci. \textbf{24} (1983), no.~3, 239--277. \href{https://doi.org/10.1016/0304-3975(83)90002-6}{doi:10.1016/0304-3975(83)90002-6}.

\bibitem{Janzer}
O.~Janzer, \emph{Polynomial bound for the partition rank vs the analytic rank of tensors}, Discrete Anal. \textbf{2020}:7, 18~pp.; arXiv:1902.11207.

\bibitem{Karp}
R.~M.~Karp, \emph{Reducibility among combinatorial problems}, in: Complexity of Computer Computations (R.~E.~Miller and J.~W.~Thatcher, eds.), Plenum, New York, 1972, 85--103.

\bibitem{KazhdanZiegler}
D.~Kazhdan and T.~Ziegler, \emph{Properties of high rank subvarieties of affine spaces}, Geom. Funct. Anal. \textbf{30} (2020), no.~4, 1063--1096; arXiv:1902.00767.

\bibitem{Koiran}
P.~Koiran, \emph{Randomized and deterministic algorithms for the dimension of algebraic varieties}, in: Proceedings of the 38th Annual IEEE Symposium on Foundations of Computer Science (FOCS 1997), IEEE Computer Society, 1997, 36--45.

\bibitem{Konig}
D.~K\H{o}nig, \emph{Gr\'afok \'es m\'atrixok}, Mat. Fiz. Lapok \textbf{38} (1931), 116--119.

\bibitem{KMZ}
S.~Kopparty, G.~Moshkovitz and J.~Zuiddam, \emph{Geometric rank of tensors and subrank of matrix multiplication}, Discrete Anal. \textbf{2023}:1, 25~pp.; arXiv:2002.09472.

\bibitem{LachaudRolland}
G.~Lachaud and R.~Rolland, \emph{On the number of points of algebraic sets over finite fields}, J. Pure Appl. Algebra \textbf{219} (2015), no.~11, 5117--5136.

\bibitem{LangWeil}
S.~Lang and A.~Weil, \emph{Number of points of varieties in finite fields}, Amer. J. Math. \textbf{76} (1954), no.~4, 819--827.

\bibitem{LidlNiederreiter}
R.~Lidl and H.~Niederreiter, \emph{Finite Fields}, 2nd ed., Encyclopedia of Mathematics and its Applications \textbf{20}, Cambridge Univ. Press, Cambridge, 1997.

\bibitem{LovaszPlummer}
L.~Lov\'asz and M.~D.~Plummer, \emph{Matching Theory}, Annals of Discrete Mathematics \textbf{29}, North-Holland, Amsterdam, 1986.

\bibitem{Lovett}
S.~Lovett, \emph{The analytic rank of tensors and its applications}, Discrete Anal. \textbf{2019}:7, 10~pp.; arXiv:1806.09179.

\bibitem{Milicevic}
L.~Mili\'cevi\'c, \emph{Polynomial bound for partition rank in terms of analytic rank}, Geom. Funct. Anal. \textbf{29} (2019), no.~5, 1503--1530; arXiv:1902.09830.

\bibitem{MoshkovitzZhuQuasi}
G.~Moshkovitz and D.~G.~Zhu, \emph{Quasi-linear relation between partition and analytic rank}, arXiv:2211.05780, 2022.

\bibitem{MoshkovitzZhuUniform}
G.~Moshkovitz and D.~G.~Zhu, \emph{Uniform stability of ranks}, arXiv:2411.03412, 2024.

\bibitem{Naslund}
E.~Naslund, \emph{The partition rank of a tensor and $k$-right corners in $\mathbb{F}_q^n$}, J. Combin. Theory Ser.~A \textbf{174} (2020), 105190, 25~pp.

\bibitem{Neukirch}
J.~Neukirch, \emph{Algebraic Number Theory}, Grundlehren der mathematischen Wissenschaften \textbf{322}, Springer, Berlin, 1999.

\bibitem{Poljak}
S.~Poljak, \emph{A note on stable sets and colorings of graphs}, Comment. Math. Univ. Carolin. \textbf{15} (1974), no.~2, 307--309.

\bibitem{ProvanBall}
J.~S.~Provan and M.~O.~Ball, \emph{The complexity of counting cuts and of computing the probability that a graph is connected}, SIAM J. Comput. \textbf{12} (1983), no.~4, 777--788. \href{https://doi.org/10.1137/0212053}{doi:10.1137/0212053}.

\bibitem{SawinTao}
W.~Sawin and T.~Tao, \emph{Notes on the ``slice rank'' of tensors}, blog post, \url{https://terrytao.wordpress.com/2016/08/24/notes-on-the-slice-rank-of-tensors/}, 24 August 2016.

\bibitem{SchaeferStefankovic}
M.~Schaefer and D.~\v{S}tefankovi\v{c}, \emph{The complexity of tensor rank}, Theory Comput. Syst. \textbf{62} (2018), no.~5, 1161--1174; arXiv:1612.04338.

\bibitem{SerreLocal}
J.-P.~Serre, \emph{Local Fields}, Graduate Texts in Mathematics \textbf{67}, Springer, New York, 1979.

\bibitem{SerreNXp}
J.-P.~Serre, \emph{Lectures on $N_X(p)$}, Research Notes in Mathematics \textbf{11}, CRC Press, Boca Raton, FL, 2012.

\bibitem{ShitovGR}
Y.~Shitov, \emph{Certifying the hardness of geometric ranks of tensors with GPT-5.6 Sol}, Theoret. Comput. Sci. \textbf{1086} (2026), article 116246. \href{https://doi.org/10.1016/j.tcs.2026.116246}{doi:10.1016/j.tcs.2026.116246}.

\bibitem{ShitovRank}
Y.~Shitov, \emph{How hard is the tensor rank?}, arXiv:1611.01559, 2016.

\bibitem{Shoup}
V.~Shoup, \emph{New algorithms for finding irreducible polynomials over finite fields}, Math. Comp. \textbf{54} (1990), no.~189, 435--447.

\bibitem{SlySun}
A.~Sly and N.~Sun, \emph{Counting in two-spin models on $d$-regular graphs}, Ann. Probab. \textbf{42} (2014), no.~6, 2383--2416.

\bibitem{StevenhagenLenstra}
P.~Stevenhagen and H.~W.~Lenstra, Jr., \emph{Chebotar\"ev and his density theorem}, Math. Intelligencer \textbf{18} (1996), no.~2, 26--37.

\bibitem{Strassen87}
V.~Strassen, \emph{Relative bilinear complexity and matrix multiplication}, J. Reine Angew. Math. \textbf{375/376} (1987), 406--443.

\bibitem{Strassen88}
V.~Strassen, \emph{The asymptotic spectrum of tensors}, J. Reine Angew. Math. \textbf{384} (1988), 102--152.

\bibitem{Strassen91}
V.~Strassen, \emph{Degeneration and complexity of bilinear maps: some asymptotic spectra}, J. Reine Angew. Math. \textbf{413} (1991), 127--180.

\bibitem{Tanaka}
T.~Tanaka, \emph{Oscillation of analytic rank along finite-field extensions and a linear separation from geometric rank}, Hexagon, \texttt{hexagon:2612.03043}, 2026.

\bibitem{TaoBlog}
T.~Tao, \emph{A symmetric formulation of the Croot--Lev--Pach--Ellenberg--Gijswijt capset bound}, blog post, \url{https://terrytao.wordpress.com/2016/05/18/a-symmetric-formulation-of-the-croot-lev-pach-ellenberg-gijswijt-capset-bound/}, 18 May 2016.

\bibitem{Vadhan}
S.~P.~Vadhan, \emph{The complexity of counting in sparse, regular, and planar graphs}, SIAM J. Comput. \textbf{31} (2001), no.~2, 398--427.

\end{thebibliography}
\end{document}